\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Critical Perimeters of Rooted SLE on a Liouville Sphere},
  pdfauthor={Da Wu},pdfsubject={Critical circle laws, conical contacts and fluctuations of natural time},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\widehat{\C}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\kap}{\kappa}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cH}{\mathcal H}

\newcommand{\crad}{\operatorname{crad}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}

\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}

\newcommand{\Law}{\operatorname{Law}}

\newcommand{\var}{\operatorname{Var}}

\newcommand{\Astar}{A_*}

\newcommand{\nroot}{\mathfrak n}
\newcommand{\pal}{\mathsf P}

\newcommand{\distg}{\operatorname{dist}_g}

\newcommand{\HH}{\mathbb H}
\newcommand{\e}{\mathrm e}

\newcommand{\Nor}{\mathcal N}
\newcommand{\pr}{\mathsf P}

\newcommand{\ee}{\mathbf e}
\newcommand{\nn}{\mathbf n}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\wh}{\widehat}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\tight}{O_{\PP}}
\newcommand{\negl}{O_{\!\infty}(\gamma)}
\title[Critical Perimeters of Rooted SLE]{Critical Perimeters of Rooted SLE\\ on a Liouville Sphere}
\author{Da Wu}
\date{29 December 2026}
\begin{document}
\begin{abstract}
We determine the limiting circle law of a rooted SLE loop
separating two fixed points on an independent Liouville sphere
at every prescribed classical perimeter. At interior levels the
continuous part is given by coarea. Smooth stationary lines
contribute Gaussian transition weights modified by the anchor
constraints. Lines through finite conical marks carry no atoms
there. At the maximum every candidate meets a conical mark.
We compute the local density to its first nonzero order at
both endpoints. The weights involve a Gaussian displacement
field pinned at the contacts. The proof uses a marked Green
martingale for natural time, a calibration in slit domains
and a finite-dimensional change of the Loewner driver.
\end{abstract}
\maketitle
\begin{center}\footnotesize\renewcommand{\arraystretch}{1.055}
\begin{tabular*}{.94\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{crofton}{The Rooted Measure and Its Small-Noise Limit}
\contentsrow{dgreen}{The Chordal Green Martingale}
\contentsrow{unit}{Calibration in Slit Domains}
\contentsrow{arm}{A Whole-Plane Arm on Many Scales}
\contentsrow{strip}{The Slit Domain in Logarithmic Coordinates}
\contentsrow{control}{Length and Trace Estimates on Shrinking Disks}
\contentsrow{field}{The Area Variable and the Centered Field}
\contentsrow{regular}{Moving a Line Through a Regular Level}
\contentsrow{limit}{A Local Limit at Exact Length}
\contentsrow{cones}{Contacts with Finite Conical Marks}
\contentsrow{stationary}{Displacement of a Smooth Stationary Line}
\contentsrow{sum}{First Variations of the Two Arms}
\contentsrow{far}{Sending the Mark to Infinity}
\contentsrow{wedges}{Anchor Contacts and the Critical Law}
\contentsrow{ends}{Extreme Lines and Their Weights}
\contentsrow{more}{First Variations With Polynomial Error Bounds}
\contentsrow{heights}{Resolving Each Contact at Its Own Scale}
\contentsrow{many}{A Change of Variables for Several Incidences}
\contentsrow{endproof}{Relative Asymptotics at the Endpoints}
\contentsrow{tests}{Examples and Checks}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}\end{center}

\section{Introduction and Main Results}\label{intro}
The small-noise limit of a rooted SLE loop ranges over a
two-parameter family of circles. Prescribing one length still
leaves a choice. A large deviation principle (LDP) can force the loop
onto the right level set without deciding how to distribute mass
there. We determine these weights by moving the loop before imposing
the length constraint.

\subsection{The Experiment}
Put the root at $\infty$ and fix two distinct points $A,B\in\C$.
Write $\nroot_\kap$ for Zhan's oriented rooted loop measure
$\mu^1_\infty$ with the normalization of \cite[Theorem 4.1(iv)]{zhan}.
Take its restriction to $A$ on the left and $B$ on the right,
normalized to a probability $P_\kap^{A,B}$. We use the round
sphere with metric $g(w)|\dd w|^2$, $g(w)=4/(1+|w|^2)^2$.
Based Jordan loops carry uniform spherical distance modulo
increasing reparametrization fixing the endpoints.
Throughout, $\kap=\gamma^2\downarrow0$.

Take distinct fixed points $p_j$ on the sphere, possibly including
the root or anchors, and choose
\[
 0<\chi_j<2,\qquad \delta=\sum_j\chi_j-4>0,\qquad
 \Lambda>0,\qquad \Astar=\delta/\Lambda .
\]
Let $X$ be a round-mean-zero Gaussian free field (GFF) with kernel
\[
 G(w,z)=-\log|w-z|-\tfrac14(\log g(w)+\log g(z))+c_0,\qquad
 c_0=\log2-\tfrac12.
\]
Write $S=\sum_j\chi_jG(\cdot,p_j)$ and
$R_\gamma=e^{\kap c_0/2}\int e^S{:}e^{\gamma X}{:}\dd A_g$.
Colons denote Wick ordering. Put $a_j=\chi_j/2$ and
$a_\infty=0$ if the root is unmarked. We use $G$ for this kernel
with two arguments and for the SLE Green function with one. Independently of the loop take the
scaled Liouville field $Y_\gamma=S+\gamma X+t$ with probability
proportional to
\begin{equation}\label{joint}
  \exp\{((\delta-\kap)t-\Lambda e^tR_\gamma)/\kap\}
                 \dd t\,\PP_X(\dd X).
\end{equation}
This is the heavy sphere of \cite[(2.18)]{lrv}, with
$\alpha_j=\chi_j/\gamma$ and cosmological constant $\Lambda/\kap$.
All finite-noise statements are for sufficiently small positive
$\kap<\min(1,\delta)$.

Write $A_\gamma=e^tR_\gamma$ for total area and $\ell_\gamma$
for the common quantum boundary length after cutting. We use
the disk convention $\epsilon^{\kap/4}\exp(U_\epsilon/2)\dd s$
in a flat boundary coordinate with semicircle average of
$U=Y_\gamma\circ f+(2+\kap/2)\log|f'|_g$. Here $f$ goes from
the chart into the sphere and $|f'|_g=\sqrt{g\circ f}|f'|$.
Section~\ref{unit} specifies the equivalent ambient construction.
At singularities we form the measure on the complement of the
marks and exhaust it, with zero mass assigned to the marked
points. All marks were fixed before cutting.

The classical field $Y_*=S+v_*+t_*$ uses the unique minimum over
round-mean-zero $v\in H^1(\Sph)$ and $t\in\R$ of
\begin{equation}\label{classical}
  \frac1{4\pi}\int|\nabla_g v|^2\dd A_g-\delta t+
                  \Lambda\int e^{S+v+t}\dd A_g .
\end{equation}
Set $h=e^{Y_*/2}$ and $\rho=h\sqrt g$. For $n_\theta=(\cos\theta,\sin\theta)$,
let $L_{\theta,s}$ denote the line $n_\theta\cdot w=s$, traversed
so that $n_\theta\cdot w>s$ is its left side. It is a circle
on the sphere through the root. Its classical length is
\begin{equation}\label{F}
 F(\theta,s)=\int_{\R}\rho(s n_\theta+u n_\theta^\perp)\dd u .
\end{equation}
Use the open strip
$\mathcal D=\{(\theta,s): n_\theta\cdot B<s<n_\theta\cdot A\}$
on the cylinder $(\R/2\pi\mathbb Z)\times\R$. Its closure consists
of weak separators. Write $[l_-,l_+]=F(\ol{\mathcal D})$.

\subsection{Classical Levels and Critical Perimeters}
Let $D_0$ be the set of finite marks and $D=D_0\cup\{A,B\}$.
Only the actual poles constrain the choice of motion.
Call a value $l$ regular if every line of length $l$ in
$\ol{\mathcal D}$ satisfies the following conditions.
\begin{enumerate}[label=(\roman*)]
\item If the line misses $D_0$, then $\nabla_{\theta,s} F\ne0$.
\item If the line contains just one point $q$ of $D_0$, then
$\frac{\dd}{\dd\theta}F(\theta,n_\theta\cdot q)\ne0$
at that angle.
\item The line contains at most one point of $D_0$.
\end{enumerate}
For a bounded continuous test $b$ of based oriented loops, put
\begin{equation}\label{coarea}
 \mathcal C_l(b)=\frac{1}{2|A-B|}
   \int_{\substack{(\theta,s)\in\mathcal D,\ F(\theta,s)=l\\
                    L_{\theta,s}\cap D=\varnothing}}
      \frac{b(L_{\theta,s})}{|\nabla_{\theta,s} F|}
                     \dd\cH^1(\theta,s).
\end{equation}
Both the gradient and the arclength in this formula use the flat
$(\theta,s)$ coordinates. At a cone point the normal derivative
of length need not exist.

At every level let $\mathcal C_l^{\rm reg}$ be the integral in
\eqref{coarea} with stationary lines also omitted.
Write $\mathcal S_l$ for the stationary lines of length $l$
in the closed strip missing $D_0$. For $L\in\mathcal S_l$ set
$H_L=D^2F(L)$ in angle and offset, and write $D_L$ for the open
tangent cone of the strip. Impose just the active inequalities
\[
 \dot s>n_\theta'\cdot B\,\dot\theta\quad(B\in L),\qquad
 \dot s<n_\theta'\cdot A\,\dot\theta\quad(A\in L).
\]
Use all of $\R^2$ if neither is active. Define
\begin{equation}\label{weights}
 J_L=\frac{\pi}{|A-B|\sqrt{\det H_L}},\qquad
 p_L=\frac{\operatorname{angle}(H_L^{1/2}D_L)}{2\pi},\qquad
 s_L^2=\sigma_L^2+V_L .
\end{equation}
The sphere variance $\sigma_L^2$ in \eqref{spherevar} is positive.
The loop variance $V_L$ in \eqref{variance} may vanish.
Let $\Phi$ denote the standard normal distribution function.

\begin{theorem}[Critical Circle Law]\label{comp}
For every $l\in(l_-,l_+)$ the measure $\mathcal C_l^{\rm reg}$
has finite positive mass and the set $\mathcal S_l$ is finite.
Each $H_L$ is positive definite. For
$l_\gamma\to l$ put $x_\gamma=\gamma^{-1}\log(l_\gamma/l)$ and
\begin{equation}\label{law}
 \mathcal M_{l,x}=\mathcal C_l^{\rm reg}
       +\sum_{L\in\mathcal S_l}p_L J_L\Phi(x/s_L)\delta_L .
\end{equation}
With the continuous disintegration in \eqref{kernel} and density
$p_\gamma$ relative to ordinary length,
\begin{equation}\label{answer}
 p_\gamma(l_\gamma)\E[b(\eta)\mid\ell_\gamma=l_\gamma]
                     =\mathcal M_{l,x_\gamma}(b)+o(1)
\end{equation}
for every bounded continuous loop test. Thus one normalizes
\eqref{law} by its total mass. At the exact critical length
each stationary line receives half of $p_LJ_L$ before normalization.
At interior levels lines through finite marks contribute no atoms.
The formula also
holds at either endpoint as an assertion about the unnormalized
density, with $\mathcal C_l^{\rm reg}=0$ there.
\end{theorem}

\lead{Reading the formula.}
With a single uncharged anchor on the line, $p_L=1/2$, so the
exact contribution is $J_L/4$. Two anchors give a wedge. A
charged anchor is treated as a pole. For shrinking Borel windows
of positive width about an interior $l$, average \eqref{law}
in ordinary length over the window before normalizing. Indeed
the $o(1)$ in \eqref{answer} is uniform on every such window by
the sequential criterion. All lines use the same $x_\gamma$.

\lead{Proof strategy.}
We average the unrestricted loop measure over Euclidean motions,
retaining the side constraints inside the integral. At a regular
level a single direction suffices. At a finite pole we estimate
the mass of a thin strip and integrate along directions of large
derivative outside it. At a smooth minimum the motions have
size $\sqrt\gamma$ while the displacement of the minimum value
has size $\gamma$. A polar substitution separates the two scales.

\subsection{The Regular Part and the Length Convention}
\begin{theorem}[Which Circle Is Selected?]\label{main}
The interval $[l_-,l_+]$ is nondegenerate and contained in
$(0,\infty)$. Its nonregular values form a finite set.
For any regular $l\in(l_-,l_+)$ we have $0<\mathcal C_l(1)<\infty$.
The perimeter has a strictly positive continuous density $p_\gamma$
relative to $\dd l$ and a continuous conditional law as specified
in \eqref{kernel}. For every deterministic $l_\gamma\to l$,
\begin{equation}\label{local}
 p_\gamma(l_\gamma)\longrightarrow\mathcal C_l(1),\qquad
 \E[b(\eta)\mid\ell_\gamma=l_\gamma]\longrightarrow
                     \mathcal C_l(b)/\mathcal C_l(1).
\end{equation}
The same conditional limit holds on all Borel sets $B_\gamma$
of positive Lebesgue measure with $\sup_{r\in B_\gamma}|r-l|\to0$.
Their probabilities are asymptotic to $|B_\gamma|\mathcal C_l(1)$.
Globally the marginal densities converge in $L^1$ to the
bounded classical density.
\end{theorem}

\lead{Proof sketch.}
Proposition~\ref{pencil} proves finiteness by differentiating
along rotating lines. Lemma~\ref{good} controls the length measure of typical loops on
all small balls. Lemma~\ref{noise} uses this to control the field
error after division by $\gamma$. At a regular line we choose a
translation or rotation with nonzero length derivative
(Lemma~\ref{flow}). Averaging over this motion preserves the
rooted measure. The density in the area variable then integrates
to one across the moving level, as shown in Lemma~\ref{average}.
This step requires no rate for the approach of the loop to a line.
The $L^1$ argument is in Section~\ref{wedges}.

\begin{theorem}[Area at Fixed Length]\label{areathm}
In Theorem~\ref{main}, at regular interior levels, the conditional pair
\[
            \left(\eta,\frac{A_\gamma-\Astar}{\gamma}\right)
\]
converges to the product of the stated circle law and
$\mathcal N(0,\delta/\Lambda^2)$. The convergence holds also
against a bounded continuous loop test times any fixed polynomial
of the second coordinate, both at exact lengths and on the same
windows. In particular
$\kap^{-1}\var(A_\gamma\mid\ell_\gamma=l_\gamma)\to\delta/\Lambda^2$.
\end{theorem}

\lead{Proof sketch.}
The independent Gamma scale in Lemma~\ref{gamma} provides the
entire conditional density. In the moving-level integral we
retain its centered fluctuation as a test. Its limiting density
is translated by a random amount from the field. Integration
over the motion removes this translation even for a polynomial test.

\subsection{The Absolute Unit of Time}
Put $d=1+\kap/8$ and $\alpha=2-d$. Use the ordinary Euclidean
Minkowski content $M_\eta$ with the convention
$\lim_{\epsilon\downarrow0}\epsilon^{-\alpha}
|\{w:\dist(w,E)<\epsilon\}|$ on regular subarcs $E$.
There is no factor $1/2$ in this convention. Write
$M_\eta^g=g^{d/2}M_\eta$, with zero mass at the root.
Let $Q_\eta$ be the conditional
mean intrinsic length measure with scaled field $\gamma X$
alone, before any Liouville tilt. Write $c_\kap^{\mathbb H}$
for the constant in the Euclidean distance Green's function
$G_{\mathbb H}(x+iy)=c_\kap^{\mathbb H}y^{d-2}
(\sin\arg(x+iy))^{8/\kap-1}$ from $0$ to $\infty$.

\begin{theorem}[Absolute Normalization]\label{absolute}
For all finite $z$ and $r>0$,
$\nroot_\kap\{\dist(z,\eta)<r\}=r^\alpha$.
In the above units,
\begin{equation}\label{constants}
 \sqrt\kap\,c_\kap^{\mathbb H}\longrightarrow4/\sqrt\pi,\qquad
 Q_\eta=c_\kap M_\eta^g,\qquad c_\kap\longrightarrow\tfrac12 .
\end{equation}
Under $P_\kap^{A,B}$ the loop and $M_\eta^g$ converge jointly to
a line of law $\one_{\mathcal D}\dd\theta\dd s/(2|A-B|)$
and twice its round arclength. The same relation between line
and measure holds in the conditional limits of
Theorems~\ref{comp}, \ref{main} and \ref{extreme}.
\end{theorem}

\lead{Proof strategy.}
The rooted hitting identity fixes the unit of Euclidean content.
We compare the two conditional Green densities and then apply the
quantum length identity in a slit. The same local calculation
applies after a capacity cutoff and after marking by content.

\subsection{Conditioning at the Two Endpoints}
When the leading density in \eqref{answer} vanishes, division
requires a finer estimate. Let $\mathcal E_l$ denote the oriented
weak separators attaining an endpoint $l$. For a bounded continuous
test $b$ set $D_\gamma(b;r)=p_\gamma(r)
\E[b(\eta)\mid\ell_\gamma=r]$.

\begin{theorem}[Endpoint Law]\label{extreme}
For $l=l_-$ or $l=l_+$ the set $\mathcal E_l$ is finite.
Each $L\in\mathcal E_l$ has an exponent $e_L$ and a strictly
positive continuous weight $C_L(x)$. If $b$ vanishes in a
neighborhood of all other candidates, then, uniformly for
$x$ in compact subsets of $\R$,
\begin{equation}\label{localpower}
 D_\gamma(b;l+\gamma x)
    =\gamma^{e_L}\big(b(L)C_L(x)+o(1)\big).
\end{equation}
At the minimum, stationary lines have $e_L=0$ and all other
minimizers have $e_L=1/2$. The latter meet a single uncharged
anchor. The weights are \eqref{smoothweight} and \eqref{edgeweight}.
At the maximum every candidate contains a finite mark and
\[
 e_L=1+\sum_{p_j\in L\setminus\{\infty\}}\frac{a_j}{1-a_j},
 \qquad C_L(x)\ \text{is given by \eqref{peakweight}} .
\]
Let $e_*=\min_{L\in\mathcal E_l}e_L$. If
$(l_\gamma-l)/\gamma\to x\in\R$, then
\begin{equation}\label{eprob}
 \Law(\eta\mid\ell_\gamma=l_\gamma)\ \Longrightarrow\
 \frac{\sum_{L\in\mathcal E_l:\, e_L=e_*} C_L(x)\delta_L}
 {\sum_{L\in\mathcal E_l:\, e_L=e_*} C_L(x)} .
\end{equation}
In particular take $x=0$ at the prescribed endpoint.
\end{theorem}

\lead{Why the powers differ.}
An inward displacement of order $\gamma$ and a rotation of
order $\sqrt\gamma$ suffice at a constrained smooth minimum.
A pole of order $a$ requires an offset of order
$\gamma^{1/(1-a)}$. Two offsets can be chosen by moving the
line. Each further incidence constrains the shape of the
loop itself. We resolve these constraints by varying finitely
many coordinates of the chordal driver before conditioning.
The density factor $1/\gamma$ then leaves exactly the powers
in \eqref{localpower}. Sections~\ref{ends}--\ref{endproof}
give the proof.

\subsection{Related Work}
Zhan \cite[Remark 4.5]{zhan} identifies the invariant measure of
lines at $\kap=0$. We start from his positive-$\kap$ loop measure,
the estimates of Lawler and Rezaei \cite{lr}, and the path large
deviation results of Abuzaid and Peltola \cite{ap}. Benoist
\cite{ben} relates natural time and quantum length. We use the
one-sided content and the exact quantum length convention of
Powell and Sep\'ulveda \cite{ps}. The area decomposition comes
from semiclassical Liouville theory \cite{lrv}.
Hughes \cite{hughes} considers a welding of normalized boundary
chaoses with an electrical thickness term in the trace cost.
Fan and Tu \cite{ft} study a weight-two disk and an unrooted
annulus restriction. These laws differ from the rooted separation
law here. The estimates below require no loop or quantum
boundary large deviation principle.

\section{The Rooted Measure and Its Small-Noise Limit}\label{crofton}
\subsection{An Exact Hitting Identity}
Use $\alpha=1-\kap/8$. The normalization at infinity is
\begin{equation}\label{palmmeasure}
 \nroot_\kap(\dd\eta) M_\eta(\dd z)
        =\pal_\kap^{\infty\rightleftarrows z}(\dd\eta)\dd^2 z ,
\end{equation}
where the probability on the right is two-sided whole-plane SLE
\cite[(4.4)]{zhan}. In particular the mean content is Lebesgue
measure, and compact plane sets have finite content almost
surely. The traces have zero plane area
by \cite[Theorem 4.1(iv)]{zhan}, so Tonelli and translation
invariance show that a fixed finite point is missed almost
everywhere. We can therefore invert at zero. We still have to
justify the exchange of expectation and the tube limit.

\begin{lemma}[Hitting a Disk]\label{hit}
For this normalization, $\nroot_\kap\{\dist(z,\eta)<r\}=r^\alpha$.
\end{lemma}
\begin{proof}
By \cite[Theorem 4.1(v)]{zhan}, translations and rotations preserve
$\nroot_\kap$, and dilation by $b>0$ pushes it to
$b^{-\alpha}\nroot_\kap$. Thus the hitting mass is a constant
times $r^\alpha$. To determine it, invert by $w\mapsto-1/w$
and stop the loop from zero at logarithmic capacity $a$ in
length units, i.e., at time $\log a$. We use capacity of the
filled hull. The exterior map $\Psi$ of the initial arc is
normalized by $\Psi(z)=az+O(1)$ at infinity. Koebe's quarter
theorem applied to $1/\Psi(1/z)$ puts this arc in $|w|\le4a$.
The same bound holds for the whole filled loop of capacity $a$.
Consequently the loops reaching the cutoff form a finite measure
by \cite[Theorem 4.1(vi)]{zhan}, since capacity is at most diameter.
The cutoff level has zero mass by scaling and local finiteness.

Fix $a<1/16$. In the original plane every loop hitting $|z|\le2$
reaches the cutoff and its initial part avoids that disk.
After the initial part the conditional law is chordal SLE in a
domain $U$ containing $|z|<1/(4a)$ by \cite[(4.3)]{zhan}.
Let its Green function be $G_U$, including the marked endpoints.
For $|z|\le1$ and $r\downarrow0$,
\[
 r^{-\alpha}\PP\{\dist(z,\eta)<r\mid\text{initial part}\}
                          \longrightarrow G_U(z).
\]
Here $\kap$ is fixed. The one-point estimate
\cite[Theorems 2.3--2.4]{lr} gives a bound uniform in these
domains and endpoints. Indeed the conformal radius is bounded
below, and after mapping $z$ to zero the disk estimate has
angular factor at most one. Koebe distortion compares the
small balls uniformly. By \cite[Proposition 2.8]{zhan},
$G_U(z)\dd^2z$ is also the conditional mean content there.
Integrate over $|z|<1$ and the stopped paths, and use bounded
convergence and \eqref{palmmeasure}. The resulting limit is $\pi$,
so the hitting constant equals one.
\end{proof}

\subsection{Concentration With a Capacity Cutoff}
Denote the above cutoff event in the inverted chart by $H_a$.
We will use
\begin{equation}\label{cutmass}
 \nroot_\kap(H_a)=D_\kap a^{-\alpha},\qquad
                   4^{-\alpha}\le D_\kap\le1.
\end{equation}
Indeed the maximum radius of the inverted loop lies between its
capacity and four times its capacity. Apply Lemma~\ref{hit} at
zero and use scaling.

Under normalized restriction to $H_a$, let $e^{i\lambda}$ and
$e^{i(\lambda-x)}$ be the tip and root in the exterior coordinate.
Their law is
\begin{equation}\label{angles}
 \frac{\dd\lambda}{2\pi}\frac{\sin(x/2)}4\dd x,\qquad 0<x<2\pi.
\end{equation}
The stopped density
relative to whole-plane $\mathrm{SLE}_\kap(2)$ is proportional
to $|2\sin(x/2)|^{1-8/\kap}$ at fixed capacity
\cite[(4.10), (4.19), (4.28) and proof of Theorem 4.1(vi)]{zhan}.
Under the latter law the stationary angular gap has diffusion
coefficient $\sqrt\kap$ and drift $2\cot(x/2)$
\cite[(3.4)--(3.6)]{zhan}. Its density is proportional to
$\sin(x/2)^{8/\kap}$, by the zero-flux equation. Multiplication
gives \eqref{angles}. The common angle is uniform by rotation.

\begin{proposition}[Local Limit of the Loop Measure]\label{linelaw}
On restriction to hitting $B(0,R)$, $0<R<\infty$, the finite
measures $\nroot_\kap$ converge weakly to
\begin{equation}\label{haar}
  \frac1{4\pi}\one_{\{|s|<R\}}\dd\theta\dd s
\end{equation}
on oriented lines. Outside any fixed neighborhood of the compact
family $|s|\le R$ the restricted mass is at most $Ce^{-c/\kap}$
for some $c>0$. In particular $P_\kap^{A,B}$ tends to the line
law in Theorem~\ref{absolute}.
\end{proposition}
\begin{proof}
Take $4a<1/R$. By the maximum principle,
$|\Psi(z)-az|\le5a$ on the exterior including its boundary.
Indeed the arc is locally connected and the difference is bounded
at infinity. The whole loop in inverted coordinates is within
$10a$ in spherical uniform distance of the remaining exterior chord
scaled by $a$, allowing a pause for the initial part. Pauses are
limits of increasing time changes. Given \eqref{angles}, this chord
is a standard exterior chord from $i$ to $-i$ transformed by
\[
 z\longmapsto a e^{i(\lambda-x/2)}
       \frac{z+b}{1+bz},\qquad
 b=\frac{\cos(x/2)}{1+\sin(x/2)} .
\]
By \cite[Corollary 1.3]{ap} outside every uniform neighborhood of
the standard geodesic the probability is exponentially small in
$1/\kap$. The comparison is uniform in the endpoint parameters.
Indeed the standard geodesic stays away from $\pm1$, so this
display extends continuously on a closed tube about it even at
$b=\pm1$, with constant limiting maps. Inversion is a spherical
isometry.

Each image geodesic completes to a generalized circle by an arc
inside $|z|\le a$. Start on this missing arc and translate that
starting point to zero. The additional spherical distance is at
most $6a$ by matching the extra portions to endpoint pauses.
The same construction works for a line. Choose $a$ sufficiently
small before sending $\kap$ to zero. A loop hitting the indicated
disk has spherical diameter bounded below since it contains
infinity. The nearby circles can thus be confined to a compact
family. Letting the error decrease restricts any limiting circle
to $|s|\le R$. More explicitly, if arbitrarily close based
circles still missed a given neighborhood of this family, a
subsequence of these nondegenerate circles would converge to a
circle meeting the closed disk, a contradiction. This gives the
exponential assertion using \eqref{cutmass}.

Along any sequence tending to zero, compact approximation now
gives weakly convergent subsequences of the finite restrictions.
One can project to successively finer finite nets of the compact
families with a distance error tending to zero in probability.
Use a diagonal subsequence for positive integer $R$.
The distribution of the minimum distance to zero on each restriction
is given by Lemma~\ref{hit}, with cumulative mass $r^\alpha$
for $0<r<R$. The minimum is continuous near the limiting lines.
Thus no limit charges $|s|=r$ for any $r$, including the outer
boundary. The limits are consistent.

The resulting locally finite measure on lines is invariant under
translations and rotations. To pass an isometry to the limit use
a larger disk containing both relevant disks, and continuous
cutoffs in minimum distance. Equivalently extend continuous tests
on a compact set of lines to bounded continuous loop tests and
localize by such cutoffs. Rotation invariance makes the measure
a product of uniform angle and an offset measure. Translation
by a fixed vector $v$ shifts the offset by $n_\theta\cdot v$.
Using a countable dense set of vectors and continuity of translations
on compactly supported tests makes the offset measure translation
invariant. Lemma~\ref{hit} fixes its mass on $(-R,R)$ to $R$.
This proves \eqref{haar}. Separation forces a hit on $[A,B]$.
The lines through an anchor have zero mass. The limiting mass with
the prescribed orientation is $|A-B|/(2\pi)$, by integration
of $(n_\theta\cdot(A-B))_+$. Normalizing gives the claim.
\end{proof}

\subsection{Computing the Half-Plane Constant}
On a line with $s\ne0$ the inverted circle has radius
$1/(2|s|)$ and the same capacity. The event $H_1$ is contained
in hitting the unit disk up to a null boundary. Capacity converges
at these circles under the loop topology. Indeed uniform convergence
away from the inversion pole becomes planar uniform convergence.
A nearby filled loop contains the concentric disk of radius
reduced by the uniform error and lies in the corresponding enlarged
disk, by winding number. Monotonicity of capacity proves the assertion.
By \eqref{haar},
\begin{equation}\label{Dlim}
 D_\kap\longrightarrow \frac12 .
\end{equation}

In the proof of Lemma~\ref{hit} take the target at zero.
The conditional remaining domain has conformal radius $1/a$ at
zero since the uniformizing map into it is $-1/\Psi(1/z)$.
Mapping to the half-plane, the ratio of derivative modulus to
imaginary part at the target is $2a$. The sine factor is
$\sin(x/2)$. The integrated Green identity at zero follows
directly from the hitting formula by taking $r\downarrow0$,
with the same domination as in that lemma. Hence
\begin{equation}\label{green}
 1=D_\kap\, 2^\alpha c_\kap^{\mathbb H}\frac14
                \int_0^{2\pi}\sin(x/2)^{8/\kap}\dd x .
\end{equation}
The last integral equals
$2\sqrt\pi\,\Gamma(4/\kap+1/2)/\Gamma(4/\kap+1)$,
asymptotic to $\sqrt{\pi\kap}$. This proves the first limit
in \eqref{constants}. As a check, integration of
$G_{\mathbb H}(x+i)$ over $x$ gives
$c_\kap^{\mathbb H}\int_\R(1+x^2)^{-(8/\kap-1)/2}\dd x\to2$.

\section{The Chordal Green Martingale}\label{dgreen}
\subsection{A Chordal Fluctuation}
Write $\kap=\gamma^2$, $d=1+\kap/8$, and let $\eta$ be chordal
$\mathrm{SLE}_\kap$ from $0$ to $\infty$ in $\HH$, with capacity
$2t$ and driving function $\gamma B_t$ for standard Brownian motion
$B$. All limits are as $\gamma\downarrow0$. Let $m_\eta$ be the
one-sided conformal Minkowski content of Powell and Sep\'ulveda
\cite[Theorem 1.1]{ps}, obtained by restricting to one side and
taking the vague limit of
$u^{d-2}\one_{\{\crad(z,\HH\setminus\eta)<u\}}\dd^2z$.
Use the normalization
\begin{equation}\label{norm}
   N_\eta=b_\kap m_\eta,\qquad
   b_\kap=(4-\kap)(1-\kap/8)/2 .
\end{equation}
The two sides agree. This unit corresponds to the
power renormalization of the ambient field in plane coordinates.
\begin{theorem}[Chordal Length]\label{chord}
For $f\in C_c^2(\HH)$, on a common Brownian motion,
\begin{align}
 \frac{N_\eta(f)-\int_0^\infty f(iv)\dd v}{\gamma}
    &\longrightarrow\int_0^\infty R_f(t)\dd B_t\quad\text{in }L^2,
        \label{clt}\\
 R_f(t)&=\int_{2\sqrt t}^\infty
                  \sqrt{1-4t/v^2}\,\partial_x f(iv)\dd v .\label{R}
\end{align}
The assertion holds jointly for finitely many tests. On a fixed
compact support the standard deviation of $N_\eta(f)$ is at most
$C\gamma\|f\|_{C^1}$. The error in the mean before division by
$\gamma$ is bounded by $C\kap\|f\|_{C^2}$.
\end{theorem}

\lead{Proof sketch.}
The marked Green identity in Lemma~\ref{dual} computes the
Brownian coefficient without differentiating through a swallowed
point. Moving a derivative onto the inverse map leaves a kernel
concentrated near the imaginary axis. Lemma~\ref{reverse} controls
the inverse derivative there for small heights and late times.
The coefficient converges in space-time $L^2$.

\lead{Consequence.}
A test even across the imaginary axis has zero fluctuation at
this scale. This applies to the radial tests used on either arm
of a loop after a conformal change of coordinates.

This section proves Theorem~\ref{chord}. Let $g_t$ solve
$\partial_t g_t=2/(g_t-\gamma B_t)$ and put
$Z_t(z)=g_t(z)-\gamma B_t$, $F_t=Z_t^{-1}$. By
\cite[Definition 2.7 and Theorem 3.1, (3.2)]{ps} the future
conditional mean of $N_\eta$ has plane density
\begin{equation}\label{G}
 G_t(z)=|g_t'(z)|^{2-d}G(Z_t(z)),\qquad
 G(x+iy)=A_\kap y^{d-2}p_\kap(x/y),
\end{equation}
where
\[
 p_\kap(u)=(1+u^2)^{-(8/\kap-1)/2},\quad
 A_\kap=\frac{b_\kap 2^{d-2}}{\int_0^\pi\sin^{8/\kap}v\dd v}.
\]
The factor $1/2$ for one side cancels the two in the Green
constant. For each fixed $m\ge0$,
\begin{equation}\label{mass}
 \int_\R A_\kap p_\kap(u)\dd u=1+O(\kap),\qquad
 \int_\R |u|^m A_\kap p_\kap(u)\dd u=O_m(\gamma^m).
\end{equation}
Indeed the unnormalized second integral with power $m$ equals
$\mathrm B((m+1)/2,4/\kap-1-m/2)$. Use the beta integral also
in $A_\kap$ and the Gamma ratio asymptotic.
After $x=yu$, Taylor expansion about $x=0$ gives
\begin{equation}\label{expect}
      \left|\E N_\eta(f)-\int_0^\infty f(iy)\dd y\right|
                                  \le C\kap\|f\|_{C^2}
\end{equation}
on fixed compact supports in $\HH$. Odd terms vanish and
$y^{d-1}=1+O(\kap)$ on the relevant height interval.

\subsection{A Reverse Flow Estimate}
We need derivative control down to height zero, even though the
test is supported in the interior.
\begin{lemma}[Derivative of the Reverse Flow]\label{reverse}
Fix $\epsilon=1/10$. For each fixed moment order $p$ and all
sufficiently small $\kap$, the reverse flow at $w=x+iy$ has
a random variable $K\ge1$, with $\E K^p\le C_p$, such that,
writing $P_0=1+(x/y)^2$ and $s=\log(Y_t/y)$,
\begin{equation}\label{revbounds}
     |F_t'(w)|\le K P_0 \e^{-(1-\epsilon)s},
 \qquad t\le K P_0 y^2 \e^{(2+\epsilon)s}.
\end{equation}
Here $Y_t$ is the imaginary part of the reverse solution.
The bounds refer to its realization for a fixed terminal time $t$.
\end{lemma}
\begin{proof}
Reverse the increments of $B$ on $[0,t]$. Differentiating
$g_{t-r}\circ F_t-\gamma B_{t-r}$ gives the reverse equation
$dW_r=-2/W_r\dd r+\gamma\dd\wh B_r$, $W_0=w$, where
$\wh B_r=B_t-B_{t-r}$. Its terminal map is $F_t$.
Writing $W=X+iY$, change time to $s=\log(Y/y)$. For
$U=X/Y$ and $P=1+U^2$ the equations are
\begin{align*}
 \dd U&=-2U\dd s+\frac{\gamma}{\sqrt2}\sqrt P\dd W_s^*,&
 \dd r&=\tfrac12 y^2\e^{2s}P\dd s,\\
 \dd\log|\partial_w W|&=(-1+2U^2/P)\dd s,&
 \dd\log P&=\left(-4U^2/P+\frac{\kap}2\frac{1-U^2}P\right)\dd s
                 +\dd M_s ,
\end{align*}
where $W^*$ is Brownian motion and
$\dd\langle M\rangle_s=2\kap U^2/P\dd s$.
For $a>0$ the supremum of $M_s-a\langle M\rangle_s/2$
has upper tail at most $\e^{-av}$ at $v\ge0$, by the exponential
supermartingale. Choose $a$ larger than $4p+4$, then $\kap$
small. With $K$ the exponential of the positive part of this
supremum we obtain
\[
 \log(P/P_0)\le\log K+\epsilon s-3\int_0^s U^2/P\dd s'.
\]
This bounds the time integral for $r$ and, since $P\ge1$,
the positive term in the log derivative. Increasing $K$ by
a fixed factor proves \eqref{revbounds}.
\end{proof}

For $z=x+iy$ write $H_t(z)=f(F_t(z))|F_t'(z)|^d$. If the test
is supported in heights at most $b_1$, univalence and the
pre-Schwarzian bound $|F_t''/F_t'|\le C/y$ give
\begin{equation}\label{Hbound}
 |\partial_x H_t|\le C\|f\|_{C^1}
       \one_{\{Y_t\le b_1\}}\big(|F_t'|^{d+1}+y^{-1}|F_t'|^d\big).
\end{equation}
The same bound covers $|H_t|/y$. We record the domination
explicitly. For $0<y\le b_1$, $u=x/y$, the $L^2$ norm of the
right side of \eqref{Hbound} is bounded by
\begin{equation}\label{dom}
 C_{b_1}\|f\|_{C^1}(1+u^2)^C(1+y^{-1})
 \begin{cases}
      (1+t/y^2)^{-1/3},&0<t\le1,\\
      t^{-1}(1+y^{-1/10})(1+t/y^2)^{-1/3},&t>1 .
 \end{cases}
\end{equation}
Indeed $1+t/y^2\le 2K P_0\e^{(2+\epsilon)s}$ and
$(1-\epsilon)/(2+\epsilon)>1/3$. On $Y_t\le b_1$ one also
has $t\le C_{b_1}K P_0 y^{-\epsilon}$. Take a fixed sufficiently
high moment in Lemma~\ref{reverse}, for example $p=40$.
For $y>b_1$ the terms vanish. Multiplying by $y^{d-1}$ and
integrating in $y$ gives $C(1+|\log t|)$ for $t\le1$, by splitting
at $\sqrt t$, and $Ct^{-1}$ for $t>1$, apart from the displayed
test and $u$ factors. Both bounds are square integrable in time.

\subsection{Identifying the Stochastic Integral}
\begin{lemma}[Marking Before the Visit]\label{dual}
For $f\in C_c^2(\HH)$ we have
\begin{equation}\label{mart}
 N_\eta(f)-\E N_\eta(f)
   =\gamma\int_0^\infty R_{\kap,f}(t)\dd B_t,\qquad
 R_{\kap,f}(t)=\int_\HH G(w)\partial_x H_t(w)\dd^2w .
\end{equation}
\end{lemma}
\begin{proof}
The coefficient in \eqref{mart} belongs to $L^2(\dd t\,\dd\PP)$
by \eqref{mass} and \eqref{dom}, using Minkowski's inequality.
We justify the identification with the terminal content, where
pointwise Green martingales need not be uniformly integrable.

Mark the path by $N_\eta(\dd z)$ and disintegrate over
$G(z)\dd^2z$. Write $\PP^z$ for the path law of the marked curve
and $\tau$ for the time it visits $z$. For almost every $z$, on
the past at any rational $t$, the law with $\tau>t$ has density
$G_t(z)/G(z)$ relative to chordal SLE, by \eqref{G}. A single
exceptional set suffices, using countable generating classes.
Until the visit, It\^o's formula gives
\[
   \dd G_t(z)=-\gamma |g_t'(z)|^{2-d}G_x(Z_t(z))\dd B_t.
\]
For the drift, direct differentiation gives
$(\kap/2)G_{xx}+2\Re(1/w)G_x+2\Im(1/w)G_y
 -2(2-d)\Re(1/w^2)G=0$.

For detail on stopping, exhaust the state
$(Z_t(z),|g_t'(z)|)$ by compact boxes inside
$\HH\times(0,\infty)$, stopping at exit or a fixed terminal time
$T$. At exit before $T$ the marked point is still unvisited.
The stopped density identity follows by rounding the exit up to
rational mesh times, retaining only paths still inside a larger
box up to that rounded time. For each path continuous up to the
exit this extra restriction eventually disappears. On the
unmarked side the density in the larger box is bounded. Use
bounded convergence, initially for rational $T$. The exit times
increase to $\tau\wedge T$ under $\PP^z$, since the curve is
simple and the imaginary part tends to zero upon visiting $z$.
On the unmarked side a fixed interior point is almost surely
missed. This also follows for a.e.\ $z$ by zero planar area.

Let $Y_t=\int_0^{t\wedge T} H_s^*\dd B_s$ be the conditional
expectation martingale of a centered real or imaginary part of
$\exp(i\int_0^T h\dd B)$ for deterministic step functions $h$.
Use the explicit Gaussian version obtained by multiplying
$\exp(i\int_0^{t\wedge T}h\dd B)$ by
$\exp(-\int_{t\wedge T}^T h^2\dd r/2)$ before taking the part
and centering. This version is a bounded continuous path functional
also on the marked paths, and $H^*$ is bounded.
Applying the product formula
to the stopped density and $Y$ and then removing the stops gives
\begin{align*}
 \int f(z)G(z)\E^z Y_{\tau\wedge T}\dd^2z
  =-\gamma\,\E\int_0^T H_t^*
    \int f(z)|g_t'(z)|^{2-d}G_x(Z_t(z))\dd^2z\dd t .
\end{align*}
The absolute integrability on the right follows
from $|G_x(w)|\le C_\kap G(w)/\Im w$, the substitution $z=F_t(w)$,
and the $|H_t|/y$ estimate after \eqref{Hbound}.
On the left, the expression is $\E[Y_T N_\eta(f)]$.
Indeed the mass accumulated up to time $t$ is adapted and
continuous by \cite[(3.1)]{ps}. Approximate its Stieltjes integral
by right endpoints, project $Y_T$ there and pass to the limit
by boundedness and the finite mean mass. The mass after $T$
carries the factor $Y_T$.

Change variables on the right and integrate by parts in $x$.
For each $y>0$ the transformed test is zero at large $|x|$.
The two absolute integrability bounds justify this operation
after time integration. We obtain
$\gamma\E\int_0^T H_t^* R_{\kap,f}(t)\dd t$.
This duality identifies the terminal random variable even if
one starts only with its first moment. The resulting characteristic functions
determine the signed measures on all Brownian cylinders.
The content is measurable in the driving Brownian motion, proving
\eqref{mart}.
\end{proof}

\begin{proof}[A second proof of Lemma~\ref{dual} by height stopping]
This verification works entirely in the original Brownian
filtration. Take $f\ge0$, $C_c^2$, and let $C_t$ be the content
integral accumulated through time $t$. By \eqref{G} the martingale
$J_t=\E[N_\eta(f)\mid\mathcal F_t]$ agrees, at all rational times
simultaneously, with
\[
 J_t=C_t+A_t,\qquad A_t=\int f(z)G_t(z)\dd^2z .
\]
We use a continuous version of $J$. Indeed an integrable
terminal variable can be approximated in $L^1$ by bounded Brownian cylinder tests
with continuous conditional expectations, and Doob's maximal
inequality gives a subsequence converging uniformly on compacts
almost surely. The process $C$ is continuous and increasing.
These facts use the future mean and adaptedness, with no assertion
of uniform integrability at a single point.

Let $\tau_h(z)$ be the first time $\Im Z_t(z)\le h$, taking
$h$ below the support heights. Stop the local Green martingale
there. Integration over $z$ gives
\[
 M_t^h=\int f(z)G_{t\wedge\tau_h(z)}(z)\dd^2z
 =\E N_\eta(f)-\gamma\int_0^t\int_{\Im Z_s(z)>h}
        f(z)|g'_s(z)|^{2-d}G_x(Z_s(z))\dd^2z\,\dd B_s .
\]
The height decreases before the visit. On any fixed horizon $T$,
$|g'|$ is bounded by $\exp(2T/h^2)$ before stopping.
The Green function and its derivative are bounded at height
at least $h$, which justifies stochastic Fubini. After changing
variables to $w=Z_s(z)$, the inner integral is over $\Im w>h$.
Integration by parts horizontally gives the negative of the
coefficient in \eqref{mart} restricted to these heights. Thus
$M^h$ converges in $L^2$ of the supremum on $[0,T]$ to the
martingale $M$ with initial value $\E N_\eta(f)$ and coefficient
$\gamma R_{\kap,f}$, by \eqref{dom} and Doob's inequality.

On the other hand $M_t^h$ is the sum of its unhit integral
and $\int_{\tau_h(z)\le t}f(z)G_{\tau_h(z)}(z)\dd^2z$.
The unhit term increases to $A_t$ as $h\downarrow0$ at each
rational time, by simplicity and zero area. The second term
is increasing in $t$ for fixed $h$. Passing along a subsequence
shows that $M_t-J_t+C_t$ is increasing on the rationals,
hence everywhere by continuity. Consequently $M-J$ is a
continuous martingale of finite variation and starts at zero.
It vanishes. Let $t\to\infty$ using martingale convergence and
\eqref{dom}, and take differences of nonnegative tests for
general $f$. This proves \eqref{mart} independently of the
change of law at a visit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{chord}]
For fixed $t,y>0$ and $x\to0$, as $\kap\to0$ we have
$F_t(w)\to F_t^0(w)=\sqrt{w^2-4t}$ locally uniformly on $\HH$
with derivatives, using the branch in $\HH$. This follows
from the reverse equation on interior compact sets and Cauchy's
formula. At $w=iy$, put $v=\sqrt{y^2+4t}$. The derivative of
$F_t^0$ there is $y/v$, and the horizontal derivative of its
modulus vanishes. Thus $\partial_x H_t(iy)$ in the limit is
$(y/v)^2\partial_x f(iv)$.

Use $x=yu$ and couple the normalized measures proportional to
$p_\kap(u)\dd u$ so that $u\to0$ almost surely, independently
of the driving motion. The moment bounds \eqref{mass} and
\eqref{revbounds} give uniform integrability of the squared
integrands for fixed $y,t$ (use the same estimate with a higher
moment). Hence convergence holds in $L^2$ there. The integrated
bound \eqref{dom} gives convergence of the coefficient in
$L^2(\dd t\,\dd\PP)$, first integrating in $y$ and then in time.
Changing from $y$ to $v$ gives exactly \eqref{R}.
It\^o isometry, \eqref{mart} and \eqref{expect} finish the proof.
\end{proof}

\begin{lemma}[Tests on Several Annuli]\label{series}
Use a smooth partition of unity in $\log|w|$ by translates
$\chi(\log|w|-j)$, $j\in\Z$, with $\chi$ supported in $(-1,1)$.
Write $f_j$ for the pieces of a test supported in a fixed angular
sector compactly inside $\HH$. Put $r_j=\e^j$ and
$M_j=\|f_j(r_j\,\cdot)\|_{C^2}$. Then
\begin{align}
 \|N_\eta(f_j)-\E N_\eta(f_j)\|_2&\le C\gamma r_j^d M_j,\nonumber\\
 \left|\E N_\eta(f_j)-\int f_j(iy)\dd y\right|
           &\le C\kap(1+|j|)(r_j^d+r_j)M_j .\label{annuli}
\end{align}
Consequently \eqref{clt} holds for varying tests converging in
$C^2$ on compact sets, with limiting kernel \eqref{R} for the
limiting test, if $(1+|j|)(r_j^d+r_j)M_j$ has a summable majorant
independent of $\kap$. For tests chosen independently of the
chord, compact convergence in probability and a majorant bounded
by a tight factor suffice for convergence in probability of the
error in \eqref{clt}.
\end{lemma}
\begin{proof}
Scale to the unit annulus. The content scales by $r_j^d$ and
axis length by $r_j$, with
$|r_j^d-r_j|\le\kap |j|(r_j^d+r_j)/8$. This proves
\eqref{annuli}. For finitely many terms use Theorem~\ref{chord}
and the bounds on differences. The remaining tails are uniformly
small by the triangle inequality, also for the limiting stochastic
integral by isometry. For random tests condition first, restricting
the tight factor to a fixed large bound. The same argument
applies to the difference from a limiting random test independent
of the Brownian motion. Convergence of the full error is asserted
on that coupling.
\end{proof}

\subsection{Tests on Shrinking Disks}
\begin{lemma}[Uniform Local Moments]\label{bump}
Fix $0<c<C$ and $2\le p<\infty$. Suppose a smooth test $f$ in
$\HH$ is supported in $c\le y\le C$ and in a disk of radius
$h\le C$, with $|f|+h|\nabla f|\le C$. For all sufficiently small
$\gamma$,
\begin{equation}\label{smallball}
 \left\|N_\eta(f)-\int_0^\infty f(iy)\dd y\right\|_{L^p}
                          \le C_p\gamma .
\end{equation}
The constant is independent of $h$ and of the horizontal location.
\end{lemma}
\begin{proof}
In the mean, $y$ ranges over an interval of length at most $2h$.
Use $|f(y(u+i))-f(iy)|\le C'|u|/h$ and \eqref{mass}. This gives
the required estimate for the mean, without a second derivative.

By the Burkholder--Davis--Gundy inequality and Minkowski it
suffices to bound $\|R_{\kap,f}(t)\|_{L^p}$ in $L^2(\dd t)$.
The part of $\partial_x H_t$ containing the derivative of the
conformal factor obeys \eqref{dom} with $\|f\|_\infty$ and
$L^p$ instead of $L^2$, taking a higher fixed moment in
Lemma~\ref{reverse}. For the other part fix $u$ and
$Y\le y\le 2Y$, $Y\le C$. Subdivide this interval into at most
$C'(1+|u|)$ pieces so that each ray segment $y(u+i)$ stays
within $Y/8$ of a representative $w_0$ on it. Koebe distortion
on the disk of radius $Y/2$ about $w_0$ bounds $|F_t'|$ there
on the segment by a constant times $|F_t'(w_0)|$, and bounds
image distances below by a constant times this derivative times
source distance. For the latter assertion apply the growth
theorem centered at either point in the segment on a disk of
radius $Y/2$. In particular
\[
 \int_{\text{piece}}\one_{\{F_t(y(u+i))\in\supp f\}}
                         |F_t'(y(u+i))|\dd y\le C'h .
\]
If the support is met, $\Im F_t(w_0)\le C''$ by Harnack.
Thus the gradient term on this piece, after integration against
$y^{d-1}\dd y$, is bounded by
$C'|F_t'(w_0)|^d\one_{\{\Im F_t(w_0)\le C''\}}$.
This cancels the full $h^{-1}$.

By \eqref{revbounds} its $L^p$ norm is at most a polynomial
in $1+|u|$ times
\[
 C_p(1+t/Y^2)^{-1/3}
  \begin{cases} 1,&t\le1,\\ t^{-1}(1+Y^{-1/10}),&t>1.\end{cases}
\]
The sum over dyadic $Y$ is $O(1+|\log t|)$ below time one
and $O(t^{-1})$ above it, since $2/3>1/10$. Sum the pieces
and integrate the polynomial in $u$ by \eqref{mass}.
These time bounds prove the claim.
\end{proof}

\section{Calibration in Slit Domains}\label{unit}
\subsection{Comparing the Two Contents}
Write $I_\kap=\int_0^\pi\sin^{8/\kap}v\dd v$. To remove any
ambiguity about tube factors, compare the \emph{future} means
in a standard chordal chart. For ordinary Euclidean content $M$
the density at time $t$ is \eqref{G} with $A_\kap$ replaced by
$c_\kap^{\mathbb H}$. This follows by the domain Markov property,
conformal covariance and \cite[Proposition 2.8]{zhan}, equivalently
the marking formula of \cite[Theorem 4.1]{decomp}. The content
on compact subarcs is local and has no atoms. For each compactly
supported continuous test the two accumulated processes, after
rescaling by these constants, therefore differ by a continuous
martingale of finite variation starting at zero. Indeed the
conditional means of the terminal difference are precisely the
accumulated difference, by cancellation of the remaining means.
Continuity and adaptedness follow from the content construction
in \cite{lr} and \cite[(3.1)]{ps}, first on subarcs and then
for continuous tests. Both terminal variables are integrable.
The accumulated difference vanishes identically, and martingale
convergence gives the same conclusion for the terminal difference. A countable determining
class gives the measure identity
\begin{equation}\label{compare}
 b_\kap m_\xi=\frac{A_\kap}{c_\kap^{\mathbb H}}M_\xi,
 \qquad \frac{A_\kap}{c_\kap^{\mathbb H}}
       =\frac{b_\kap D_\kap}{2}.
\end{equation}
The second equality uses \eqref{green} and $A_\kap=b_\kap 2^{-\alpha}/I_\kap$.

\lead{A convention check.}
There appears to be a reciprocal factor in the conversion
printed in \cite[Corollary 3.2, arXiv v2]{ps}. Denote the disk
hitting limit on the right of (3.3) there by $P_\kap^{\rm hit}$.
Map the disk center to $i$ and average the endpoint angle with
density $\sin\theta/2$. The Euclidean Green estimate, with the
same uniform bound as in Lemma~\ref{hit}, gives
\[
 P_\kap^{\rm hit}=2^\alpha c_\kap^{\mathbb H}I_\kap/2=1/D_\kap,
 \qquad
 m_\xi=\frac{1}{2P_\kap^{\rm hit}}M_\xi .
\]
Indeed the conformal radius of the disk at zero is one, and
the mean density there of one-sided conformal content, after
the same angle average, is $1/2$ by (3.2) there. Thus
the multiplier $P_\kap^{\rm hit}/2$ in that version would give
a different first moment, since $D_\kap\to1/2$. We use
\eqref{compare} throughout. The quantum identity below uses
one-sided conformal content directly.

For rooted loops set
\begin{equation}\label{flat}
 c_\kap=e^{\kap c_0/8}\frac{A_\kap}{c_\kap^{\mathbb H}},
 \qquad N_\eta=c_\kap M_\eta,\qquad Q_\eta=g^{d/2}N_\eta .
\end{equation}
Hence $c_\kap\to1/2$ by \eqref{Dlim}. This notation distinguishes
the flat loop measure from the chordal unit \eqref{norm} by the
round variance factor. For any direct similarity $T$ with spherical
derivative $j_T=|T'|\sqrt{(g\circ T)/g}$,
\begin{equation}\label{move}
 Q_{T\eta}=T_*(j_T^d Q_\eta).
\end{equation}

In the normalization of \cite[(4.4)]{zhan}, for $p\in\C$,
\begin{equation}\label{palm}
 \nroot_\kap(\dd\eta)N_\eta(\dd p)
       =c_\kap\,\pr_\kap^{p}(\dd\eta)\dd^2p .
\end{equation}
After starting at $p$, this is a two-sided whole-plane SLE
through infinity. Let $\eta^+$ be the outgoing arm and
$\eta^-$ the reversal of the incoming arm, both from $p$ to
infinity. By reversibility and resampling in \cite[\S2.2]{zhan}
each has the whole-plane $\mathrm{SLE}_\kap(2)$ law and,
conditionally on either, the other is chordal SLE in its complement.

\begin{lemma}[Calibration in a Slit]\label{cal}
Let $\psi:\HH\to\C\setminus\eta^+$ take $0,\infty$ to
$p,\infty$. Conditionally on $\eta^+$ write
$\eta^-=\psi(\xi)$ for a standard chordal SLE $\xi$ independent
of $\eta^+$. Then the flat measure on the second arm is
\begin{equation}\label{slitunit}
             N_\eta|_{\eta^-}=\e^{\kap c_0/8}\psi_*(|\psi'|^d\,b_\kap m_\xi),
               \qquad c_0=\log2-1/2 .
\end{equation}
The same assertion holds with the arms interchanged.
The analogous formula holds on the remaining chord after the
capacity cutoff $H_a$, with its two specified prime ends.
\end{lemma}
\begin{proof}
On open subarcs of the remaining chord Euclidean content
transforms with power $d$ by \cite[Lemma 2.6]{zhan}. Exhaust by
compact subarcs of its open parameter interval. Each such subarc
lies a positive distance from the conditioning slit, and the
endpoints have zero mass. Now apply \eqref{compare} conditionally
on the slit. This proves the two assertions. In particular
there is no requirement of a derivative on the slit boundary.
\end{proof}

\subsection{Checking the Quantum Unit}
For an independent round GFF and scaled field $\gamma X$, the
two disk lengths pushed to the trace have the common value
\begin{equation}\label{ambient}
       \lambda_\eta^0(\dd w)={:}e^{\gamma X(w)/2}{:}\,Q_\eta(\dd w).
\end{equation}
Here and throughout we use measures on open arcs extended by
zero at marked endpoints. We give details of this identification
separately from the preceding comparison of SLE measures.

Work conditionally on the initial arc for $H_a$ and in a
remaining chordal chart $\psi$. Let $\mathsf Q=2/\gamma+\gamma/2$
and let $Y=(X+(\mathsf Q/2)\log g)\circ\psi+\mathsf Q\log|\psi'|$.
On relatively compact subsets of $\HH$ the plane power chaos
applied to the chord is
\begin{equation}\label{planechaos}
 \lim_{\epsilon\downarrow0}
   \epsilon^{\kap/8}e^{\gamma Y_\epsilon(z)/2}b_\kap m_\xi(\dd z).
\end{equation}
In these coordinates the variance of the averaged Gaussian part is
\[
 \log(1/\epsilon)-\log|\psi'|-\tfrac12\log(g\circ\psi)+c_0+o(1).
\]
The two exponents left by Wick ordering are
$\gamma\mathsf Q/2-\kap/8=d$ on $|\psi'|$ and
$\gamma\mathsf Q/4-\kap/16=d/2$ on $g\circ\psi$.
The remaining scalar is $e^{\kap c_0/8}$. By \eqref{slitunit}
the pushforward of \eqref{planechaos} is therefore \eqref{ambient}.
For the validity of this calculation one can first work on compact
sets with a power bound on $M_\xi$ of exponent greater than
$\kap/4$. Lemma~\ref{balls} below supplies it almost surely using
only the content formulas above. Smooth chart changes preserve the
local bound. Mixed second moments of the Wick factors are bounded
by $C|w-z|^{-\kap/4}$ on a compact chart. At distances up to
twice the larger averaging radius, integrate the logarithm on the
larger circle, whose mass in relative balls of radius $r$ is
$O(r)$. At larger distances use distance comparison, increasing
the cutoff constant for distorted circles. The integrable bound
and off-diagonal convergence justify the Wick limit in $L^2$.

To identify the two boundary lengths, use an interior disk
in the chordal chart and a free boundary GFF $\Gamma$ in $\HH$.
The fields $Y$ and $\Gamma$ can be coupled to differ by a continuous
function on smaller disks. Indeed, condition on the slit map,
use the common zero boundary GFF in the disk in the domain Markov
decomposition, and absorb the harmonic remainders and pinning
constants into the difference. Both fields have the same
coefficient of the interior logarithm. The chord remains
independent. A continuous shift multiplies both lengths by
the same continuous factor, even for a random difference in
this coupling. One can localize on countably many interior
disks and exhaust the subarcs.

For $\Gamma$ the quantum length on each side of the chord is
exactly \eqref{planechaos} with $Y$ replaced by $\Gamma$, by
\cite[Theorem 1.2, (1.3)--(1.4)]{ps}. To see that this compares
the same boundary coordinates, restrict to a compact subarc before a rational time $T$ and away from the initial
point. The finite-slit chart and the chart of the completed
side of the loop agree up to a conformal change near that boundary
interval. Indeed they parametrize the same side locally, and their
transition extends across the real interval by prime-end
continuity and reflection, with positive derivative. The changes
can depend on the path. In the finite-slit chart the transformed
field is a free boundary GFF plus a function continuous near
each such interval, by \cite[Theorem 2.8]{ps}. The logarithmic
terms at zero and the continuous inverse chart away from zero
give continuous corrections there. Apply the simultaneous boundary
coordinate rule of \cite[Theorem 4.3]{sw} on smaller half disks
with rational centers and radii, using the free and harmonic
decomposition on their diameters. Here one takes a countable collection of small deterministic
half disks in the finite-slit coordinate, covering the open
real intervals. Whenever the inverse transition is defined on
the closure of such a half disk, the inverse image is bounded
and the distinguished diameter pulls back to a straight segment
with positive derivative. The almost sure simultaneous assertion
on these countably many disks suffices.
This proves the comparison also in the random chart.
The semicircle renormalization has no additional constant.
The equality transfers to $Y$ by the local continuous shift.
Use a countable sequence of cutoffs $a\downarrow0$ to exhaust
the loop off the root. For each fixed cutoff its endpoint is
covered by an earlier cutoff. Consistency on overlaps follows
from \eqref{ambient}. This proves the claimed disk convention
on the trace. We can check the missing point without changing the
normalization of either field. Choose disk charts measurably
from the oriented trace alone, for instance using a countable
dense set of interior centers and fixing the derivative argument.
The preceding local comparison holds in these charts, and indeed
in every disk chart by the simultaneous coordinate rule. By
round rotations and \cite[Theorem 4.1]{zhan} it holds off the
root for each fixed root $z$, for $\mu^1_z$ times the independent
field law almost everywhere. Round arclength factors and
$g^{d/2}M$ are invariant under the corresponding transport.
Now use \cite[Theorem 4.2, (4.6)]{zhan} in the form
\[
 \mu^0(\dd\eta)M_\eta(\dd z)=\mu^1_z(\dd\eta)\dd^2z .
\]
Thus for almost every unrooted loop and field, the comparison
holds off $z$ for content-almost every $z$. Two distinct such
points suffice to cover the whole loop since content is positive
and diffuse. In particular the local boundary limits agree on
overlaps and there is no missing atom. Use the same identity in
reverse and rotate a root of full validity to infinity. This
recovers the full-boundary assertion, consistently with the
unrooted construction in \cite[after Lemma 3.6]{ahs}.
For the singular deterministic shifts we use truncation away
from the marks followed by exhaustion. Finiteness is checked
in Lemma~\ref{gamma}.

\clearpage
\section{A Whole-Plane Arm on Many Scales}\label{arm}
In this section take $p=0$. Parametrize a whole-plane arm
$\alpha$ by logarithmic capacity $t\in\R$. Its exterior map
$g_t$ has derivative $\e^{-t}$ at infinity in the leading
coefficient convention. Write $\lambda(t)$ for a continuous
driving angle, $\Theta=\lambda(0)$ modulo $2\pi$, and
$\mathcal T_\gamma=\log(1/\gamma)$. The angle $\Theta$ is uniform and
independent of the rotated arm by rotation invariance.

\begin{lemma}[Angular Control]\label{armbound}
Fix any $M<\infty$. With probability tending to one, all points of
the arm with $|\log|w||\le M \mathcal T_\gamma$ lie on a single continuous
lift of its argument satisfying
\begin{equation}\label{armangle}
       |\arg w-\Theta|\le C_\gamma\gamma(1+|\log|w||)^2,
                       \qquad C_\gamma=\tight(1).
\end{equation}
The same holds separately for the two arms under $\pr_\kap^0$.
Their two driving directions at time zero differ by
$\pi+o_{\PP}(1)$ modulo $2\pi$.
\end{lemma}

\begin{proof}
\lead{The driving angle.}
The stationary gap $X$ has density proportional to
$\sin(x/2)^{8/\kap}$ on $(0,2\pi)$, and
$\dd\lambda=\gamma\dd B+\cot(X/2)\dd t$,
$\dd X=\gamma\dd B+2\cot(X/2)\dd t$,
in the increment convention of \cite[(3.2)--(3.6)]{zhan}.
Stationarity follows from scale invariance and the density
from zero flux. Integrating the density gives
$\E\cot^2(X/2)=\kap/(8-\kap)$. Thus on every unit interval
the expected oscillation of $\lambda$ is at most $C\gamma$
by the Brownian maximum bound. Summing the unit oscillations
with weights $(1+|j|)^{-2}$, $j\in\Z$, gives a tight random
variable $K_\gamma$ with
\begin{equation}\label{drive}
   |\lambda(t)-\lambda(0)|\le K_\gamma\gamma(1+|t|)^2
                                  \qquad(t\in\R).
\end{equation}

\lead{An escape estimate.}
At any deterministic time $j$, invert the exterior coordinate.
The future of the arm is radial $\mathrm{SLE}_\kap(2)$ to zero
with the force point at the image of the starting point, by
\cite[\S2.2]{zhan}. Its radial time is $t-j$ by the derivative
at infinity. We claim that for a fixed $D>1$ and $c>0$,
\begin{equation}\label{exit}
 \PP\{\exists t\ge j+D:\ |g_j(\alpha(t))|\le 12\}
                                    \le C\e^{-c/\kap}.
\end{equation}
Here are details of uniformity in $\kap$. Relative to ordinary
radial SLE with initial gap $x$, the force-two density at horizon
$u$ is at most $\e^{u/4}\sin(x/2)^{-2/\kap}$.
Indeed under ordinary radial SLE the gap drift is $\cot(X/2)$.
For $f(x)=\sin(x/2)^{2/\kap}$,
$\kap f'/f=\cot(x/2)$ and its generator divided by $f$ is
$-1/4+(3/(2\kap)-1/4)\cot^2(x/2)$. The stochastic exponential
is the ratio $f(X_u)/f(x)$ times the exponential of minus the
integrated generator ratio. Localization at the endpoints
is removed by the divergent scale integrals for both diffusions
for small $\kap$. The average of the initial factor is bounded
by the ratio of the sine integrals with powers $6/\kap$ and
$8/\kap$.

Choose an integer $n$ with $\e^{-n}<1/12$.
By time $m$ the ordinary radial trace has reached radius
$\e^{-m}$ or smaller, since distance from zero to the boundary
is at most the conformal radius. The radial estimate in the proof
of \cite[Theorem 4.6, p.\ 37]{ap} bounds the probability of
returning to radius $\e^{-n}$ afterwards by
\[
          C\exp\{(C_0-(8-\kap)(m-n)/2)/\kap\},\qquad m>n .
\]
Apply the preceding density bound at $m+1$ for the return
during $[m,m+1]$ and sum over $m\ge D$, taking the integer
$D$ sufficiently large. This proves \eqref{exit}.

The exterior inverse satisfies
$|g_j^{-1}(w)-\e^j w|\le5\e^j$ for $|w|\ge1$.
Indeed the initial arc lies in the disk of radius $4\e^j$
by Koebe applied after inversion. Use the maximum principle
on the analytic difference, including infinity. By a union
bound we can exclude all returns in \eqref{exit} at all integer
$j$ with $|j|\le (M+2)\mathcal T_\gamma+2D$.
If $|\log|\alpha(t)||\le M \mathcal T_\gamma$, then $t$ is in this
enlarged interval up to a fixed additive constant. The lower
bound follows from Koebe and the upper bound follows by applying
the escape estimate at $j=\lceil M \mathcal T_\gamma\rceil$.
Using $j=\lfloor t-D\rfloor$ now gives
\begin{equation}\label{radcomp}
       7\e^{t-D-1}\le|\alpha(t)|\le4\e^t .
\end{equation}

\lead{Passing to the trace.}
For each such $t$ put
$u(r)+i v(r)=\log g_{t-r}(\alpha(t))$, $r>0$, with
the lift chosen from the tip. More precisely, begin at
$g_t^{-1}(\e^{\delta+i\lambda(t)})$ for $\delta>0$ and let
$\delta$ decrease to zero. By continuity of $g_t^{-1}$ at the
tip preimage this gives the desired point at every $r>0$.
The angular trapping argument below starts at positive height,
where its initial angle is exactly $\lambda(t)$, and passes to
the limit. Thus it does not require a uniform tip derivative. The exterior
equation gives
\begin{equation}\label{angular}
 u'=\frac{\sinh u}{\cosh u-\cos(v-\lambda(t-r))},
 \qquad
 v'=\frac{-\sin(v-\lambda(t-r))}
              {\cosh u-\cos(v-\lambda(t-r))}.
\end{equation}
For $0\le r\le D+1$ the angle stays between the extreme driving
angles on this interval whenever their oscillation is less than
$\pi$. This follows at the endpoints of that interval of angles
from the sign of $v'$. By \eqref{drive} this condition holds simultaneously
on the enlarged time range with probability tending to one.
At $r=t-\lfloor t-D\rfloor$ we have $u\ge\log12$.
Since $u'\ge\tanh(u/2)$, at $r\ge D+1$ the reciprocal
denominator in \eqref{angular} is bounded by $C_D\e^{-r/2}$.
Use $|\sin(v-\lambda)|\le |v-\lambda(0)|+|\lambda-\lambda(0)|$,
\eqref{drive}, and Gronwall's inequality. This gives
\[
 \sup_{r\ge0}|v(r)-\lambda(0)|
             \le C_D K_\gamma\gamma(1+|t|)^2 .
\]
As $r\to\infty$, $\e^{t-r}g_{t-r}(\alpha(t))\to\alpha(t)$
by the same exterior map bound. The estimate holds throughout
$[-M \mathcal T_\gamma-\log4,\lceil M \mathcal T_\gamma\rceil+D]$ by the same
choice $j=\lfloor t-D\rfloor$ in the escape bound.
This interval contains all visits to the band and the angular
error is uniformly $o_{\PP}(1)$ on it. It thus picks a common
lift there. Equation \eqref{radcomp}
proves \eqref{armangle}.

Finally the two arms converge jointly to opposite rays up to
rotation. For completeness, stop the first one at capacity
$r_0$ in length units. In the inverted exterior disk the two
remaining arms to the center each have the radial law just used.
The stationary gap tends to $\pi$. On any fixed horizon the
ordinary radial LDP \cite[Theorem 1.2]{ap} forces convergence to
a radius, and the averaged density bound transfers this to both
arms. The return argument with arbitrary fixed $n$ controls the
tails. Inverting back, the exterior inverse differs from scaling
by at most $5r_0$, and the discarded initial arc lies in
$|w|\le4r_0$. Send $r_0$ to zero. Comparing with \eqref{armangle}
on the unit circle gives the last assertion. No independence of
these two radial arms is used.
\end{proof}

\section{The Slit Domain in Logarithmic Coordinates}\label{strip}
We need derivative bounds inside a slit domain. There is no
claim about derivatives at individual boundary points.
Write $E=\e^{i\Theta}$ for the first direction in
Lemma~\ref{armbound}, put the mark at zero, and rotate by $E^{-1}$.
For $S=\{\zeta:0<\Im\zeta<\pi\}$ choose the slit map $\psi$
in these rotated coordinates so
\[
       P(\zeta)=\log\psi(\e^\zeta):S\longrightarrow\Omega .
\]
The domain $\Omega$ lies between a lift of the first arm and
its translate by $2\pi i$. The lift is oriented towards larger
real parts at its positive end. The branch is chosen so the middle
contains $i\pi$. Normalize the inverse $q=P^{-1}$ by
$\Re q(i\pi)=0$. All assertions about this choice are on the
events where it is possible. An arbitrary measurable normalization
depending on the slit alone can be used otherwise.

\begin{lemma}[Interior Estimates in the Strip]\label{chart}
Fix $M>0$. With probability tending to one, on
$|\Re w|\le (M+2)\mathcal T_\gamma$, $\pi/4\le\Im w\le7\pi/4$,
\begin{align}
 |q(w)-w/2|&\le C_\gamma\gamma(1+|\Re w|)^3,\nonumber\\
 |q'(w)-1/2|+\sum_{j=2}^4|q^{(j)}(w)|
           &\le C_\gamma\gamma(1+|\Re w|)^2 .\label{logq}
\end{align}
Here and below $C_\gamma$ denotes tight factors, which may
change from one bound to the next. The analogous estimates
hold for $P(\zeta)-2\zeta$ with $|2\Re\zeta|\le (M+1)\mathcal T_\gamma$
and $\pi/4\le\Im\zeta\le3\pi/4$.
In particular the image of the vertical ray $\e^{x+i\pi/2}$
in the half-plane can be parametrized on the physical band
$|\log r|\le M \mathcal T_\gamma$ by
\begin{equation}\label{axis}
 -r\e^{i\gamma a_\gamma(\log r)},\qquad
    |a_\gamma^{(j)}(s)|\le C_\gamma(1+|s|)^2,\quad 0\le j\le2 .
\end{equation}
For both slit choices the other arm on this band has a preimage
in $|\arg w-\pi/2|<\pi/8$ in $\HH$ with probability tending to one.
\end{lemma}
\begin{proof}
Lift the slit along its continuous parametrization. It is a
proper simple line from left to right, and its translates are
disjoint because the original arm is simple. The covering map
identifies the region between consecutive lifts with the slit
complement. In a much larger slab $|\Re w|\le M' \mathcal T_\gamma$,
\eqref{armangle} controls all visits of one lift by
$C_\gamma\gamma(1+|\Re w|)^2$ in absolute imaginary part.
The translate satisfies the same bound about $2\pi$. The
middle rectangle between these error bands is in $\Omega$.
Indeed each proper lift separates the high and low parts of
the slab along any vertical crosscut extending beyond both
error bands for that lift. Equivalently, its signed crossing
number of a vertical line across the slab is one from left
to right. This argument only uses the component between the
two consecutive lifts, and permits backtracking. In the slab the
portion of this component adjoining the middle rectangle is
bounded in height between $-1$ and $2\pi+1$ for small $\gamma$.
To see this directly, the initial and final pieces outside the
slab lie to its left and right after taking the intervening time
interval in the proof of Lemma~\ref{armbound}. A point of the
central slab above the entire intervening upper lift or below
the entire intervening lower lift can be joined vertically to
the corresponding end at infinite height on its vertical line.
The side is determined by deforming the intervening lift to
a horizontal crossing there, keeping the point and the outside
pieces fixed. This gives the claimed inclusion.

The imaginary part of $q$ is in $(0,\pi)$ with boundary data
zero on the lower lift and $\pi$ on the upper one, by boundary
correspondence and orientation. Thus
$V(w)=\Im(q(w)-w/2)$ is harmonic, bounded on the slab and on
the two lifts satisfies
$|V(w)|\le C_\gamma\gamma(1+|\Re w|)^2$. For an interior point
with real coordinate $s$, harmonic measure of boundary at
horizontal distance at least $j$ is at most $C\e^{-c j}$
up to the vertical ends. For example use the barrier
\[
     C\frac{\cosh(c(\Re w-s))}{\cosh(cj)}
                        \cos(c(\Im w-\pi))
\]
on the part within distance $j$, with $c>0$ so small that
the cosine is bounded below there. The maximum principle
gives the estimate also on an irregular side. Sum over unit
intervals and take $M'$ so large that the end contribution
is $O(\gamma^2)$ on $|s|\le (M+3)\mathcal T_\gamma$. This proves
$|V|\le C_\gamma\gamma(1+|s|)^2$ on the middle region.
Interior harmonic estimates and the Cauchy--Riemann equations
give \eqref{logq}, integrating along the middle from $i\pi$
for the real part. The proof works on any fixed smaller interior
height band.

On circles of small fixed radius about $2\zeta$ the error in
$q(w)-w/2$ tends uniformly to zero. Rouch\'e's theorem and
differentiation of the inverse give the estimates for $P$.
Its imaginary error has the sharper quadratic bound from $V$.
The real coordinate along the middle has derivative $2+o(1)$.
Solving for this coordinate gives \eqref{axis}, including the
derivative estimates. Finally the other arm has angles
$\pi+o_{\PP}(1)$ uniformly in the physical band, by
Lemma~\ref{armbound}. Use \eqref{logq} and then interchange arms.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.92cm,y=.82cm,>=Latex]
 \fill[sea!5] (-.05,0) rectangle (5,2.6);
 \draw[thick,ink,->] (0,0)--(5,0);
 \draw[thick,ink,->] (0,2.6)--(5,2.6);
 \draw[thick,brick,dashed,->] (0,1.3)--(5,1.3);
 \node[below,ink,font=\small] at (2.5,-.12) {$S$};
 \node[above,ink,font=\small] at (2.5,2.63) {$\Im\zeta=\pi$};
 \draw[->,thick,ink] (5.45,1.3)--node[above] {$P$}(6.85,1.3);
 \begin{scope}[shift={(7.3,0)}]
 \fill[sea!5] (0,.12) ..controls(1,.45) and(2,-.32)..(3,.02)
     ..controls(4,.34) and(4.5,-.07)..(5,.05)--(5,2.65)
     ..controls(4.5,2.53) and(4,2.94)..(3,2.62)
     ..controls(2,2.28) and(1,3.05)..(0,2.72)--cycle;
 \foreach \y in {0,2.6}{
 \draw[thick,ink,->,shift={(0,\y)}] (0,.12)
  ..controls(1,.45) and(2,-.32)..(3,.02)
  ..controls(4,.34) and(4.5,-.07)..(5,.05);}
 \draw[thick,brick,dashed,->] (0,1.4)..controls(1.8,1.39) and(2,1.17)..(3,1.28)
     ..controls(3.7,1.37) and(4.2,1.35)..(5,1.35);
 \node[below,ink,font=\small] at (2.5,-.12) {$\Omega$};
 \node[above,ink,font=\small] at (2.5,2.7) {translated lift};
 \end{scope}
\end{tikzpicture}
\caption{The center of the strip maps to the dashed curve in
\eqref{axis}. The two boundary lifts differ by $2\pi i$.
The vertical scales differ in the two schematic panels.}
\end{figure}

\section{Length and Trace Estimates on Shrinking Disks}\label{control}
Write $\negl$ for a quantity bounded by $C_m\gamma^m$ for each
fixed $m>0$ and all sufficiently small $\gamma$, with the
threshold allowed to depend on $m$. This notation will be used for
exceptional mass as well as probability. It survives multiplication
by every fixed power of $1/\gamma$.

\begin{lemma}[Ball Bounds]\label{balls}
For every $\beta\in(0,1)$ and sufficiently small $\gamma$, almost
every loop has a finite constant in
\begin{equation}\label{frost}
 Q_\eta(B_g(x,r))\le C r^\beta,\qquad x\in\Sph,\quad 0<r\le4 .
\end{equation}
A sufficiently large fixed constant suffices outside a set of
$\nroot_\kap$-mass $\negl$.
\end{lemma}
\begin{proof}
For a flat ball we claim, for any fixed $p\ge2$ and $u\ge1$,
\begin{equation}\label{flatball}
 \nroot_\kap\{N_\eta(B(z,r))>C_0u r^d\}
               \le C_p\gamma^p u^{-p}r^\alpha .
\end{equation}
By similarity it suffices to take the unit ball at zero.
Take a fixed cutoff $a<1/32$ as in Lemma~\ref{hit}. On $H_a$
choose the map $\psi:\HH\to U$ of the remaining chord so
$\psi^{-1}(0)=x+i$, by dilation. On $B(0,2)$ the inverse has
derivative comparable to $a$, since its modulus at zero is
$2a$ and the domain contains $B(0,1/(4a))$. Its image lies
in a disk of bounded radius about $x+i$ with height bounded
above and below, by distortion (decrease $a$ if necessary).
The same holds for the first two derivative bounds needed on
the forward map there, with constants depending only on $a$.
Pull back a smooth cutoff of the unit disk inside $B(0,2)$
and include the derivative power and scalar of \eqref{slitunit}.
Its axis integral is uniformly bounded even when $|x|$ is large.
Apply Lemma~\ref{bump} and Markov conditionally, and integrate
using \eqref{cutmass}. This proves \eqref{flatball} with $C_0$
independent of $p$.

Cover the bounded center region and the shells $|w|\asymp2^j$,
$j\ge1$, using planar nets of mesh $2^{j-k}$, $k\ge0$,
with $j=0$ in the center. At most $C2^{2k}$ balls of a fixed
multiple of this mesh suffice, using overlapping enlarged balls.
On the shell the density converting $N$ to $Q$ is $O(2^{-2dj})$.
Use \eqref{flatball} with $u=U2^{(d-\beta)(j+k)}$, $U\ge1$.
The mass of failures is at most
\[
 C_p\gamma^p U^{-p}
  \sum_{j,k\ge0}2^{\alpha(j-k)+2k-p(d-\beta)(j+k)} .
\]
Take $p$ sufficiently large. Each successful net ball restricted to
the shell has $Q$-mass at most $CU2^{-\beta(j+k)}$. A round ball
of radius much smaller than its distance to infinity is covered
by a bounded number at comparable spherical scale in adjacent
shells. For a ball within a constant times its radius of infinity
sum the whole shells starting at $2^j\gtrsim1/r$. This also
controls the total mass. Take $U=1$ or send $U$ to infinity,
respectively. For the local power bound used in Section~\ref{unit},
the almost sure loop bound just proved
restricts to every compact subset of the remaining domain.
Pull it back there and condition on the initial arc. An exhaustion
and \eqref{slitunit} give the almost sure local assertion for a
standard chord.
\end{proof}

\begin{lemma}[Trace and Length on a Bounded Set]\label{compareline}
Fix $0<\epsilon<1/4$ and a disk $B(0,R)$. Put
$\tau=\gamma^{1-\epsilon/2}$ and $h_0=\gamma^{1-\epsilon}$.
Among loops hitting the disk, except for mass $\negl$, there is
an oriented line $L'$ with the following properties.
\begin{enumerate}[label=(\roman*)]
\item On $B(0,2R)$ the trace is within $\tau$ of $L'$ and
the sides agree outside this tube.
\item For any prescribed family of at most $\gamma^{-C}$ smooth
tests supported in $B(0,2R)$, each in a disk of radius $h$,
$0<h\le 4R$, with $|f|+h|\nabla f|\le C$, one has
\begin{equation}\label{patch}
 \left|N_\eta(f)-\int_{L'}f\,|\dd w|\right|\le\tau .
\end{equation}
One may also require that on any fixed smaller disk,
$N_\eta(B(x,h))\le C_R h$ for $h_0\le h\le R$.
\item At all scales $h_0\le t\le R$ and centers $x$ in the smaller
disk, the integrals of $\phi((w-x)/t)$ against $N_\eta$ and
line length differ by $o(t)$ for each fixed smooth compactly
supported $\phi$ whenever the rescaled support stays in that
smaller disk. The assertion holds along arbitrary sequences
of centers, scales and rotations.
\end{enumerate}
The line may be chosen to approach the oriented trace in based
uniform distance outside sets of mass $\negl$, in the sense of
each fixed tolerance.
\end{lemma}

\begin{proof}
\lead{From a marked curve to a loop.}
First we show that some fixed annulus $\mathcal A$ at distance
greater than $20R$ from zero carries $N$-mass at least $c>0$
except for mass $\negl$ among loops hitting the disk.
Choose $a$ in $H_a$ very small compared to $1/R$. Write the
remaining map as the composition of a half-plane to disk map and
the normalized disk map of conformal radius $1/a$ at zero.
For endpoint gaps close enough to $0$ or $2\pi$ the probability
of hitting the disk is exponentially small, uniformly in the
initial arc. Indeed in the inverted exterior formula of
Proposition~\ref{linelaw} the image of a fixed tube about the
standard geodesic is then in $|z|\le 2a$ before the exterior
map error $5a$, whereas a hit requires radius at least $1/R$.
For the remaining gaps the half-plane to disk maps can be taken
in a compact family, by using just the rotations and the displayed
M\"obius transformations there. For a fixed $v>0$ small enough,
a disk of radius $v/4$ about $iv$ is mapped into
$1/2<|z|<1-c_v$ uniformly. The normalized disk map takes this
set into $1/(8a)\le |w|\le C_v/a$ by Koebe, and has derivative
bounded above and below there. Choose $\mathcal A$ to include
these images. A smooth nonnegative bump on the small disk with
positive axis integral, \eqref{slitunit} and \eqref{smallball}
prove the lower bound. For any failure event $E$ among hitting
loops, \eqref{palm} now gives
\begin{equation}\label{transfer}
 \nroot_\kap(E)\le \negl+
              c^{-1}c_\kap\int_{\mathcal A}\pr_\kap^p(E)\dd^2p .
\end{equation}
The exceptional term is independent of $E$.

\lead{Improving the angular bounds.}
For each fixed $p_0\ge2$ the stationary sine density in
Lemma~\ref{armbound} gives
$\|\cot(X/2)\|_{p_0}\le C_{p_0}\gamma$ by the beta integral.
Minkowski and the Brownian maximum estimate give a uniform
$p_0$-moment for $K_\gamma$ in \eqref{drive}. Remove the event
$K_\gamma>\gamma^{-\epsilon/8}$ for either arm, and the escape
failures in that lemma, with total probability $\negl$.
Use a fixed band containing all radii from the mark to
$B(0,3R)$ as well as $[1/2,2]$. Equations \eqref{armangle}
and \eqref{logq} then hold there with errors
$O(\gamma^{1-\epsilon/8})$. Only the bounds for the map of
each separate slit are used at this point. They follow from
the deterministic proof with the larger logarithmic band and
an end error $O(\gamma^2)$.

In the chart of the first slit test the other chord with a bump
of radius $\gamma^{1-\epsilon/4}$ centered at $i$ and with axis
integral a positive multiple of that radius. Lemma~\ref{bump}
shows it is visited except with probability $\negl$.
The image of the visit is within $O(\gamma^{1-\epsilon/4})$
of $-1$ in the rotated coordinates by Lemma~\ref{chart}.
Thus the two driving angles differ from opposite by at most
$O(\gamma^{1-\epsilon/4})$. This argument uses no conditioning
on the angular bounds for the resampled chord. We take the
union of failures after estimating the chord event conditionally
on the first slit.

\lead{Testing both possible arms.}
For a mark $p\in\mathcal A$ use the line through $p$ parallel
to the first driving direction. Among the two rays from $p$
at most one meets $B(0,3R)$, and one must do so on the hitting
event just considered. Only the arm near this ray contributes in
$B(0,2R)$. To avoid selecting an arm using its own law, run the
following estimate twice, once for each conditioning slit.

In the coordinates of that slit, multiply the physical test by
a smooth angular cutoff about the opposite ray, equal to one
on an angle of width $\pi/8$ and zero beyond $\pi/4$ on either
side. For the relevant ray the cutoff equals one throughout
the test disk intersected with $B(0,2R)$, by the distance of
the mark and the hit in $B(0,R)$. The irrelevant arm misses
$B(0,2R)$. Pull this test back by $\psi$, including the
derivative power and factor in \eqref{slitunit}. The inverse
on this sector and radial range is uniformly bi-Lipschitz
with bounded second derivatives, by \eqref{logq} and the
limiting square root there. One can enlarge the sector and
radial range slightly and use convergence in $C^2$ on the
enlargement, comparing distant pairs by compactness. Thus the
preimage test is supported in a disk of radius $C'h$ in a fixed
compact subset of $\HH$ with bounds $C'$ and $C'/h$.
Conditional application of Lemma~\ref{bump}, Markov and a union
bound over the given tests cost $\negl$ for an error exceeding
$\gamma^{1-\epsilon/4}$. This bound is uniform in the slit
on its own good event.

The axis integral is the integral along the image of the axis
with an additional factor $1+O(\kap)$ on this compact set.
The image there is within $O(\gamma^{1-\epsilon/4})$ in $C^1$
of the straight ray parametrized by the square of the height,
including the angle change between the two choices of slit.
The discrepancy in a bump integral is $O(\gamma^{1-\epsilon/4})$
uniformly in $h$. Indeed the union of the parameter sets on which
either test is nonzero has length $O(h)$ by the lower Lipschitz
bound, and the pointwise change costs at most the displacement
times $C/h$. This proves \eqref{patch} with room to spare.
The tube assertion follows from the angular estimates.

\lead{Orientation and uniformity.}
Use \eqref{transfer} and Proposition~\ref{linelaw}. Pick the
orientation of the approximating line consistently with the
nearby oriented line given by that proposition. For any fixed
tolerance we can take the graph tolerance sufficiently small.
A contrary sequence would give a limiting line meeting
$\ol B(0,R)$ and contained in the limiting tube in $B(0,2R)$,
so the unoriented lines coincide. More explicitly the limiting
trace contains a chord of positive length there. Points a
fixed distance on either side have the correct side by winding
number. Each open part of $B(0,2R)$ beyond the thin tube is
connected and contains such a point, so the sides agree throughout.
The estimates involve existence of a common line. One may select
the first line in a countable dense list satisfying the estimates
with slightly enlarged errors, using the slack in the bounds.
For example minimize distance to the oriented trace up to an
additive $\tau^2$ among such lines.

Finally include smooth majorants of balls on dyadic nets down
to $h_0$ in the family of tests. They give the last bound in (ii),
since $\tau=o(h_0)$. For (iii) include centers and scales on a
$\gamma^3$-mesh and a growing finite list of smooth tests dense
in the uniform norm on each compact support, with smooth cutoffs
on slightly larger disks. The list can grow as slowly as desired.
For precision, normalize each member to the bounds in (ii)
by a fixed factor depending on that member, and keep at most
$\gamma^{-1}$ members. The mesh error for each fixed test is
$O(\gamma^3/t)$ times the mass of a comparable ball. Approximate
rotations by the same dense family. Bound the error of uniform
approximation by (ii) and divide by $t$. This proves (iii),
including its sequential version.
\end{proof}

\begin{lemma}[Typical Loops and a Rate for the Length]\label{good}
On hitting a fixed disk, the pair $(\eta,Q_\eta)$ is within
each fixed tolerance of the compact graph $(L,s_L^g)$ of oriented
lines hitting the closed disk and their round arclength, except
for mass $\negl$. Measures carry the weak topology.
Let $\beta>\max_j a_j$, $a_j=\chi_j/2$. For any compact set
of Euclidean motions $T$, one may require of the same line $L'$
as in Lemma~\ref{compareline} that
\begin{equation}\label{coarse}
 \sup_T\left|\int h(Tw)j_T(w)^d\dd Q_\eta(w)-F(TL')\right|
                                               \le C\gamma^\lambda
\end{equation}
outside mass $\negl$, where $\lambda>0$ can be chosen independently
of $0<\epsilon<1/4$. Use a fixed disk large enough for the
inverse images of the finite poles in (i)--(iii).
\end{lemma}
\begin{proof}
At fixed tolerance take a sufficiently large fixed disk,
apply Lemma~\ref{compareline} to finitely many smooth tests
and use \eqref{frost} at infinity. On overlapping disks all
limiting lines coincide by the trace assertion. Finite nets
of bounded Lipschitz tests on the sphere prove the graph
assertion. This proves the ordinary joint limit of
Theorem~\ref{absolute} by \eqref{flat} and Proposition~\ref{linelaw}.

Here are quantitative details for \eqref{coarse}. They also
prevent a slow error at the root from spoiling a thin strip
estimate. Put $\delta_0=1/100$, $R_\gamma'=\gamma^{-\delta_0}$
and $r_0=1/R_\gamma'$. Apply Lemma~\ref{compareline} on the
fixed disk and also after dividing all coordinates by $R_\gamma'$
on a disk of fixed radius, say 4. The cost of scaling the
exceptional mass is $(R_\gamma')^\alpha$ by similarity, still
permitted. In the original coordinates the larger reference
line differs in angle and offset on bounded sets from the smaller
one by $O(R_\gamma'\tau)$, up to orientation. Indeed the trace
has two points a fixed positive distance apart there, as it hits
the original disk and reaches infinity. Both tubes contain them.
One may enlarge the original comparison disk by a fixed factor.

Cut the test $(h g^{d/2})(Tw)$ off smoothly at distance $r_0$
from the finite poles in the moved plane and beyond radius
$R_\gamma'$ in the base plane, with transition scales comparable
to the cutoffs. The cost for both measures is
$O(r_0^{\beta-\max a_j})$ by \eqref{frost}, since the motions
are uniformly bi-Lipschitz on the sphere. On these sets the
test and its gradient are bounded by $C r_0^{-1}$ and
$C r_0^{-2}$ by the elementary pole estimates in
Section~\ref{regular}. The flat mass on the large disk is
$O(R_\gamma')$ by (ii) after scaling and
$(R_\gamma')^{d-1}=1+O(\kap|\log\gamma|)$.
Interpolate test values with a smooth partition of unity on
a square grid of mesh $r_0^6$. There are $O(r_0^{-14})$ bumps
and the total interpolation error is $O(r_0^3)$.
Include this polynomial family after scaling in (ii).
For each bump scaling back gives discrepancy at most
$C R_\gamma'(\tau+\kap|\log\gamma|)$ relative to the larger
line, accounting for the difference between $d$ and one.
Replacing that line by the smaller one moves points by
$O((R_\gamma')^2\tau)$ on the large disk. As in the bump
comparison the error per bump is at most this displacement
times a constant. Replacing $g^{(d-1)/2}$ on the cut-off line
by one costs $O(\kap(1+|\log\gamma|))$ by bounded classical
length. Altogether the error is bounded by
\[
 C\left(r_0^{\beta-\max a_j}+r_0^3+
                   r_0^{-17}(\tau+\kap(1+|\log\gamma|))\right).
\]
All tests vary only in the coefficients of the same partition.
One can take $\lambda=\delta_0(\beta-\max a_j)/2$.
\end{proof}
\section{The Area Variable and the Centered Field}\label{field}
\subsection{The Classical Solution}
The kernel $G$ satisfies $\Delta_g G(\cdot,p)=1/2-2\pi\delta_p$.
For fixed $v$, minimize \eqref{classical} in $t$ to get
$e^t\int e^{S+v}\dd A_g=\Astar$. The reduced functional is the
Dirichlet term plus $\delta\log\int e^{S+v}\dd A_g$ and a constant.
Jensen bounds the logarithm from below. Weak compactness,
Poincar\'e and Fatou give existence. Strict convexity of the
Dirichlet term on mean-zero functions and convexity of the
log integral give uniqueness. Integrability follows from the
two-dimensional exponential Sobolev inequality and
$e^S\in L^p(\dd A_g)$ for some $p>1$.
Variation at the minimum gives
\begin{equation}\label{eqn}
 \Delta_g v_*=2\pi\Lambda h^2-\delta/2,\qquad
 \Delta\log\rho=\pi\Lambda\rho^2\quad\text{off the finite poles}.
\end{equation}
For the second formula combine the Green terms with
$\Delta\log g=-2g$. The right side of the sphere equation
belongs to some $L^p$, $p>1$, by H\"older. Thus $v_*$ is continuous
by elliptic regularity and smooth off the marks. In a regular
chart about $p_j$, $h\asymp r^{-a_j}$ with $a_j=\chi_j/2<1$,
$r$ the distance to the mark. In particular, since variation of $t$ gives
$\int h^2\dd A_g=\Astar$, the measure
$\mu=h^2\dd A_g/\Astar$ is a probability whose density relative to
round area is bounded below by a positive constant and belongs
to $L^{1+\epsilon}(\dd A_g)$ for some $\epsilon>0$.

\subsection{An Exact Density in Logarithmic Length}
Use a fresh round GFF $X$ on the reference probability space and set
\begin{equation}\label{vars}
 Z_\gamma=\int{:}e^{\gamma X}{:}\dd\mu,\quad
 U_\gamma=X(\mu),\quad
 L_\gamma(\eta)=\int h\,{:}e^{\gamma X/2}{:}\dd Q_\eta,\quad
 R^\circ_\gamma(\eta)=e^{-\kap c_0/4}L_\gamma(\eta) Z_\gamma^{-1/2}.
\end{equation}
Here $X(\mu)$ is a Gaussian linear functional defined by the
finite Green energy, independent of $\gamma$ on this space.
Write $\E_{\rm c}$ for the probability obtained by reweighting
$X$ alone by
\begin{equation}\label{tilt}
 W_\gamma/\E W_\gamma,\qquad
 W_\gamma=Z_\gamma
    \exp\{-\delta(\log Z_\gamma-\gamma U_\gamma)/\kap\}.
\end{equation}

\begin{lemma}[Separating Area]\label{gamma}
The density in \eqref{tilt} is bounded in $L^p(\PP_X)$ for
every fixed finite $p\ge1$ as $\gamma\downarrow0$.
Under \eqref{joint} with the independent separator, the joint
law of the loop, area and length can be generated by sampling
$\eta$ and the centered field independently under $P_\kap^{A,B}$
and $\E_{\rm c}$, then independently taking
\[
 A_\gamma\sim\operatorname{Gamma}(\delta/\kap-1,\Lambda/\kap),
 \qquad \ell_\gamma=R^\circ_\gamma(\eta)\sqrt{A_\gamma/\Astar}.
\]
The Gamma parameters are shape and rate.
\end{lemma}
\begin{proof}
With the original field, set $a=e^tR_\gamma$. The mode contributes
$a^{s_\gamma-1}e^{-b_\gamma a}\dd a$ with
$s_\gamma=\delta/\kap-1,\ b_\gamma=\Lambda/\kap$ and leaves the
weight $R_\gamma^{-s_\gamma}$ on the field. Translate the old GFF
to $X+v_*/\gamma$. The Cameron--Martin pairing
$(v_*,X)_{\rm CM}=-\delta X(\mu)$ by \eqref{eqn} and round
centering, so the Gaussian density at the translated argument
contributes $\exp(\delta U_\gamma/\gamma)$ up to a constant.
The old $R_\gamma$ becomes
$e^{\kap c_0/2-t_*}\Astar Z_\gamma$. This proves \eqref{tilt}.
Substituting $t=\log(a/R_\gamma)$ in the length and using
\eqref{ambient} gives exactly \eqref{vars}. The continuous
Cameron--Martin shift commutes with the Wick limits by smoothing
and uniform convergence of its averages. For the poles, truncate
and exhaust. We verify almost sure positivity and finiteness of length.

Apply Lemma~\ref{balls} with $\max a_j<\beta<1$. The random
constant is allowed here. Dyadic summation at every pole,
including infinity, makes $hQ_\eta$ finite, with a ball bound of
exponent $\beta-\max a_j>0$. Its Wick integral has finite second
moment for sufficiently small $\gamma$, conditionally on the loop,
by the logarithmic covariance bound. Its mean is its positive
base mass. Indeed the chord has positive content on nontrivial
open subarcs by \cite{lr}. The zero event is invariant modulo
null sets under shifts of each finite collection of smooth Gaussian
coordinates, since these multiply the measure by a positive
continuous function. It has probability zero or one by the
independent coordinate tail law and therefore zero. One can use
rational shifts and continuity of translations in local $L^1$
of Gaussian coordinates to infer the tail assertion. The area
integral is treated in the same way. This proves finiteness and
positivity before the absolutely continuous tilt.

We use the uniform bound in the proof of
\cite[Proposition 4.3, \S5.1, especially (5.6)]{lrv}
in the journal numbering.
\begin{equation}\label{lrv}
 \sup_{0<\gamma<\gamma_0}
 \E\exp\{-b(\log Z_\gamma-\gamma X(\mu))/\kap\}<\infty
                         \qquad(b>0).
\end{equation}
The hypotheses there are (3.4), an $L^{1+\epsilon}$ density
relative to round area, and a positive lower bound. Both were
verified above. Only boundedness is used. The Wick covariance
formula gives $Z_\gamma=1+\gamma X(\mu)+O_{L^2}(\kap)$.
Indeed the squared remainder is the integral of
$e^{\kap G}-1-\kap G$ against $\mu^{\otimes2}$, bounded by
$C\kap^2$ by the power bounds on $\mu$. All fixed positive
moments of $Z_\gamma$ are uniformly bounded for small $\gamma$.
For integer moments use the product of pair factors
$e^{\kap G}$ and H\"older over the finitely many pairs.
Thus \eqref{lrv} and H\"older give bounded $L^p$ norms of
$W_\gamma$. Its logarithm is tight by the expansion, giving a
uniformly positive lower bound for $\E W_\gamma$.
\end{proof}

Let $V_\gamma=(2\gamma)^{-1}\log(A_\gamma/\Astar)$ and
$d_\gamma(v)=\Astar(e^{2\gamma v}-1)/\gamma$.
The density of $V_\gamma$ is
\begin{equation}\label{gauss}
 q_\gamma(v)=\frac{2\gamma(\delta/\kap)^{s_\gamma}
                         e^{-\delta/\kap}}{\Gamma(s_\gamma)}
 e^{-2\gamma v-(\delta/\kap)(e^{2\gamma v}-1-2\gamma v)} .
\end{equation}
It tends locally uniformly to
$q(v)=\sqrt{2\delta/\pi}\,e^{-2\delta v^2}$ by Stirling's formula.
For each fixed $m$,
\begin{equation}\label{envelope}
 (1+|d_\gamma(v)|^m)q_\gamma(v)\le C_m e^{-c_m|v|}.
\end{equation}
Indeed $e^x-1-x\ge c\min(x^2,|x|)$ and
$|d_\gamma(v)|\le 2\Astar |v|e^{2\gamma|v|}$.
For a continuous function $P$ of at most polynomial growth define
$Q_{\gamma,P}(v)=q_\gamma(v)P(d_\gamma(v))$ and
$Q_P(v)=q(v)P(2\Astar v)$. The convergence is uniform on $\R$.

With $y=\log l$ define the density against $\dd y$ for a bounded
loop test $b$ by
\begin{equation}\label{kernel}
 K_\gamma(b,P;y)=\int b(\eta)\,
    \E_{\rm c}\left[\frac1\gamma Q_{\gamma,P}
       \left(\frac{y-\log R^\circ_\gamma(\eta)}{\gamma}\right)\right]
                                             P_\kap^{A,B}(\dd\eta).
\end{equation}
Then $p_\gamma(l)=K_\gamma(1,1;\log l)/l$.
The ratio $K_\gamma(b,P;y)/K_\gamma(1,1;y)$ is the desired
conditional expectation with test $P((A_\gamma-\Astar)/\gamma)$.
Indeed the Jacobian from $v$ to $y$ is $\gamma$.
Equivalently reweight the loop and centered field by the
displayed kernel for $P=1$ and set $A_\gamma=\Astar(l/R^\circ_\gamma)^2$.
This defines a disintegration at every $l>0$. Positivity and
weak continuity follow from \eqref{envelope} and dominated
convergence at fixed $\gamma$, also for joint bounded continuous
tests of the loop and area. The density is everywhere positive,
so continuity selects a unique weakly continuous version.

\subsection{Controlling Field Errors Along Moving Loops}
Write $f_\eta=\int h\,\dd Q_\eta$. The random variables associated
to different deterministic measures below are all tested on the
same centered sphere field. No regularity of sample chaos as a
function of the line parameters will be assumed.

\begin{lemma}[Errors at Scale $\gamma$]\label{noise}
Suppose $Q_\eta$ satisfies \eqref{frost} with
$\beta>\max a_j$ and with a fixed constant, and $f_\eta$ stays
in a compact positive interval. There exist variables $\xi_\eta$
such that
\[
 \log R^\circ_\gamma(\eta)=\log f_\eta+\gamma\xi_\eta
\]
except on a field event of probability $O_m(\gamma^m)$ under
$\E_{\rm c}$ for every fixed $m$. Their moments of every fixed
order are uniformly bounded. If two sequences of such measures
converge weakly to the same limit as $\gamma\to0$, their
$\xi$ variables differ by $o(1)$ in centered probability.
All these assertions hold with $Q_\eta$ replaced by a
deterministic positive measure satisfying the same conditions.
\end{lemma}
\begin{proof}
The probability $\nu_\eta=hQ_\eta/f_\eta$ has a common power
bound on balls, of exponent $\beta-\max a_j>0$. If a ball is
within twice its radius of a pole, sum on dyadic annuli about
the pole. Otherwise bound the weight by $C r^{-\max a_j}$
at radius $r<1$. The same argument shows that $hQ_\eta$
converges weakly when $Q_\eta$ does. The probability $\mu$ has
a power bound as well. For any such probabilities $\nu,\nu'$
of exponent $\sigma>0$, integration in dyadic shells gives
\[
 \sup_w\int_{\distg(w,z)<r}
        (1+|G(w,z)|^2)e^{\lambda^2|G(w,z)|}\dd\nu'(z)
               \le C r^{\sigma/2}\quad(0<r<1)
\]
for $\lambda$ sufficiently small. In particular the covariance
$\iint G\dd\nu\dd\nu'$ is continuous along weakly convergent
sequences with the common bound, by cutting out the diagonal.

For $a=1/2$ or $1$ the Wick integral obeys
\begin{equation}\label{first}
 \int{:}e^{a\gamma X}{:}\dd\nu
           =1+a\gamma X(\nu)+O_{L^m(\PP_X)}(\gamma^2)
\end{equation}
for every fixed finite $m$, uniformly in these probabilities.
For $m=2$ use the covariance remainder as in Lemma~\ref{gamma}.
For $m>2$, apply Nelson's inequality \cite{nelson} with correlation
$1/\sqrt{m-1}$ to the remainder at coupling $\gamma\sqrt{m-1}$.
This replaces that coupling by $\gamma$ also in the first chaos.
H\"older and Lemma~\ref{gamma} transfer all fixed moment bounds
to the centered law.

Use $\mathcal L_0(x)=\log(\max(1/2,\min(3/2,x)))$ and take
\[
 \gamma\xi_\eta=-\kap c_0/4+\mathcal L_0(L_\gamma(\eta)/f_\eta)
                                    -\tfrac12\mathcal L_0(Z_\gamma).
\]
The truncation error event has the asserted probability by
\eqref{first}. Since
$|\mathcal L_0(1+x)-x|\le C x^2$,
\[
 \xi_\eta=\tfrac12(X(\nu_\eta)-X(\mu))+O_{L^m(\E_{\rm c})}(\gamma).
\]
The continuity of the Green covariance proved above gives
$L^2(\PP_X)$ convergence to zero of the difference of the
linear terms when the measures approach the same limit.
Absolute continuity with the uniform $L^2$ bound in
Lemma~\ref{gamma} gives the last assertion. The integrals can
be chosen measurably in the measures by using smooth GMC
approximations and an $L^2$ limit. More explicitly the power
bound gives a common integrable near-diagonal bound for mixed
second moments, and convergence away from the diagonal is uniform.
Choose a subsequence with summable successive $L^2$ errors and
take the pointwise limit where it exists. This suffices for all
integrated identities by Fubini.
\end{proof}

\section{Moving a Line Through a Regular Level}\label{regular}
\subsection{Classical Geometry}
At a pole of order $2a$ the planar density is comparable locally
to $r^{-a}$. At infinity $\rho(w)\asymp |w|^{-2+a_\infty}$.
For every fixed $j\ge1$ the derivatives of $\rho$ of order $j$
off the marks obey these same bounds times $C_j r^{-j}$,
with $r=|w|$ in the far region. For example, rescale a disk
of radius $r/4$ at distance $r$ from a finite pole.
The function $\log\rho+a\log r$ is bounded there in rescaled
coordinates. By \eqref{eqn} its rescaled Laplacian is
$\pi\Lambda r^{2-2a}$ times the exponential of twice this bounded
function. Interior elliptic estimates first give a uniform
$C^{1,\epsilon}$ bound on a smaller disk, then bounds to any
fixed order by iteration on smaller disks. Since the regular part of the logarithm
is continuous at the pole, rescaling also gives, in $C^1$
on compact sets off zero,
\begin{equation}\label{tangentpole}
 r^{a_i}\rho(q_i+r z)\longrightarrow c_i|z|^{-a_i},
                          \qquad c_i>0 .
\end{equation}
Indeed the rescaled bounded regular parts approach a constant
uniformly and their first derivatives converge by the interior
bounds. Invert at infinity for the other estimate. The same local
derivative statement holds for $h$ in regular sphere charts.

All line integrals are finite and continuous. A ball of radius
$r$ about a finite pole contributes at most $Cr^{1-a}$ by
projection on the line, and dyadic shells bound the part outside
radius $R$ by $CR^{-1+a_\infty}$. These estimates are uniform in
the line. Cut out those regions and then remove the cutoffs.
The cylinder strip has connected compact closure, so its image
is a compact interval bounded away from zero. On an offset interval
avoiding all projected finite poles one has
\[
 F_{ss}=\int_\R\Delta\rho(s n_\theta+u n_\theta^\perp)\dd u>0 ,
\]
by the derivative bounds, integration in $u$ and
$\Delta\rho=\pi\Lambda\rho^3+\rho|\nabla\log\rho|^2$.
At least one such interval has positive length inside the strip.
This proves nondegeneracy.

Away from incidence with $D$ the same bounds give $C^2$ regularity
in $(\theta,s)$, since each angular derivative costs at most one
power of distance in the tail. On lines through a single point
$q\in D$, parameterize by $q+u n_\theta^\perp$. One angular
derivative at fixed $u$ gains a factor $|u|$ at $q$ and is
integrable even there. Thus the restriction is $C^1$.

\begin{proposition}[Strict Convexity and the Exceptional Set]\label{pencil}
Length is strictly convex along a parallel family away from
incidence with a pole. In a pencil of lines rotating about $q$
it is strictly convex in angle on every interval on which the
lines meet no pole other than possibly $q$. Every level in the
closed strip has only finitely many incidences with $D$.
There are only finitely many nonregular values. In particular
\begin{equation}\label{max}
 l_+=\max\{F(L): L\text{ meets }[A,B]\text{ and contains
                 two distinct points of }D\}.
\end{equation}
In this maximum orientation can be omitted.
\end{proposition}
\begin{proof}
The parallel case was just proved. For the pencil write
$z=q+u e$, $e=n_\theta^\perp$, and let subscripts $u,n$ denote
tangential and normal derivatives. Put $H(\theta)=\int\rho(z)\dd u$.
Differentiating twice and integrating by parts gives
\begin{align}
 H''(\theta)&=\int_\R (u^2\rho_{nn}-u\rho_u)\dd u
             =\int_\R u^2\Delta\rho\,\dd u-H(\theta)\nonumber\\
 &=\int_\R \rho\left[(1+u\partial_u\log\rho)^2+
             u^2(\partial_n\log\rho)^2+\pi\Lambda u^2\rho^2
                    \right]\dd u>0. \label{squares}
\end{align}
Indeed $u\rho$ and $u^2\rho_u$ vanish at both infinities and
on both sides of zero, even when $q$ is singular. The bounds
at zero are $O(|u|^{1-a_q})$ and at infinity
$O(|u|^{-1+a_\infty})$. Both angular derivatives of the integrand
are bounded on compact angle subintervals by an integrable
multiple of $|u|^{-a_q}$ near zero and $|u|^{-2+a_\infty}$
near infinity. Take $a_q=0$ at a regular point. In particular
$\int u\rho_u=-H$ and $\int u^2\rho_{uu}=2H$. Completing the
square using the first equality proves \eqref{squares}.

For each $q\in D$, the pencil splits into finitely many intervals
at incidences with the other points of $D$. On each interval
there are at most two solutions of $H=l$ and at most one
stationary point. This deals with all incidences and all their
possible failures of regularity. At a line through no points
of $D$, fix the strict side of every point. There is at most
one stationary line for each such pattern. Indeed write an
oriented line as the zero set of an affine function positive
on its left. Interpolate two such functions linearly. The
prescribed signs persist. For parallel lines the interpolation
is a parallel family, after choosing equal unit normals.
Otherwise the lines rotate monotonically in angle about their
intersection, as the normal is a positive combination of two
independent normals. At two stationary lines the derivatives
along this same family would both vanish, contradicting strict
convexity. There are finitely many patterns.

Finally a maximizing weak separator meeting no point of $D$
admits a short interval of parallel translates within the strip.
One containing just $q\in D$ admits a short interval of rotations
about $q$ in the closed strip, including when $q$ is an anchor.
Both alternatives contradict strict convexity. A line containing
both anchors is already listed. This proves \eqref{max}.
\end{proof}

\begin{lemma}[A Transverse Motion]\label{flow}
At a line satisfying the regularity conditions, there is a
one-parameter group $T_t$ of plane translations or rotations
preserving the root, and a time interval $[-a,a]$, such that
$\frac{\dd}{\dd t}\log F(T_tL)$ is positive and bounded away
from zero there for all lines $L$ sufficiently close to that line.
If the line contains a point $q$ of $D_0$, use rotations about $q$.

More generally let $\eta_j\to L$ in this neighborhood,
$\kap_j\to0$ and $Q_{\eta_j}\to s_L^g$ with a common bound
\eqref{frost} for $\beta>\max a_j$ (the maximum is over marks).
Then
\begin{equation}\label{c1}
 f_j(t)=\int h(T_t w)j_{T_t}(w)^{d_j}\dd Q_{\eta_j}(w)
                  \longrightarrow F(T_tL)
                           \quad\text{in } C^1[-a,a] .
\end{equation}
\end{lemma}
\begin{proof}
At a line avoiding $D_0$, normal translation and rotation about the
origin span the two coordinate directions. At a singleton incidence
use the rotation specified in the statement. Reverse time if needed.
Choose the neighborhood and interval small enough that all other
finite marked points are avoided throughout the motion.
The possible pole at infinity is fixed by every motion.

Near any fixed pole the infinitesimal vector field of the motion
vanishes at least linearly. Thus $h\circ T_t$ and its time
derivative are bounded there by $C r^{-a_i}$, uniformly in $t$.
The round derivatives $j_{T_t}$ are smooth and bounded above and
below. The power bound makes all omitted pole balls contribute
$O(r^{\beta-a_i})$ to both integrals in \eqref{c1}, including
for the limit measure. Off the balls the integrands and derivatives
are continuous and uniformly approximable by a finite family
of tests, using smooth cutoffs and compactness of time.
The support of the moving loops stays away from the remaining
poles. This proves \eqref{c1}. Round arclength on nearby circles
has uniform linear ball bounds and varies weakly continuously.
Applying the same argument to these circles proves continuity of
the chosen directional derivative across the incidence curve.
Shrink the neighborhood and interval to keep its sign and lower
bound.
\end{proof}

For an interior value there are strict separators with length
larger and smaller, by density. The strict strip is connected,
so it contains a line at this level. If that line contains a pole
and is regular, rotate about the pole and vary the initial offset
by a small nonzero amount. By strict monotonicity and continuity
the level is still crossed, now on a line avoiding all marks.
It follows that $\mathcal C_l(1)>0$ for regular interior $l$.
Finiteness is proved below by the same coordinates as the local
limit.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\fill[sea!5] (-2.4,-1.05) rectangle (2.4,1.07);
\foreach \a in {-19,-10,10,19}{
\draw[steel!55] (0,0)--(\a:2.28) (0,0)--(\a+180:2.28);}
\draw[sea,very thick,-{Latex[length=2mm]}] (-2.28,0)--(2.28,0);
\draw[brick,thick,-{Latex[length=1.6mm]}] (1.2,-.39) arc (-18:18:1.26);
\fill[brick] (0,0) circle(2.3pt) node[above=4pt] {$q$};
\filldraw[ink] (-1.05,.71) circle(1.9pt) node[above] {$A$};
\filldraw[ink] (-.78,-.67) circle(1.9pt) node[below] {$B$};
\node[ink] at (0,-1.41) {Rotation fixing a pole};
\end{scope}
\begin{scope}[shift={(6.15,0)}]
\draw[-{Latex[length=1.5mm]},steel](-2.15,0)--(2.2,0)node[right]{$t$};
\draw[-{Latex[length=1.5mm]},steel](-1.92,-1.07)--(-1.92,1.21);
\draw[brick,dashed,thick](-1.9,.28)--(2,.28)node[right]{$y$};
\draw[sea,very thick] (-1.75,-.85)..controls (-.7,-.07) and (.3,.42)..(1.9,1.02);
\draw[brick,thick,|-|] (.08,-.42)--(.86,-.42);
\node[brick,below,font=\scriptsize] at (.47,-.45) {width of order $\gamma$};
\draw[densely dotted,steel] (.08,-.41)--(.08,.12) (.86,-.41)--(.86,.46);
\node[sea] at (-.67,.78){$\log F(T_tL)$};
\node[ink] at (0,-1.41){A transverse crossing};
\end{scope}
\end{tikzpicture}
\caption{A schematic regular contact. Translating across $q$ would
differentiate a singular power. Rotation about $q$ differentiates along
the contact family. The log-length kernel resolves a time interval
of order $\gamma$ around the crossing.}
\end{figure}

\subsection{A Bounded Density}
\begin{proposition}[Global Density Bound]\label{bounded}
Under the limiting line law of Theorem~\ref{absolute}, the length
has a bounded density. Formula \eqref{coarea} gives a version at
regular levels. At a nonregular level let $\mathcal C_l^{\rm reg}$
denote the same integral with stationary lines omitted. Then
$\sup_l\mathcal C_l^{\rm reg}(1)<\infty$ and this quantity at
each interior level is strictly positive.
\end{proposition}
\begin{proof}
Use finitely many rotated and, if needed, oppositely oriented
charts $y=mx+b$ with $|m|,|b|$ bounded. The line measure has
bounded density in such charts, since its Jacobian is
$(1+m^2)^{-3/2}$. Split each rectangular chart along the
incidence lines of $D$ in the parameter plane. Each remaining
open cell is convex, and we retain the ones in the strict strip.
Write $H(m,b)$ for $F$ in one such cell.

On any unit-speed straight segment $(m,b)+t(a,c)$ in the cell,
with derivative denoted by a dot, we claim
\begin{equation}\label{uniformconv}
            \frac{\dd}{\dd t}\big[(1+m(t)^2)\dot H(t)\big]\ge c_1>0
\end{equation}
uniformly. If $a\ne0$ the lines rotate about their common point
with first coordinate $-c/a$, and $\dot\theta=a/(1+m(t)^2)$.
Hence the left side equals $(1+m(t)^2)\dot\theta^2 H_{\theta\theta}$
with the angular derivative taken in this pencil.
In \eqref{squares}, $|\dot\theta u|=|ax+c|/\sqrt{1+m(t)^2}$
at abscissa $x$. Retain the term with $\pi\Lambda\rho^3$ and
integrate over $-1\le x\le1$. On the resulting compact set
$\rho$ has a positive lower bound, so the answer is bounded
below by a fixed positive multiple of
$\int_{-1}^1(ax+c)^2\dd x\ge2/3$. If $a=0$ use the parallel
second derivative with normal speed $|c|/\sqrt{1+m^2}$,
giving the same bound.

Choose a minimizer of $H$ on the closure of the cell. Along
any unit ray from this point entering the open cell the weighted
derivative in \eqref{uniformconv} has nonnegative right limit
at zero, since otherwise the continuous value there would not
be minimal. Thus at radial distance $r>0$, $H_r\ge c_2r$.
For every Borel set $E$ the polar area integral of
$\one_{\{H\in E\}}r\dd r$ on this ray is at most $|E|/c_2$.
Integrate over directions and sum the finitely many cells.
Their edges have zero area. This proves the bounded density.
The same polar substitution bounds the smooth-level integral
pointwise since on the part inside the open cell the radial
Jacobian is $r/H_r\le1/c_2$. Use overlapping charts whose
interiors cover all lines, so no artificial chart edge is lost.
Ordinary coarea off the finitely many incidence curves and
stationary points identifies the asserted density version.

Finally, the strict strip is open, connected and two-dimensional.
It is still path connected after removal of the finite set of all
nonregular lines. Between strict separators of lengths below and
above any given interior value we therefore find a regular line
at that value. A pole incidence can be moved off the pole as
in Lemma~\ref{flow}. A smooth subarc of positive weight results.
\end{proof}

\section{A Local Limit at Exact Length}\label{limit}
\subsection{Averaging the Density}
We work first with the unnormalized rooted measure at infinity.
For any bounded continuous loop cutoff $b$ supported near a
regular line, multiply by the indicator $I_{A,B}$ of strict
oriented separation. Allow an additional bounded continuous
dependence on $M_\eta^g$. By invariance, an integral of this
test against the kernel in \eqref{kernel}, with $\nroot_\kap$
in place of $P_\kap^{A,B}$, is unchanged by applying $T_t$
to the loop in every factor. In particular we evaluate the field
on the moved loop in the original sphere. We do not move the
heavy marks or change field law. Average in $t$ with a continuous
nonnegative weight $\omega$ of integral one compactly supported
in $(-a,a)$.

Choose the support and time interval small enough that all inverse
images of the support lie in a smaller neighborhood whose closure
is in the neighborhood of Lemma~\ref{flow}. These loops hit
a fixed finite disk. This is possible by uniform continuity of
the motions about the given line. Use a fixed
$\beta\in(\max a_j,1)$ and the ball bound from Lemma~\ref{good}.
On this compact family of limiting lines, \eqref{c1} and positivity
give fixed bounds
\begin{equation}\label{der}
 0<c\le f_\eta(t)\le C,\qquad
 c\le \partial_t\log f_\eta(t)\le C,\qquad
 f_\eta(t)=\int h(T_t w)j_{T_t}(w)^d\dd Q_\eta(w)
\end{equation}
on the indicated inverse images except for mass $\negl$. In fact failure along any sequence satisfying the common
ball bound and approaching the compact arclength graph would
contradict \eqref{c1}. Here and below, for each fixed graph
tolerance the exceptional mass is $\negl$.
By \eqref{envelope} its contribution to the averaged density is
$\negl$.

\begin{lemma}[Averaging Across a Level]\label{average}
Fix $y_j\to y=\log l$ with $l>0$ in a regular line patch.
Regularity is required only in this patch, even when the same
value occurs at other, nonregular lines.
Consider a sequence of loops as in \eqref{c1} with \eqref{der}.
Let $k(t)=\log F(T_t L)$. In the averaged kernel for these
loops the limiting contribution is zero if there is no crossing
of $y$ on $[-a,a]$. Otherwise, for $k(t_\circ)=y$, it is
\begin{equation}\label{avg}
 \frac{\omega(t_\circ)\, b(T_{t_\circ}L,2s_{T_{t_\circ}L}^g)
                     I_{A,B}(T_{t_\circ}L)}{k'(t_\circ)}
                \int_\R Q_P(v)\dd v ,
\end{equation}
provided the crossing with nonzero weight and test avoids the
anchors. The averaged integrals are bounded uniformly in the
loops satisfying the bounds.
\end{lemma}
\begin{proof}
Set $k_j=\log f_{\eta_j}$. Suppress the index on $\gamma$.
Write $b_j(t)$ for $\omega(t)$ times the moved test and
indicator. By \eqref{move} the measures $Q_{T_t\eta_j}$
obey a common power bound. They converge weakly to the moved
arclength along every sequence of times converging to $t$.
The same holds with factor two for $M^g$ by \eqref{constants}.
Lemma~\ref{noise} and \eqref{envelope} replace the averaged
kernel, at error $O_m(\gamma^{m-1})$, by
\[
 \int_{-a}^a b_j(t)\,
   \E_{\rm c}\left[\frac1\gamma Q_{\gamma,P}
         \left(\frac{y_j-k_j(t)}{\gamma}-\xi_{T_t\eta_j}\right)\right]
                 \dd t .
\]
Use $v=(y_j-k_j(t))/\gamma$, with inverse $t_j(v)$ on its
image $J_j$. The resulting integral is
\begin{equation}\label{matrix}
 \int_{J_j}\frac{b_j(t_j(v))}{k_j'(t_j(v))}
   \E_{\rm c}\!\left[Q_{\gamma,P}
               (v-\xi_{T_{t_j(v)}\eta_j})\right]\dd v .
\end{equation}
For $|v|\ge1$, on $|\xi|\le|v|/2$ use \eqref{envelope}
and on the complement use the uniform second moment of $\xi$.
Together with \eqref{der} this gives a common integrable
bound $C/(1+v^2)$, including for polynomial $P$.

In the interior crossing case every fixed $v$ eventually belongs
to $J_j$ and $t_j(v)\to t_\circ$. The prefactor converges to the one
in \eqref{avg}, by side stability and continuity. At a vanishing
test or weight no side condition is needed. Replace
$\xi_{T_{t_j(v)}\eta_j}$ by $\xi_{T_{t_j(0)}\eta_j}$ in the
expectation. Their difference tends to zero in centered probability
by Lemma~\ref{noise}. Uniform convergence to the bounded uniformly
continuous $Q_P$ justifies the replacement for each $v$.
The same integrable bound holds after replacement. Thus
\eqref{matrix} differs by $o(1)$ from its limiting prefactor
times
\[
 \int_\R\E_{\rm c}Q_P(v-\xi_{T_{t_j(0)}\eta_j})\dd v
                           =\int_\R Q_P(v)\dd v .
\]
One applies dominated convergence to the difference. No limiting
distribution of the random translation is required.
For an endpoint crossing the weight vanishes nearby. With no
crossing, each fixed $v$ eventually has no preimage. The same
domination proves both assertions.
\end{proof}

\subsection{From the Averaged Integral to the Circle Law}
\begin{proof}[Proof of Theorems~\ref{main} and \ref{areathm} and the
conditional part of Theorem~\ref{absolute}]
Restrict first to a small cutoff as above. In the limiting
integral over base lines the prohibited crossings in
Lemma~\ref{average} have zero measure. In fact the level meets
the incidence curves in finitely many lines. Each such line
sweeps out a smooth one-dimensional orbit under inverse motion.
These orbits have zero $\dd\theta\dd s$ measure. This also deals
with poles. The conclusion uses regularity along the contact
curve, even when the anchor itself carries no charge.

We spell out the limiting integration. The restrictions of
$(\eta,Q_\eta)$ to hitting a sufficiently large fixed disk converge
as finite measures to \eqref{haar} on the arclength graph by
Proposition~\ref{linelaw} and Lemma~\ref{good}. One can couple a
sequence of these pairs to converge almost surely after normalizing
the masses, using a separable metric completion. The loop space is
separable by uniform approximation of representatives, and the
limit is supported on actual Jordan loops. Set the averaged
integrand to zero on failures of \eqref{frost} or \eqref{der}
in the chosen neighborhood, with the negligible error estimated
above. Along every sequence of good pairs converging to the graph,
Lemma~\ref{average} applies, except on the null orbits. If the
limiting base line is outside the closed union of inverse images
of the support, all integrands eventually vanish. The common
bound and the vanishing failure probability give convergence
of the integrals, by passing to almost surely good subsequences
if necessary. The hitting masses converge as well.

It remains to integrate \eqref{avg} against
$\dd\theta\dd s/(4\pi)$. Denote by $V$ the velocity field of
$T_t$ in line coordinates. These motions preserve
$\dd\theta\dd s$ since a translation adds $n_\theta\cdot v$ to $s$,
and a rotation about the origin adds a constant to $\theta$.
On the smooth part of the level set use arclength $r$ and write
the crossing line as $L(r)$. The base line is $T_{-t}L(r)$.
Its absolute Jacobian in $(r,t)$ is
\[
 |\det(L'(r),V(L(r)))|
             =\frac{|V\log F|}{|\nabla\log F|}(L(r)).
\]
This cancels the derivative in \eqref{avg}. The map is injective
for contributing pairs because a base line has at most one
crossing in the chosen interval. Apply the change of variables
on level arcs and exhaust the open part away from contacts.
The omitted orbits have zero base mass, and the uniform integral
bound proves finiteness, first for nonnegative cutoffs.
Integration of $\omega$ gives one. The unnormalized limit at
this cutoff is therefore
\[
 \frac{l}{4\pi}\int_{\mathcal D\cap\{F=l\},\ L\cap D=\varnothing}
       \frac{b(L,2s_L^g)}{|\nabla F|}\dd\cH^1
                      \int_\R Q_P(v)\dd v .
\]

For the global argument use a finite partition around the compact
set of weak separators with $F=l$. For example choose finitely many
smaller metric balls covering it whose doubled closures lie in
the chosen neighborhoods. Use continuous bump functions supported
there and normalize their sum to one on a neighborhood, retaining
a continuous remainder away from the set. All separating loops
hit a fixed disk. On the remainder, outside mass $\negl$, $\log f_\eta$ stays a fixed distance from $y$. Indeed any
contrary sequence approaching the compact graph with the ball
bound has a subsequential limit on a weak separator, and truncating
the pole balls proves convergence of $f_\eta$ there. Here use
the weak side constraints of the closures, since strict separation
need not persist at contact. The same compact argument bounds
$f_\eta$ above and away from zero. In the kernel the contribution
of the remainder tends to zero by \eqref{envelope} and
Lemma~\ref{noise}. Outside $|\xi_\eta|>c/\gamma$ and the clipping
event it is exponentially small in $1/\gamma$, and those two
events have probability $O_m(\gamma^m)$.

Divide by the separating mass, which tends to $|A-B|/(2\pi)$.
For a loop test alone we have proved
\begin{equation}\label{final}
 K_\gamma(b,P;\log l_\gamma)\longrightarrow
        l\,\mathcal C_l(b)\,\E P(N),\qquad
                 N\sim\mathcal N(0,\delta/\Lambda^2),
\end{equation}
since $2\Astar v$ under density $q$ has that law.
The same formula holds with the indicated measure coordinate.
Taking constant tests proves the density assertion. Taking ratios
proves the regular conditional convergences, including the first two
moments. Product tests identify joint weak convergence since
both marginal laws converge to tight limits. The sequential
argument is uniform over shrinking windows, since any failure
would yield a contradicting sequence of lengths. Integrate the
density against $\dd l$ on the window and mix the conditional
kernels with these weights.
\end{proof}

\lead{Localization.}
The same calculation proves \eqref{final} with
$\mathcal C_l^{\rm reg}$ for every $l\in[l_-,l_+]$ whenever
the test vanishes in a neighborhood of the finite set of
nonregular lines at that length. All contributing crossings
then lie in regular patches. The remainder estimate uses only
a fixed length gap. At either endpoint the integral over
nonstationary smooth strict separators vanishes, since a
nonzero gradient would give values on both sides within
the strip. The same localized conclusions hold for absolute
upper bounds with $|P|$.
\section{Contacts with Finite Conical Marks}\label{cones}
Here the trace need not pass to a specified side of a pole.
The calculation below works even for several collinear charges,
including charged anchors.

\begin{proposition}[No Atom at a Conical Contact]\label{noatom}
Let $L_0$ be any weak separator through a finite pole and set
$l=F(L_0)$. For loop neighborhoods $U_j$ decreasing to $L_0$
in the sense of vanishing diameter, and any $l_\gamma\to l$,
\[
 \lim_{j\to\infty}\limsup_{\gamma\to0}
       K_\gamma(\one_{U_j},|P|;\log l_\gamma)=0
\]
for each continuous $P$ of polynomial growth.
\end{proposition}
\begin{proof}
\lead{A two-dimensional integral.}
Use the plane motions
$T_z w=e^{iz_1}w+z_2 n_{\theta_0+z_1}$ for $L_0=L_{\theta_0,s_0}$.
Average over $z$ with a smooth bounded probability density of
small fixed compact support about zero. By invariance of the
unrestricted rooted measure we may move every loop-dependent
factor, including the separation test. Bound the latter by one.
The base loops hit a fixed disk and are near the inverse images
of $L_0$ if $j$ is large. Take the estimates of
Lemmas~\ref{balls}--\ref{good} there, on a sufficiently large
fixed disk, with the choices of exponents below. Failures cost
$\negl$ even after the factor $1/\gamma$ in \eqref{kernel}.
For good loops put
\[
 f(z)=\int (h g^{d/2})(T_z w)\dd N_\eta(w).
\]
It stays in a fixed compact positive interval by \eqref{coarse}.
The expected absolute kernel is bounded, up to a uniform
$O_m(\gamma^m)$, by
\begin{equation}\label{env2}
 U_{\gamma,m}(f(z))=\frac{C_m}{\gamma}
             (1+|f(z)-l_\gamma|/\gamma)^{-m},\qquad m>1 .
\end{equation}
Indeed split at $|\xi_{T_z\eta}|$ equal to half the absolute
scaled log gap. Use \eqref{envelope}, arbitrarily high fixed
moments in Lemma~\ref{noise}, and comparability of the log
and ordinary gaps. Only an expectation for each motion is used.

Choose fixed Cartesian coordinates in the plane with $L_0$
horizontal, the positive normal upwards. Use $(m_1,b_1)$ for
the graph $y=m_1x+b_1$ of $T_z L'$, with $L'$ from
Lemma~\ref{compareline}. Below write $v=(m_1,b_1)$, $v_0$
for the coordinates of $L_0$ and $f(v)$ for the same integral.
The angle and offset of $T_zL'$ are
$(\theta'+z_1,s'+z_2\cos(\theta'-\theta_0))$ in the original
coordinates. Thus the change of variables and its inverse are
smooth with uniformly bounded derivatives on a slightly larger
patch. The absolute Jacobians are bounded above and below.
For any sufficiently small fixed $\Delta>0$ we may restrict to
$|v-v_0|<\Delta$ by first choosing $j$ large and the graph
tolerance small. The exceptional mass is still $\negl$ for
each fixed choice. All estimates below are uniform in the
base loop. Write $I$ for the nonempty list of finite poles
$q_i=(x_i,y_i)$ on $L_0$. Shrink the patch so all other finite
poles are avoided by a fixed distance. Define the affine offsets
\[
 D_i(v)=m_1 x_i+b_1-y_i,\qquad d_i(v)=D_i(v)/\sqrt{1+m_1^2}.
\]
The latter is the signed displacement of the line from the pole.

\lead{The innermost strips.}
Set $a_*=\max_j a_j$. Uniformly on compact line families, parallel
translation by $t$ changes classical length by at most
$C|t|^{1-a_*}$ for $|t|\le1$. Within $3|t|$ of a finite pole use
the length bound at the pole. Outside, sum $C|t|r^{-1-a_i}$
against line length in dyadic shells of radius $r\ge2|t|$,
using the integrable derivative bound at infinity.
For any fixed $q_i$ put $P_i(\theta)=F(\theta,n_\theta\cdot q_i)$.
Between its finitely many other incidences, \eqref{squares}
gives $P_i''\ge c>0$ uniformly. Retain the last term for
$1\le u\le2$, using the positive lower bound of $\rho$ on the
compact set there. Consequently
\begin{equation}\label{pencilbound}
 |\{\theta:|P_i(\theta)-s|\le t\}|\le C\sqrt t
                     \quad(s\in\R,\ 0<t\le1).
\end{equation}
Split each interval into at most two monotone pieces. On each
the range on a subinterval of length $w$ is at least $cw^2/2$,
integrating from the end of smaller absolute derivative.

Take $\lambda$ from \eqref{coarse}, let
$\lambda'=\min(\lambda/2,(1-a_*)/2)$ and choose
$0<\epsilon<\min(1/4,\lambda'/2)$ in Lemma~\ref{compareline}.
Where $|F(T_z L')-l_\gamma|>\gamma^{\lambda'}$, \eqref{coarse}
and \eqref{env2} give $o(1)$ in the integral by increasing $m$.
On the complementary region with $|D_i|\le 2h_0$ we must have
$|P_i(\theta)-l_\gamma|\le C\gamma^{\lambda'}$,
since $(1-\epsilon)(1-a_*)>\lambda'$. The offset width
is $O(h_0)$ for each angle. Hence the integral over the union
of these strips is bounded by
\[
          o(1)+C\gamma^{-1}h_0\gamma^{\lambda'/2}=o(1).
\]
No derivative of the moved length in these strips has been taken.

\lead{The gradient away from the strips.}
In the remaining region write $M(v)=\max_{i\in I}|D_i|^{-a_i}$,
$w_i=(x_i,1)$, and
\[
 C_i=c_i a_i\int_\R (1+t^2)^{-1-a_i/2}\dd t>0
\]
with $c_i$ as in \eqref{tangentpole}. We claim
\begin{equation}\label{asgradient}
 \nabla_v f(v)=
  -\sum_{i\in I} C_i\sgn(D_i)|D_i|^{-a_i}w_i+o(M(v))
\end{equation}
uniformly as $\Delta,\gamma\to0$ for $|D_i|\ge h_0$.
Uniformity means the estimate holds along every such joint
sequence. Use fixed disjoint smooth cutoffs about the incident
poles. The derivative off these cutoffs is bounded, including
at the root by \eqref{frost}, as in Lemma~\ref{flow}.
The physical trace in each cutoff stays at distance at least
$|d_i|-\tau$ from the pole. Differentiation under the integral
is therefore legitimate at each such motion.

Fix $i$ and write $t=|d_i|$, which tends to zero and is at least
a fixed multiple of $h_0$. In coordinates $(T_z w-q_i)/t$ the
pushforward of $N_\eta/t$ converges vaguely, along a subsequence
of fixed sign, to arclength on the horizontal line at height
$\sgn(D_i)$ by Lemma~\ref{compareline}(iii). A fixed factor
change of the lower scale is harmless by rescaling the test.
The tube avoids the disk of radius $1/2$ in these coordinates.
The mass in balls of scaled radius $K\ge1$ is $O(K)$ up to the
fixed physical cutoff by (ii). The gradient of
$h g^{d/2}=\rho\,g^{(d-1)/2}$ multiplied by $t^{1+a_i}$ tends
on rescaled compact annuli to
$-a_i c_i z|z|^{-a_i-2}$ by \eqref{tangentpole}.
On the part beyond scaled radius $K$ the contribution to
$t^{a_i}$ times the derivative integral is $O(K^{-a_i})$,
by summation of dyadic shells. This includes derivatives of
the cutoff, and motion velocities are bounded here.

For the physical velocity $V_j$ of the $j$th parameter, its
normal component at $q_i$ is $\partial_{v_j} d_i$. Indeed
differentiate the signed distance of a moved point from the
moving line, which is invariant under the rigid motion.
Thus these components tend to the two entries of $w_i$.
The tangential part integrates to zero in the limit by oddness,
taking a subsequence of the bounded velocity vectors if needed.
Finally $t/|D_i|\to1$. These facts give \eqref{asgradient} by
summing the finite list. This argument uses convergence of the
local length measure as well as proximity of the trace.

\lead{Several poles cannot cancel the gradient.}
Let $S(v)$ denote the displayed sum without the minus sign.
There exists $c>0$ such that $|S(v)|\ge c M(v)$ near $v_0$.
Otherwise take a sequence with the ratio tending to zero, pass
to limits of the signs, of $|D_i|^{-a_i}/M$ and of
$e=(v-v_0)/|v-v_0|$. At least one limiting coefficient is one.
For each index the dot product of its signed vector with
the radial direction before passage to the limit is $|w_i\cdot e|$,
since $D_i=w_i\cdot(v-v_0)$. Hence all surviving vectors must
be perpendicular to the limiting $e$. There can be at most
one since the $x_i$ are distinct. A single surviving vector cannot
sum to zero. This proves the uniform assertion, including for
unequal orders. The argument also covers a single pole even
for nearly tangent directions.

\lead{Summing boxes.}
Partition the remaining region by
$t\le\min_i|D_i|\le2t$ with dyadic $t\gtrsim h_0$ starting at
$2h_0$. Each part is covered by at most $C\Delta/t$ squares of
side $\eta_0t$ on a grid for sufficiently small fixed $\eta_0$.
The squares are inside a finite union of strips of width $O(t)$
and length $O(\Delta)$, with $t\le C\Delta$. Use the entire
squares, retaining $|D_i|\ge h_0$. On each square the signs are
constant and the change of $S$ from its center is at most
$C\eta_0 M$ there, because every affine offset changes by at
most $C\eta_0 t$. By \eqref{asgradient} and the preceding lower
bound, a fixed unit direction on the square gives a derivative
of $f$ of one sign and modulus at least $c'M$ throughout.
First choose $\eta_0$, then $\Delta$ and $\gamma$ sufficiently
small. We have $M\ge c t^{-a_{\min}}$ with
$a_{\min}=\min_{i\in I}a_i>0$. Integrate \eqref{env2} on
parallel segments of the square by changing variable to $f$.
Since $\int U_{\gamma,m}\le C_m'$ uniformly, the cost per
square is at most $Ct^{1+a_{\min}}$. Summing gives
\[
     C\Delta\sum_{t\le C\Delta}t^{a_{\min}}
                  \le C'\Delta^{1+a_{\min}} .
\]
The base mass is uniformly bounded. Let $\Delta\downarrow0$.
\end{proof}
\section{Displacement of a Smooth Stationary Line}\label{stationary}
The next step is a fluctuation theorem for the loop alone.
It does not impose the anchor test. We work near an arbitrary weak separator
stationary off the finite poles.
Infinity may be marked. Set $a_\infty=0$
if it is unmarked and $b=1-a_\infty>0$. By the estimates in Section~\ref{regular}, at large radius
\begin{equation}\label{decay}
        |\nabla^j\rho(w)|\le C_j(1+|w|)^{-1-b-j},
                         \qquad 0\le j\le4 .
\end{equation}

For $n_\theta=(\cos\theta,\sin\theta)$ let $L_{\theta,s}$
have left side $n_\theta\cdot w>s$. Fix
a weak separator $L=L_{\theta_0,s_0}$ missing the finite poles.
Put $l_0=F(L)$ and assume
$\nabla F(L)=0$ and $H=\nabla^2 F(L)>0$. Use tangent
$\ee=-i n_{\theta_0}$, normal $\nn=i\ee$, and
$L(u)=s_0\nn+u\ee$. Set
\begin{equation}\label{gdef}
    k(u)=\partial_{\nn}\rho(L(u)),\qquad
    \int_\R k(u)\dd u=\int_\R u k(u)\dd u=0 .
\end{equation}
These are the offset and angle derivatives. The tangential part
of the rotation integrates to zero.

Here is the local sampling. For small $a>0$,
$|z|\le 4a$, put
\begin{align}
  T_z w&=\e^{iz_1}w+z_2 n_{\theta_0+z_1},\qquad z=(z_1,z_2),\nonumber\\
  f_\eta(z)&=\int (h\,g^{d/2})(T_z w)\dd N_\eta(w),
             \qquad \varphi_\eta=\log f_\eta .\label{motion}
\end{align}
Choose a continuous probability density $\omega$ of compact support
in $|z|<a$ and a small open loop neighborhood $U$ of the lines
$T_z^{-1}L$, $|z|\le a$, in based spherical uniform distance
modulo increasing reparametrization. Choose it so all moved loops
avoid fixed neighborhoods of the finite poles. For lines in
$\ol U$, the log length has a uniformly positive Hessian on
$|z|\le4a$ and a unique minimum $|z_*|<2a$ sending the line to $L$.
This follows by shrinking $a$ and then $U$.

Restrict to loops in $U$ satisfying
\begin{equation}\label{dgood}
 Q_\eta(B_g(x,r))\le C r^\beta,\quad
 c I\le D^2\varphi_\eta\le C I,\quad
 l_0/2\le f_\eta\le 2l_0,\quad |z_\eta|<3a ,
\end{equation}
where $\max_i a_i<\beta<1$, the first bound holds at all centers
and radii up to four, and $z_\eta$ minimizes $\varphi_\eta$
on the motion ball. Constants are fixed with slack as in
Section~\ref{far}. Normalize the following finite measure and set
\begin{equation}\label{sampling}
 \pi_\gamma(\dd\eta)\ \propto\
   \one_{\eqref{dgood},\,\eta\in U}
   \frac{\omega(z_\eta)}{\sqrt{\det D^2\varphi_\eta(z_\eta)}}
       \nroot_\kap(\dd\eta),\qquad
 D_{\gamma,L}=\frac{\varphi_\eta(z_\eta)-\log l_0}{\gamma}.
\end{equation}

\begin{theorem}[Displacement of a Stationary Line]\label{disp}
Under
\eqref{sampling} we have
\begin{equation}\label{variance}
 D_{\gamma,L}\ \Longrightarrow\ \Nor(0,V_L),\qquad
 V_L=\frac1{l_0^2}\int_\R
    \left(\int_{-\infty}^v\sqrt{v-u}\,k(u)\dd u\right)^2\dd v .
\end{equation}
The variance is finite, independent of the admissible localization
and zero exactly when $k=0$. A normal law of variance zero denotes
the point mass at zero.
\end{theorem}
\lead{Proof sketch.}
Mark a point by flat length and use the two-arm description
of \cite{zhan}. The mark can be chosen far along $L$.
Lemmas~\ref{armbound} and \ref{chart} keep the first arm close
to a ray and control the conformal map of its complement.
Resampling the first arm gives a radial estimate by
Theorem~\ref{chord}. The other arm has a chordal fluctuation and
a change in its mean. The two cancellations in \eqref{gdef}
make this last change negligible as the mark recedes.
We first take $\gamma\to0$ at fixed mark range.
The only graph and moment inputs for this calculation are
proved in Sections~\ref{unit} and \ref{control}.

\lead{Consequence.}
At a line of reflection symmetry, the first order of the minimized
length vanishes. Even then, the sphere contributes a strictly
positive variance to the transition described below.

\section{First Variations of the Two Arms}\label{sum}
Work under the two-arm law and use coordinates in which the
marked point is zero and the first driving direction is $1$.
We always rotate the entire pair together. A chord conditional
on the first arm can be driven by a fresh Brownian motion
independent of that arm and its direction. For resampling the
first arm below, radial tests are taken before the random rotation.

Put $s=\log r$. Use a smooth cutoff $\chi_\gamma(s)$ equal to
one on $|s|\le M \mathcal T_\gamma-1$, vanishing for $|s|\ge M \mathcal T_\gamma$,
with uniformly bounded derivatives. Choose $M$ so large that
\begin{equation}\label{M}
  M\min(1,b,\beta-a_\infty)>3,\qquad M\beta>3.
\end{equation}
Denote the flat measures of the two arms, restricted by
$\chi_\gamma(\log|w|)$, by $N_\pm^\circ$. For this section
use smooth functions $W$ on the entire plane satisfying
\begin{equation}\label{testdecay}
  |\nabla^j W(w)|\le C_W(1+|w|)^{-1-b-j},\quad 0\le j\le 3 .
\end{equation}
Functions of the actual radius below can just be smooth on
$[0,\infty)$ with the corresponding bounds there.

\begin{lemma}[The Arm in the Slit]\label{minus}
For a test as in \eqref{testdecay}, let $W_y$ denote its derivative
in the imaginary direction, and write
\begin{equation}\label{dnoise}
    Z(W)=2\int_0^\infty
          \left(\int_{4t}^\infty\sqrt{r-4t}\, W_y(-r)\dd r\right)
                                                        \dd B_t ,
\end{equation}
where $B$ drives the conditional chord. For $a_\gamma$ in
\eqref{axis}, one has
\begin{align}
 \frac{N_-^\circ(W)-\int_0^\infty W(-r)\dd r}{\gamma}
   = Z(W)-\int_0^\infty
      \chi_\gamma(\log r)\,r a_\gamma(\log r) W_y(-r)\dd r
      +o_{\PP}(1).\label{minusformula}
\end{align}
The estimate is uniform in probability on compact one-parameter
families with the same bounds on the first parameter derivative.
It also holds for a radial test $W(w)=w_0(|w|)$ as specified
above, in which case both leading terms on the right vanish.
\end{lemma}
\begin{proof}
Choose smooth cutoffs in $\HH$ equal to one for
$|\arg w-\pi/2|\le\pi/8$, $|2\log|w||\le M \mathcal T_\gamma+1$,
and vanishing for $|\arg w-\pi/2|\ge\pi/4$ or
$|2\log|w||\ge (M+1)\mathcal T_\gamma$. Use bounded derivatives in
the logarithmic variables. Denote the product by $\tau_\gamma$.
By Lemma~\ref{chart}, with probability tending to one the
integral on the second arm equals $N_\xi(f_\gamma)$ for the
independent chord, where
\[
 f_\gamma(w)=\e^{\kap c_0/8}\tau_\gamma(w)
   \chi_\gamma(\log|\psi(w)|)\,W(\psi(w))|\psi'(w)|^d .
\]
The measure $N_\xi$ here uses \eqref{norm}. The cutoffs on the
preimage do not change the integral on this event. For fixed
$M$ the errors in \eqref{logq} are $o_{\PP}(1)$ throughout
the enlarged band. On its good slit event $|\psi(w)|\asymp |w|^2$
and $|\psi'(w)|\asymp |w|$ on the support. Derivatives through
order three in logarithmic variables of $\psi$ are $O(|w|^2)$
there. The same estimates hold with fixed constants by discarding
a slit event of vanishing probability. We may set the test to
zero on that exceptional slit event, before drawing the chord.

On the $j$-th annulus of Lemma~\ref{series} we therefore have
\[
   M_j\le C C_W \e^{dj}(1+\e^{2j})^{-1-b}.
\]
For radial tests bounded derivatives in $r$ give the same
estimate since the annuli avoid zero. After multiplication by
the factor in that lemma the bound is summable uniformly once
$d-1<b/2$. On compact sets the limiting test is
$2|w|\,W(w^2)$ times the fixed angular cutoff. At $w=iv$ the
horizontal derivative of this test is $4v^2 W_y(-v^2)$.
Substituting $r=v^2$ in \eqref{R} gives \eqref{dnoise}.
The centered chord term, after division by $\gamma$, thus
differs from $Z(W)$ by $o_{\PP}(1)$.

It remains to integrate $f_\gamma$ on the imaginary axis.
By \eqref{logq} the additional factor
$\e^{\kap c_0/8}|\psi'|^{d-1}$ differs from one by
$O(\kap(1+|\log r|))$ on the support. Its integrated effect is
$O_{\PP}(\kap)$ by \eqref{testdecay}. The ordinary line element in
\eqref{axis} is
$\sqrt{1+\gamma^2(a_\gamma'(\log r))^2}\dd r$.
The extra factor contributes $O_{\PP}(\gamma^2)$ since all
fixed powers of $1+|\log r|$ are integrable against
$(1+r)^{-1-b}\dd r$. Taylor expansion of
$W(-r\e^{i\gamma a_\gamma})$ gives the second term in
\eqref{minusformula}, with an integrated remainder
$O_{\PP}(\gamma^2)$ by the same estimate. Removing the cutoff
from the zeroth-order term costs $o(\gamma)$ by \eqref{M}.
The computation is exact in the angular variable for a radial
test. For a parameter in a compact interval apply the same
bounds to its derivative, and bound the supremum of the
stochastic error by the error at one endpoint plus the integral
of the absolute derivative error. Conditional $L^2$ convergence
and domination on the good slit event justify this integration.
\end{proof}

\begin{lemma}[The Outgoing Arm]\label{plus}
For any radial test as in Lemma~\ref{minus},
\begin{equation}\label{rad}
    N_+^\circ(w_0(|\cdot|))=\int_0^\infty w_0(r)\dd r
                                           +o_{\PP}(\gamma).
\end{equation}
For any $W$ in \eqref{testdecay},
$N_+^\circ(W)=\int_0^\infty W(r)\dd r+\tight(\gamma)$.
Let $W_q(w)=\rho_0(q+w)$ where $\rho_0$ satisfies
\eqref{testdecay} in the same coordinates. For this family,
\begin{equation}\label{remoteplus}
 \lim_{R\to\infty}\limsup_{\gamma\downarrow0}
 \PP\left\{\sup_{R\le q\le2R}
  \frac{|N_+^\circ(W_q)-\int_0^\infty W_q(r)\dd r|}{\gamma}>
                         \epsilon\right\}=0\qquad(\epsilon>0).
\end{equation}
\end{lemma}
\begin{proof}
Resample the outgoing arm given the other arm and use the radial
case of Lemma~\ref{minus}. The test and the cutoff in \eqref{rad}
are invariant under the choice of direction of the conditioning
arm. In particular the estimate holds uniformly on compact
families $w_0(r)=W_q(r)$ by the last assertion of that lemma,
regardless of subsequent selection of the parameter.

For the angular change from $r$ to a point of the outgoing arm
at radius $r$, \eqref{armangle} gives an absolute error for
$W_q$, $q\ge1$, bounded by
\[
 C C_\gamma \gamma r(1+|\log r|)^2(1+q+r)^{-2-b}.
\]
This uses the comparability of $|q+r\e^{i\theta}|$ and $q+r$
throughout the short angular interval. For $W$ omit $q$ in
this bound. To bound the error integral, dominate the radial
factor without $C C_\gamma\gamma$ by
$C(1+q)^{-b/2}(1+r)^{-1-b/4}$, using the boundedness of
$r(1+|\log r|)^2$ for $0<r<1$. The radial integral of the
last power against $N_+^\circ$ is tight. Indeed it follows by
the annular estimates with exponent $b/4$ in place of $b$
(or by the radial proof before removal of the zeroth-order
cutoff). Equation \eqref{rad} applied on each fixed $[R,2R]$
now gives \eqref{remoteplus} in the stated order of limits.
\end{proof}

\begin{lemma}[Cancellation on the Incoming Arm]\label{cancel}
Suppose $\rho_0$ in Lemma~\ref{plus} satisfies
$k(u)=(\rho_0)_y(u)$ and \eqref{gdef}. Then
\begin{equation}\label{cancelestimate}
 \sup_{R\le q\le2R}
 \left|\int_0^\infty\chi_\gamma(\log r)\,
                   r a_\gamma(\log r)k(q-r)\dd r\right|
       \le C C_\gamma R^{-b}(1+\log R)^3,\qquad R\ge 2 .
\end{equation}
\end{lemma}
\begin{proof}
Extend $B_\gamma(r)=\chi_\gamma(\log r)r a_\gamma(\log r)$
by zero for $r\le0$. For $j=0,1,2$ its derivatives on $r>0$
are bounded by $C C_\gamma r^{1-j}(1+|\log r|)^2$.
After $u=q-r$, the cancellations replace $B_\gamma(q-u)$ by
\[
       B_\gamma(q-u)-B_\gamma(q)+u B_\gamma'(q).
\]
For $|u|\le q/2$ its absolute value is at most
$C C_\gamma(1+\log q)^2u^2/q$. Since
$|k(u)|\le C(1+|u|)^{-2-b}$, this part costs at most
$C C_\gamma q^{-b}(1+\log q)^3$, including $b=1$.
For $|u|>q/2$ bound the three terms directly by
$C C_\gamma(1+|u|)(1+\log(1+|u|))^2$ and integrate.
\end{proof}

\section{Sending the Mark to Infinity}\label{far}
We return to the sampling in \eqref{sampling}.
We choose a distant mark
by a normalized length test. A loop conditioned to pass through a prescribed
point with no compensating average would give a different
experiment.

\subsection{Removing the Length Bias}
Let $G_\gamma(\eta)$ denote the bounded weight multiplying
$\nroot_\kap$ in \eqref{sampling}, before normalization, and
$\mathcal Z_\gamma$ its mass. For a line $L'$ in $\ol U$ let $z_*(L')$
solve $T_{z_*}L'=L$ and let $G_0(L')$ be the limiting weight
computed with ordinary length on $L'$. Extend it by zero off
$\ol U$. It vanishes in a relative neighborhood of the boundary,
since the inverse images with $z\in\supp\omega$ are interior
to $U$. Denote by $\lambda_0(\dd L')=\dd\theta\dd s/(4\pi)$
the unnormalized line measure.

Proposition~\ref{linelaw} and Lemma~\ref{good} give
\begin{equation}\label{normalizer}
 \mathcal Z_\gamma\longrightarrow \mathcal Z_0=\int G_0\dd\lambda_0
                         =\frac{l_0}{4\pi\sqrt{\det H}}>0 .
\end{equation}
Indeed the first two derivatives in $z$ of the integrand in
\eqref{motion}, expressed relative to $Q_\eta$, converge off
the root with the measures on the arclength graph. Near the
root they are bounded by $C r^{-a_\infty}$ in round radius
$r$, since the motion fixes infinity and its parameter
derivatives there vanish at least linearly. By \eqref{dgood}
the omitted ball costs $O(r^{\beta-a_\infty})$ by summing
dyadic shells. This proves $C^2$ convergence by compactness of
the parameter ball. Take $c,C$ with strict margins for all
limiting lines and the ball constant large enough for Lemma~\ref{balls}.
Minimizers and Hessians then converge wherever the limiting
weight can be nonzero. All loops in $U$ hit one fixed disk
by taking the neighborhood small. Bounded convergence along the
limiting graph applies. To evaluate the integral, the inverse
image $T_z^{-1}L$ has angle and offset
$(\theta_0-z_1,s_0-z_2\cos z_1)$ with Jacobian $\cos z_1$.
At that base line the square root of the motion Hessian
determinant of the log length is
$\cos z_1\sqrt{\det H}/l_0$, by stationarity. These two factors
cancel in the integral.

We also need the graph and ball control after marking a point
in a fixed compact set. Here is a useful consequence of the
identity \eqref{flat}. For nonnegative compactly
supported continuous $f$,
\begin{align}
 \int N_\eta(f)\nroot_\kap(\dd\eta)
       &=c_\kap\int f(p)\dd^2 p
        \longrightarrow \tfrac12\int f(p)\dd^2p
        =\int\!\int_{L'} f\,|{\dd w}|\,\lambda_0(\dd L').
                                                   \label{sat}
\end{align}
On a disk restriction larger than the support, the same limit
holds when keeping only the bound \eqref{frost} and a
neighborhood of the arclength graph whose radius tends to zero
sufficiently slowly. On these sets $N_\eta(f)$ is uniformly
bounded and converges along the graph. The bounded convergence
argument uses Lemma~\ref{good}. Thus the nonnegative omitted mass tends
to zero by subtraction. By taking $f\ge1$ on a prescribed
compact, this gives the corresponding control integrated in
$\dd^2p\,\pr_\kap^p$ there. No estimate on the size of raw content
on each discarded path is needed.

For fixed $R>2$ take a continuous nonnegative $\chi_R^*$ on the
plane, supported where $R\le u\le2R$ and $|v|\le1$ in the
coordinates $L(u)+v\nn$, and satisfying
$\int_\R\chi_R^*(L(u))\dd u=1$. Weight by
$\int\chi_R^*(T_{z_\eta}p)N_\eta(\dd p)$.
Under \eqref{sampling} this variable tends to one in $L^1$
by \eqref{dgood}, the graph convergence and compact support
at fixed $R$. Consequently for any bounded Lipschitz function
$F_0$, normalized to have both bounds one,
\begin{align}
 \E_{\pi_\gamma}F_0(D_{\gamma,L})
   =\frac{c_\kap}{\mathcal Z_\gamma}\int_\C
       \E_{\pr_\kap^p}\!\left[
       G_\gamma(\eta)\chi_R^*(T_{z_\eta}p)F_0(D_{\gamma,L})
                              \right]\dd^2p+o_R(1), \label{mark}
\end{align}
where $o_R(1)$ tends to zero as $\gamma\to0$ for each fixed $R$.
A product with zero weight is set to zero.

Under $\pr_\kap^p$ define $L'$ to be the line through $p$
directed by $E=\e^{i\Theta}$ of the outgoing arm.
By Lemma~\ref{armbound} and its opposite-ray conclusion, the
loop approaches $L'$ in probability in based uniform distance.
For precision about parametrization, the radial path comparison
at the end of that proof gives convergence of the two ordered
arms up to increasing reparametrization. The angle estimate
identifies the direction in that coupling. Translation to bounded
$p$ preserves convergence. By \eqref{sat} the pair with $Q_\eta$
thus approaches the graph over this particular line under the
integrated marked law. It follows that in \eqref{mark} the
weight can be replaced in $L^1$ by
\begin{equation}\label{weight}
         G_0(L')\chi_R^*(T_{z_*}p).
\end{equation}
Indeed only a compact set of $p$ is involved, and the strict
margins and continuity used for \eqref{normalizer} apply on
the good ball event. On the limiting weighted law the good
event and interior choices just used have probability tending
to one. Any bounded extension of the tested variable off this
event gives the same result.

The normalized limiting measure on $(p,\Theta)$ in \eqref{mark}
has the following simple description. Sample $L'$ with law
$G_0\lambda_0/\mathcal Z_0$, and independently $q$ with density
$\chi_R^*(L(q))\dd q$. Set $p=T_{z_*}^{-1}L(q)$ and $E$ equal
to the tangent of $L'$ in the given orientation. In fact for
fixed direction, decomposing $\dd^2p$ into offset and arclength
gives $\dd s\,\dd q$ because $T_{z_*}$ is an isometry and its
parameter depends only on the line. The angle has density
$1/(2\pi)$ and $c_\kap\to1/2$, which gives precisely
$\lambda_0$. Conditional on the direction, the rotated and
translated pair of arms has a common law independent of
$(L',q)$. This follows from the rotation and translation covariance
of the two-sided whole-plane construction. In particular there
is no growing exceptional-set factor proportional to $R$ in this
normalized experiment.

\subsection{Linearizing the Minimum}
Use coordinates $p+Ew$ before the motion. Then
\[
           T_{z_*}(p+Ew)=L(q)+\ee w .
\]
Choose a smooth extension $\rho_0(w)$ of $\rho(L(0)+\ee w)$
which agrees outside small balls about the finite poles and
satisfies \eqref{testdecay}. We may cut off inside these balls
since the moved loops in $U$ avoid them. In these coordinates
$W_q(w)=\rho_0(q+w)$ and its imaginary derivative at a real
point $r$ is $k(q+r)$.

We explain the errors for fixed $R$ under the normalized marked
experiment. First, the omitted radii
$r=|w|<\e\gamma^M$ cost $O_R(\gamma^{M\beta})$ by
\eqref{dgood}. Radii $r>\e^{-1}\gamma^{-M}$ cost
$O_R(\gamma^{M(\beta-a_\infty)})$ by the root estimate for
\eqref{normalizer}. The bounds hold for the value and its first
motion derivatives. In the retained band the extra factor
$g(T_z(p+Ew))^{(d-1)/2}$ differs from one by
$O_R(\kap(1+\mathcal T_\gamma))$, with first derivatives satisfying the
same bound. Integrals of the remaining weights and their
absolute derivatives are bounded there. For example
$|\nabla\rho|(1+|w|)$ has the same decay as $\rho$ at infinity
and the round ball estimate controls its integral relative to
$N_\eta$ on this band, where the extra factor is bounded below.
Thus these replacements have cost $o_R(\gamma)$ in probability.
The classical tails cost $O_R(\gamma^M+\gamma^{Mb})$.

For the value, Lemmas~\ref{minus} and \ref{plus} give
$f_\eta(z_*)=l_0+O_{\PP,R}(\gamma)$. The same two estimates
apply to each first motion derivative of the planar weight at
$z_*$, giving $\nabla f_\eta(z_*)=O_{\PP,R}(\gamma)$ since
the classical derivatives vanish. In detail the derivatives are
linear combinations of translations and rotations of the
argument differentiated once, with coefficients bounded at
fixed $R$. The resulting functions satisfy \eqref{testdecay} by
\eqref{decay}, since the affine velocities grow at most linearly.
For these estimates at a randomly chosen pose, the functions
of $w$ are deterministic given $(L',q)$, independent of the
normalized arms, and bounded in the indicated norms for fixed
$R$. One can apply the estimates for each fixed parameter and
integrate bounded failure probabilities. The radial resampling
in Lemma~\ref{plus} uses rotation-invariant quantities.

Uniform convexity in \eqref{dgood} bounds $|z_\eta-z_*|$ by
$c^{-1}|\nabla\varphi_\eta(z_*)|$. Taylor's theorem gives a
change of order $O_{\PP,R}(\gamma^2)$ in the minimum value
relative to evaluation at $z_*$. Thus
\begin{equation}\label{lin}
 D_{\gamma,L}
  =\frac{N_+^\circ(W_q)+N_-^\circ(W_q)-l_0}{\gamma l_0}
      +o_{\PP,R}(1).
\end{equation}
Here $\int_0^\infty (W_q(r)+W_q(-r))\dd r=l_0$.
The representation \eqref{lin} is used inside bounded tests
in \eqref{mark}. It requires high probability bounds in the
marked experiment, without a density comparison at scale
$\gamma$ between that law and the original loop law.

\subsection{The Remaining Gaussian}
\begin{proof}[Proof of Theorem~\ref{disp}]
Let
\[
             K(v)=\int_{-\infty}^v\sqrt{v-u}\,k(u)\dd u .
\]
For the incoming arm the Gaussian in \eqref{dnoise} at fixed $q$
has the form $2\int_0^\infty K(q-4t)\dd B_t$ and variance
$\int_{-\infty}^q K(v)^2\dd v$. This follows by $u=q-r$ and
then $v=q-4t$. For $v\le-2$, scaling the tail gives
$|K(v)|\le C |v|^{-1/2-b}$. For $v\ge2$, subtract the constant
and linear terms of $(v-u)_+^{1/2}$ using \eqref{gdef}.
On $|u|\le v/2$ the remainder is bounded by
$C v^{-3/2}u^2$, and on the complement by
$C(\sqrt v+\sqrt{|u|}+|u|/\sqrt v)$. Integration gives
\[
          |K(v)|\le C v^{-1/2-b}(1+\log v).
\]
Thus $K\in L^2(\R)$. If its norm is zero, continuity gives
$K=0$ everywhere. Integrate $K(v)/\sqrt{x-v}$ over $v<x$.
Fubini is justified by the finite first absolute moment of $k$.
The result is $(\pi/2)\int_{-\infty}^x(x-u)k(u)\dd u$.
Two derivatives give $k=0$. The converse is immediate.

Use \eqref{mark} with the replacement \eqref{weight} and
\eqref{lin}. For each fixed $\epsilon>0$ the probability of an
error larger than $\epsilon$ on replacing the right side of
\eqref{lin} by $Z(W_q)/l_0$ tends to zero in the successive
limits $\lim_{R\to\infty}\limsup_{\gamma\to0}$.
For the outgoing arm this is \eqref{remoteplus}. For the incoming
arm it is \eqref{minusformula} and \eqref{cancelestimate}.
The angle factor $C_\gamma$ in that estimate does not depend
on $R$, since the law of the arm after rotation and translation
is fixed. No independence of the two error terms is required.
The error in a normalized Lipschitz test is bounded by $\epsilon$
plus twice this failure probability. The variances
$l_0^{-2}\int_{-\infty}^q K^2$ tend uniformly to $V_L$ for
$q\in[R,2R]$, so the mixtures of the centered Gaussian laws
converge to $\Nor(0,V_L)$. The left side of \eqref{mark} does
not depend on $R$. Send $\epsilon$ to zero to conclude.
\end{proof}

\section{Anchor Contacts and the Critical Law}\label{wedges}
\subsection{Locating the Minimum Relative to the Anchors}
\begin{lemma}[The Moved Trace]\label{anchorloc}
Under \eqref{sampling}, on any fixed sufficiently large disk the
moved loop $T_{z_\eta}\eta$ agrees in its sides with $L$ outside
a tube of random width $o_{\PP}(\sqrt\gamma)$.
\end{lemma}
\begin{proof}
We spell out the probability transfer, since bare convergence
in the uniform topology does not suffice at a contact.
In the argument of \eqref{mark} keep $R>2$ fixed. The error in
inserting the mark is bounded by the $L^1$ error of its total
weight, independently of any bounded measurable loop test.
This includes indicators of side failures. The $L^1$ replacement
\eqref{weight} has the same property. Under the resulting marked
law the auxiliary point lies in a fixed compact set. The proof
of Lemma~\ref{compareline} gives two opposite rays from this
point with error $o_{\PP}(\sqrt\gamma)$ on the disk. More
explicitly use \eqref{armangle} on
$\gamma\le|w-p|\le C_R$ and the improved angle comparison in
that proof. Closer points cost at most $\gamma$ in distance.
The line is the marked $L'$ of Section~\ref{far}. Its orientation
is identified by ordered convergence there. The two sides
outside the tube agree by the connectedness argument of
Lemma~\ref{compareline}, taking an enlarged disk if necessary.
By the linearization preceding \eqref{lin},
$|z_\eta-z_*(L')|=O_{\PP,R}(\gamma)$. Rigid motions change
a bounded disk by at most a constant times this error.
As $T_{z_*}L'=L$ the claim follows. All estimates here are
at fixed $R$, so there is no interchange with a diverging mark.
\end{proof}

\subsection{Polar Integration with the Side Constraint}
Under \eqref{sampling} apply $T_{z_\eta}$ and sample the sphere
independently. Denote the resulting quantum length by
$\widehat\ell_{\gamma,L}$. Set $B_\eta=D^2\varphi_\eta(z_\eta)$.
\begin{proposition}[Weight of a Smooth Stationary Line]\label{minlaw}
We have $\widehat\ell_{\gamma,L}\to l_0$ in probability.
For every continuous bounded test $b$ supported sufficiently close
to $L$ and every $l_\gamma\to l_0$,
\begin{equation}\label{profile}
 p_\gamma(l_\gamma)\E[b(\eta)\mid\ell_\gamma=l_\gamma]
      =p_LJ_L\,b(L)\,\PP\{\widehat\ell_{\gamma,L}\le l_\gamma\}+o(1).
\end{equation}
In particular the local contribution to the density cannot exceed
$p_LJ_L+o(1)$ for tests between zero and one. In the coordinate
$x=\gamma^{-1}\log(l_\gamma/l_0)$ the distribution functions on
the right have a common Lipschitz bound.
\end{proposition}
\begin{proof}
The mass in \eqref{normalizer} was evaluated before applying
the side constraint. By the proof there and the graph convergence
of Lemma~\ref{good}, the restrictions \eqref{dgood} fail on
$U$ only on mass $\negl$. Here the constants were chosen with
strict margins for all limiting lines in $\ol U$. In particular
$C^2$ convergence of the length follows by truncation at infinity
using \eqref{frost} and uniform avoidance of all finite poles.
The minimum values converge in probability to $\log l_0$ under
this normalized sampling. Lemmas~\ref{gamma} and \ref{noise} give
the asserted convergence of $\widehat\ell_{\gamma,L}$. Its scaled
logarithm is the sum of a variable from the loop and centered
field with the independent $V_\gamma$. The common bound on
$q_\gamma$ proves the Lipschitz assertion.

\lead{Averaging in polar coordinates.}
Use \eqref{kernel} with $P=1$ and first integrate against the
unnormalized rooted measure. Average over the individual isometries
$T_z$ with density $\omega$. For a sufficiently small support
of $b$ all contributing base loops lie in $U$, by compactness
of the parameter support. Retain the indicator of separation of $T_z\eta$ inside this
integral. The discarded mass costs $\negl$ after division
by $\gamma$. Work along a good sequence
approaching the arclength graph and write $y_\gamma=\log l_\gamma$.
As in Lemma~\ref{average}, use the clipped error and introduce
polar coordinates $z=z_\eta+r e$ with $|e|=1$. Along each ray set
\[
 v=(y_\gamma-\varphi_\eta(z))/\gamma,\qquad
 u_\eta=(y_\gamma-\varphi_\eta(z_\eta))/\gamma .
\]
The upper endpoint of $v$ is $u_\eta$. The lower endpoint at
$|z|=4a$ tends to $-\infty$ uniformly in direction by the
Hessian bound and $|z_\eta|<3a$. After substitution the factor apart from the indicator
multiplying $\E_{\rm c}q_\gamma(v-\xi_{T_z\eta})$ is
\[
    \omega(z)b(T_z\eta)\,\frac{r}{\partial_r\varphi_\eta(z)} .
\]
This is bounded by uniform convexity. For fixed $v$ belonging
to the ray image, $r\to0$ since the minimum tends to $\log l_0$.
The factor differs by $o(1)$ from
$\omega(z_\eta)b(L)/(e^TB_\eta e)$ by $C^2$ convergence.
By Lemma~\ref{noise} we may likewise replace the error by
$\xi_{T_{z_\eta}\eta}$. Both integrands have the bound
$C_2/(1+v^2)$ as in \eqref{matrix}. Apply dominated convergence to
the difference, keeping the same indicator $v\le u_\eta$ in
both expressions. No limit of $u_\eta$ is needed.

\lead{The side constraint.}
Write $L'$ for the limiting base line and $z_*$ for its unique
pose sending it to $L$. The derivative of line coordinates
in the motion variables at this pose is
$M_*=\operatorname{diag}(1,\cos z_{*,1})$. The same derivative
is obtained by applying $T_{z_\eta+re}T_{z_\eta}^{-1}$ to $L$
at $r=0$ and passing to the limit $z_\eta\to z_*$. For an
incident anchor, its signed distance from this perturbed line
has linear term given by the corresponding defining inequality
of $D_L$ evaluated at $M_*e$, using the sign for its desired
side. This follows by differentiating $n_\theta\cdot w-s$.
The remainder is $o(r)$ along these sequences. Nonincident
anchors have strict signs.

The preceding replacements of the bounded factors remain
valid with the indicator present, using their absolute errors.
At a limiting weight zero the integral is negligible. At
positive weight we may assume the side error in
Lemma~\ref{anchorloc} divided by $\sqrt\gamma$ tends to zero.
One can discard an event of vanishing $\pi_\gamma$-probability
after the replacements since the absolute integral is bounded
by $C\omega(z_\eta)$ and the Hessians are uniformly bounded.
Equivalently, restrict to errors at most $\epsilon_\gamma
\sqrt\gamma$ for some deterministic $\epsilon_\gamma\downarrow0$.
For $r\ge t\sqrt\gamma$, $t>0$ fixed, $r\to0$, the indicator
therefore agrees eventually with $\one_{\{M_* e\in D_L\}}$
for each direction except the finitely many boundary directions.
The inverse images of the anchors stay in the fixed disk used
in Lemma~\ref{anchorloc}. The missing range $0\le r<t\sqrt\gamma$
costs at most $Ct^2$, uniformly even for unbounded $u_\eta$,
since its $v$-interval has length at most $Ct^2$ and the
density is bounded. Dominated convergence followed by $t\downarrow0$
justifies the angular replacement. These statements along good
sequences give the integrated estimates by the same compactness
and coupling argument as in Section~\ref{limit}.

We have $B_\eta\to B_*=M_*^TH_LM_*/l_0$. Integrating the density
of a centered normal vector of precision $B_*$ in polar
coordinates gives
\[
 \int_{|e|=1}\frac{\one_{\{M_*e\in D_L\}}}{e^T B_* e}\dd e
   =\frac{2\pi}{\sqrt{\det B_*}}\,
        \PP\{\Nor(0,l_0H_L^{-1})\in D_L\}
   =\frac{2\pi p_L}{\sqrt{\det B_*}} .
\]
Here $\dd e$ is angular arclength. The denominator on the right
can be replaced by $\sqrt{\det B_\eta}$ with vanishing error.
Integration in $v$ up to $u_\eta$
now gives precisely the probability of a length at most
$l_\gamma$ on the moved loop, up to the clipping error of
Lemma~\ref{noise}. All resulting terms are bounded. Thus the same
coupling and subsequence argument as in Section~\ref{limit}
allows integration over the good base loops. At the boundary
of $U$ all limiting weights vanish. Using \eqref{normalizer}
and dividing by $l_\gamma$ and the separating mass, the constant apart from $p_L$ is
\[
    \frac{2\pi}{l_0}\,\frac{2\pi}{|A-B|}\,
               \frac{l_0}{4\pi\sqrt{\det H}}=J_L .
\]
This proves \eqref{profile}.
\end{proof}

\subsection{Removing the Sphere from the Remaining Probability}
Under the normalized law \eqref{sampling} put
\[
 D_{\gamma,L}=\frac{\varphi_\eta(z_\eta)-\log l_0}{\gamma},
 \qquad \nu_L=h\,s_L^g/l_0 .
\]
This displacement involves the loop alone. Let $\mathcal H_g$ be
the round-mean-zero Cameron--Martin space with squared norm
$(2\pi)^{-1}\int|\nabla_g v|^2\dd A_g$. Define $u\in\mathcal H_g$
and an operator $K$ there by
\[
 \langle u,v\rangle=\int v\dd(\nu_L-\mu),\qquad
 \langle Kv,w\rangle=\int vw\dd\mu-\int v\dd\mu\int w\dd\mu .
\]
The expressions extend from smooth functions by finite Green
energy and the Sobolev inequality, respectively.

\Needspace{12\baselineskip}
\begin{cor}[A Scalar Test Involving Only the Loop]\label{scalar}
Let $\Phi$ be the standard normal distribution function and put
\begin{equation}\label{spherevar}
 \sigma_L^2=\frac1{4\delta}
          +\frac14\langle u,(I+\delta K)^{-1}u\rangle .
\end{equation}
Then
\begin{equation}\label{cdf}
 \sup_{x\in\R}\left|
 \PP\{\widehat\ell_{\gamma,L}\le l_0 e^{\gamma x}\}
       -\E\Phi\left(\frac{x-D_{\gamma,L}}{\sigma_L}\right)
                                      \right|\longrightarrow0 .
\end{equation}
Consequently the distribution function on the left of the
difference is uniformly $\Phi(x/s_L)+o(1)$.
\end{cor}

\begin{proof}
We record the centered Gaussian limit needed here to specify its
normalization. Let $\mathcal W$ be the isonormal process on
$\mathcal H_g$ representing the GFF, with
$X(\nu_L)-X(\mu)=\mathcal W(u)$. Use $U=X(\mu)$ and
$Y=\int{:}X^2{:}\dd\mu$. The latter is the second Gaussian chaos
obtained by smoothing. Its variance is $2\int G^2\dd\mu^{\otimes2}$,
finite by the ball bound. The mixed covariance estimate of
Lemma~\ref{noise} proves the $L^2$ convergence. Moreover
\[
 Z_\gamma=1+\gamma U+\tfrac12\gamma^2Y+O_{L^2}(\gamma^3).
\]
Indeed the squared error integrates the Taylor remainder after
degree two of $\exp(\gamma^2G)$, by orthogonality of Wick powers.
The logarithm expansion in probability and Lemma~\ref{gamma}
therefore give
\[
 W_\gamma\longrightarrow\exp\{-\tfrac\delta2(Y-U^2)\}
                              \qquad\text{in } L^1(\PP_X).
\]
For clarity, in a smooth orthonormal basis the coefficients of
$Y$ as a Wick quadratic form are $\int e_i e_j\dd\mu$.
This follows by pairing with
$\mathcal W(e_i)\mathcal W(e_j)-\delta_{ij}$ and using the
Gaussian product formula. Thus $Y-U^2+\E U^2$ is the centered
quadratic form of $K$, which is Hilbert--Schmidt by its finite
variance. The operator is nonnegative by Cauchy--Schwarz.

In an eigenbasis with eigenvalues $\lambda_i\ge0$, this form is
the $L^2$ sum of $\lambda_i(Z_i^2-1)$ for independent standard
normals $Z_i$. For every $p>1$ the exponential of $-\delta/2$
times its first $n$ terms has $p$-th moment
\[
       \prod_{i\le n}\left(\frac{e^{p\delta\lambda_i}}
                                {1+p\delta\lambda_i}\right)^{1/2},
\]
bounded uniformly since $\sum\lambda_i^2<\infty$. Hence the
normalized limiting tilt makes the coordinates independent
centered Gaussians of variances $(1+\delta\lambda_i)^{-1}$,
by finite-dimensional integration and passage to the limit.
The same formula for linear combinations follows by $L^2$
approximation. In particular the centered field laws converge
in total variation to this tilt.

Under \eqref{sampling} the moved measures converge in probability
to $s_L^g$ and obey the common power bound. By Lemma~\ref{noise}
and its linear expansion,
\[
 \gamma^{-1}\log(\widehat\ell_{\gamma,L}/l_0)
    = D_{\gamma,L}+\tfrac12\mathcal W(u)+V_\gamma+o_{\PP}(1).
\]
Here the last two named variables are independent of the sampled
loop. Their sum converges to a centered Gaussian of variance
$\sigma_L^2$. Its distribution functions converge uniformly by
continuity of the limit. Averaging this uniform approximation
over any displacements preserves the error. For the remainder
use upper and lower shifts by a fixed $\epsilon>0$, then send
$\epsilon$ to zero using the bounded Gaussian density.
This proves \eqref{cdf}. By Theorem~\ref{disp} convolution with
the independent normal has the stated limit, uniformly in $x$
since the limiting distribution is continuous.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{comp} and the global density assertion]
The nonregular lines are finite by Proposition~\ref{pencil}.
A stationary one missing finite poles has positive definite
Hessian by \eqref{uniformconv} evaluated at stationarity,
which also makes the coordinate change a congruence.
Use disjoint continuous cutoffs near these lines. The smooth
ones contribute the sum in \eqref{law} by Proposition~\ref{minlaw}
and Corollary~\ref{scalar}. Each is isolated on its level
nearby by strict minimality. For the others, shrink cutoffs
about the finite-pole contacts and use Proposition~\ref{noatom}.
On the remaining part apply the localized \eqref{final} and
divide by $l_\gamma$. Removing the cutoffs there gives
$\mathcal C_l^{\rm reg}$ by bounded convergence for this finite
measure. Its positivity in the interior follows from
Proposition~\ref{bounded}. This proves \eqref{answer}.
The coarea density at regular levels integrates to one since the
exceptional values are finite and the classical law is absolutely
continuous. Pointwise convergence almost everywhere now gives
$L^1$ convergence by applying dominated convergence to the
minimum of the two probability densities.
\end{proof}
\begin{cor}[Area at a Critical Length]\label{critarea}
For $P$ as in \eqref{kernel}, the formula for
$K_\gamma(b,P;\log l_\gamma)/l_\gamma$ is \eqref{answer}
with the continuous part multiplied by $\E P(N)$ as in
\eqref{final} and each factor $\Phi(x_\gamma/s_L)$ replaced by
\[
 \E\!\left[P(2\Astar V)\one_{\{V+Z_L\le x_\gamma\}}\right],
 \qquad
 V\sim\Nor(0,1/(4\delta)),\quad
 Z_L\sim\Nor(0,s_L^2-1/(4\delta))
\]
with $V,Z_L$ independent.
\end{cor}
\begin{proof}
In the polar calculation replace $q_\gamma$ by
$Q_{\gamma,P}$. The bounds remain integrable by \eqref{envelope}
and Lemma~\ref{noise}. Its integral up to the random cutoff is
the same event weighted by $P(d_\gamma(V_\gamma))$. The Gaussian
limit in Corollary~\ref{scalar} preserves the separate independent
area coordinate. Truncate that coordinate by \eqref{envelope}
and pass to the limit along any subsequence with $x_\gamma$
converging in the extended real line. The boundary of the event
has probability zero since $V$ has a density. The localized
regular and conical proofs allow the same tests, giving the result.
\end{proof}

\section{Extreme Lines and Their Weights}\label{ends}
The absolute estimate \eqref{answer} does not suffice when the
density tends to zero. We now keep the first nonzero term at both
ends of the classical interval. In these sections
\[
 l\in\{l_-,l_+\},\qquad l_\gamma=l+\gamma x,\qquad |x|\le C .
\]
Here $x$ is an ordinary length increment in units of $\gamma$.
All asymptotics are uniform on each such compact set of increments.
For a candidate $L$ put $L(u)=s_0\nn+u\ee$ as in \eqref{gdef},
with $\nn$ pointing left. For an anchor $P$ write
$\varepsilon_A=-1,\ \varepsilon_B=1$. A line displaced a signed
normal distance $d$ above $P$ passes its side test if
$\varepsilon_P d>0$.

\begin{lemma}[Endpoint Geometry]\label{endgeo}
There are finitely many oriented candidates at either end.
A minimizer misses all finite poles. It is either stationary or
has exactly one incident anchor $P$ and, in coordinates
$\theta-\theta_0=t$, $d=\varepsilon_P(s-n_\theta\cdot P)$, satisfies
\begin{equation}\label{edgeform}
 F=l_-+g_L d+\tfrac12 h_L t^2+o(|d|+t^2),\qquad g_L,h_L>0 .
\end{equation}
Every maximizer contains at least one finite pole. If there is
only one such pole, there is also an uncharged anchor on the line.
When both anchors are incident in this case the pole lies strictly
outside their segment.
\end{lemma}
\begin{proof}
We first record the cusp coefficient. For a radial smooth cutoff
equal to one near a pole $q_i$ and supported away from other
poles, denote the integral of the localized density along a line
by $F_i$. We relabel the incident marks locally as $q_i$ with
their corresponding orders $a_i$. Write $d$ for signed normal displacement from $q_i$,
$\theta$ for its angle and put
\[
 \beta_i=1-a_i,\qquad p_i^*=1/\beta_i,\qquad
 B_i=\frac{c_i a_i}{1-a_i}
           \int_\R(1+v^2)^{-1-a_i/2}\dd v .
\]
Here $c_i$ is from \eqref{tangentpole}. Uniformly in angle,
\begin{equation}\label{cuspval}
 F_i(\theta,d)-F_i(\theta,0)=-B_i|d|^{\beta_i}
                                      +o(|d|^{\beta_i}).
\end{equation}
Indeed differentiate for $d\ne0$, multiply by $|d|^{a_i}$
and rescale by $|d|$. The derivative bound gives an integrable
majorant $C(1+|v|)^{-1-a_i}$. Equation \eqref{tangentpole}
gives the limit $-\beta_iB_i\sgn d$. Integrate from zero by
continuity. The function $F_i(\theta,0)$ is smooth in angle
by the estimates for a pencil.

At any incident line choose a direction strictly into the strip
moving every incident pole off the line to first order. Its
existence follows from the open tangent cone and exclusion of
finitely many linear conditions. The negative cusp terms dominate
the terms linear in the increment, so this cannot be a
minimum. At a smooth single-anchor minimum the first derivative
along the pencil is zero and \eqref{squares} gives the strictly
positive second derivative. If the remaining derivative is
nonzero it is positive inwards, giving \eqref{edgeform}.
At a line containing both anchors the two orientations represent
the same length with opposite feasible sectors in a common
unoriented chart. At a smooth extremum the gradient therefore
vanishes. The positive definite Hessian excludes a smooth
maximum there. The other possible smooth maxima are excluded by
Proposition~\ref{pencil}. Its proof also gives finiteness of
the minima, using the anchor pencils for boundary minima.
For a sole pole on the segment between two incident anchors,
a two-sided interval of its pencil consists of weak separators
after allowing reversal. This includes the case of a pole at an
anchor. It contradicts strict convexity at a maximum.
\end{proof}

\subsection{A Gaussian Field Modulo Affine Functions}
Choose two distinct abscissas $u_1,u_2$ and let $\lambda_j(u)$
be their affine interpolation weights. For a function $f$ put
$\Pi f=f-\lambda_1 f(u_1)-\lambda_2 f(u_2)$.
With real white noise $\mathcal W_0$ of Lebesgue intensity define
\begin{equation}\label{bridge}
 W(u)=\int_\R \Pi_u\big[(v-u)_+^{1/2}\big]\,\mathcal W_0(\dd v).
\end{equation}
We use $W$ only with these two points specified. Its evaluations
at any other distinct abscissas have nonsingular joint covariance.
Indeed, in a vanishing linear combination of the kernels each
coefficient must vanish at its distinct square-root singularity.

Here are useful bounds. The kernel is $O_u(v^{-3/2})$ at positive
infinity by Taylor's theorem and vanishes far to the left.
On a compact $u$-interval the squared increment norm for
$0<r=|u-u'|<1/2$ is at most $C r^2(1+|\log r|)$.
On a bounded $v$-interval use the $O(\sqrt r)$ difference
within $2r$ of a corner and $Cr/\sqrt{|v-u|}$ away from it.
Beyond twice the compact range differentiate the Taylor
remainder, giving $Cr v^{-3/2}$. Consequently the process has
a version locally H\"older of every exponent below one with all
finite moments of these local norms, by the Gaussian moment
bounds and Kolmogorov's criterion. Also
\begin{equation}\label{bridgegrowth}
 \|W(u)\|_2\le C(1+|u|)\sqrt{1+\log(2+|u|)}.
\end{equation}
For $|v|\le C(1+|u|)$ bound the first square root in $L^2$
directly and write the interpolant as one square root plus an
affine coefficient times the difference of two fixed translates.
The squared norm of this difference is logarithmic on that
range. Beyond it integrate the squared Taylor bound
$C(1+|u|)^4 v^{-3}$. These estimates also hold if white noise
is restricted to $v\le q$, or after orthogonal projection to
condition on finitely many zero evaluations.

Let $k(u)=\partial_{\nn}\rho(L(u))$ away from incident poles
and put $T=\int_\R k(u)W(u)\dd u$ whenever $W$ has been pinned
to zero at all incident finite poles. The integral is absolutely
convergent almost surely and in mean, since $|k|\le
C|u-u_i|^{-1-a_i}$ at the poles and $|k|=O(|u|^{-2-b})$
at infinity. Use any local H\"older exponent above $\max a_i$.
Write $\phi_s$ for the normal density of standard deviation $s$.
The sphere variance $\sigma_L^2$ is given by \eqref{spherevar},
with $\nu_L=h s_L^g/l$ also at contact. Its Green energy is finite
by the ball bound in Lemma~\ref{noise}. Set $s_* = l\sigma_L>0$.

\subsection{Weights at the Lower Endpoint}
For a stationary minimum set
\begin{equation}\label{smoothweight}
 e_L=0,\qquad C_L(x)=p_L J_L\Phi(x/(l s_L)).
\end{equation}
Here $s_L$ is as in \eqref{weights}. For a minimum in
\eqref{edgeform}, choose $u_1$ at the anchor and $u_2$ arbitrary
and distinct. Put
\begin{equation}\label{edgeweight}
 e_L=\tfrac12,\quad
 C_L(x)=\frac1{2|A-B|}\int_\R\int_0^\infty
 \E\phi_{s_*}\big(x-g_L y-h_L t^2/2-T\big)\dd y\dd t .
\end{equation}
The choice of $u_2$ cancels by $\int (u-u_1)k(u)\dd u=0$,
the angular derivative in the pencil through $P$.
Equivalently the integral in \eqref{edgeweight} equals
$2\sqrt{2/h_L}\,\E[(x-Z)_+^{1/2}]/g_L$ before the prefactor,
for $Z\sim\Nor(0,s_*^2+\var T)$. This follows by integration
in $y$ and then in $t$.

\subsection{Weights at the Upper Endpoint}
Let $m\ge1$ be the number of distinct incident finite poles.
For $m\ge2$ list them in decreasing order of abscissa,
$u_1>\dots>u_m$. For $m=1$ use its abscissa $u_1$ and choose
$u_2$ at an incident uncharged anchor, using $A$ if both occur.
Put $n=\max(2,m)$ and set $p_2^*=1$ when $m=1$.
Write $Z=(W(u_i))_{3\le i\le m}$, with density $f_Z$, using
$f_Z(0)=1$ for the empty vector. In the following expectation
condition the Gaussian field on $Z=0$ by orthogonal projection.
For $y\in\R^n$ define
\[
 U_y(u)=\begin{cases}W(u)+\lambda_2(u)y_2,&m=1,\\ W(u),&m\ge2,\end{cases}
 \qquad
 T_y=\int_\R k(u)U_y(u)\dd u .
\]
For each incident anchor impose $\varepsilon_P y_i>0$ if it is
at pole $i$, and $\varepsilon_P U_y(u_P)>0$ otherwise, where
$P=L(u_P)$. Write $I_y$ for the indicator of all these tests.
Define
\begin{align}
 e_L&=1+\sum_{i=1}^m(p_i^*-1),\nonumber\\
 C_L(x)&=\frac{f_Z(0)}{2|A-B|\,|u_2-u_1|}
    \int_{\R^n}\E\left[I_y\,
     \phi_{s_*}\left(x+\sum_{i=1}^m B_i|y_i|^{\beta_i}-T_y\right)
                                  \,\middle|\, Z=0\right]\dd^ny .
 \label{peakweight}
\end{align}

Each weight is continuous, finite and strictly positive. For
$m\ge2$ use nonsingularity at the remaining uncharged anchors
and integrability of the Gaussian density after adding the
Gaussian $T$. The inequalities at charged anchors just restrict
signs. For $m=1$ the coefficient $g=\int k\lambda_2$ is the
pencil derivative per unit signed displacement at the second
point. Indeed the normal velocity along this pencil is
$\lambda_2$ and the tangential velocity in a parametrization
about the pole is zero at first order. If there is one incident
anchor then $g y_2<0$ on its allowed half-line, by strict
convexity and maximality at the endpoint. If there are two,
the second inequality comes from a point with $\lambda_2(u_P)>0$
by Lemma~\ref{endgeo}. Together they force $|y_2|\le C|W(u_P)|$
and give an interval of positive length with positive probability.
For example, integrating first in $y_1$ against the shifted
Gaussian costs at most a fixed polynomial in
$1+|x|+|T|+|y_2|$, by $v=B_1|y_1|^{\beta_1}$.
These bounds also give continuity by truncation on compacts.

\lead{An example of the power.}
At a double contact of orders $a_1=a_2=1/2$, the density has
order $\gamma^3$. A third incident pole of the same order adds
one power, giving $\gamma^4$. It costs one power to place a
fluctuation of size $\gamma$ in an interval of size $\gamma^2$.
Only the first two displacements are free line parameters.

\section{First Variations With Polynomial Error Bounds}\label{more}
We need estimates that remain useful on events of probability
a fixed power of $\gamma$. In decay estimates $b$ denotes
$1-a_\infty$ as in Section~\ref{stationary}. Write $O_{\rm hp}(\gamma^c)$ for a
bound $C\gamma^c$ outside an event of mass $\negl$ as in
Section~\ref{control}. None of the exponents $c>0$ below need
be optimal. We shall use a possibly smaller positive exponent
after a finite number of estimates. All mark ranges in this
section are fixed before sending $\gamma$ to zero.

\begin{lemma}[A Rate for Smooth Tests]\label{morechord}
On a fixed compact subset of $\HH$, for some $\delta_1>0$
independent of the fixed moment $p\ge2$, the difference of the
two sides of \eqref{clt} has $L^p$ norm at most
$C_p\gamma^{\delta_1}\|f\|_{C^2}$ for sufficiently small $\gamma$.
\end{lemma}
\begin{proof}
Normalize the test norm to one. Use \eqref{mart} and
Burkholder--Davis--Gundy as in Lemma~\ref{bump}. The bound
\eqref{dom} is valid with $L^p$ in place of $L^2$, since
Lemma~\ref{reverse} permits an arbitrarily high fixed moment.
Integrate in $u=x/y$ against $A_\kap p_\kap(u)\dd u$ and in $y$
against $y^{d-1}\dd y$. The range $y<r<1$ costs $O_p(r^{1/2})$
in $L^2(\dd t;L^p(\PP))$. Indeed the time $L^2$ norm of the
decay factor is at most $Cy^{2/3}(1+y^{-1/10})$, and we
integrate against $C(1+y^{-1})$. The range $t>r^{-1}$ costs
$O_p(r^{1/2})$ by the late-time estimate. Here the subscript
$p$ on deterministic bounds indicates dependence on the index.
The same bounds hold for the zero-driver integrand.
The angular tail $|u|>\gamma^{1/2}$ costs any fixed power
by \eqref{mass} with higher moments.

For the remaining region, compare the reverse solutions driven
by $\gamma\wh B$ and zero, starting at the same $w$ of height
at least $r/2$. Their difference is bounded by
\[
 \gamma\sup_{s\le t}|\wh B_s|
  \exp\left\{\int_0^t
       \frac{2\dd s}{|W_s^\gamma W_s^0|}\right\}
 \le C\gamma\sup_{s\le t}|\wh B_s|(1+\sqrt t/r).
\]
For the inequality take the arithmetic mean of the two inverse
squares and integrate the two logarithmic height equations.
The bound holds on disks of radius $r/4$ about the test points.
Cauchy estimates give the analogous derivative errors through
order two with a loss at most $C r^{-2}$. Both maps and their
first two derivatives on the bounded real and height range
have $L^p$ bounds polynomial in $1/r$ with exponents independent
of $p$. The first derivatives also have deterministic lower
bounds $(1+4t/y^2)^{-1/2}$ by integrating the log derivative
against the log height. Thus the change of $|F'|^d$ and its
first derivative costs at most a fixed polynomial loss times
the map errors and $|d-1|$. This follows directly from
$\partial_x|F'|^d=d|F'|^{d-2}\Re(F''\overline{F'})$, bounding
differences of the two positive moduli by $|\Delta F'|$.
Moving the deterministic input $y(u+i)$ to $iy$ costs
$C\gamma^{1/2}$ times a polynomial by the same estimates.
The weight $y^{d-1}$ changes by $O(\kap(1+|\log r|))$.
Hence the truncated norm of the coefficient error is at most
$C_p r^{-C}\gamma^{1/2}$ for an absolute finite exponent $C$
on this compact support, including the time integration.
Take $r=\gamma^\eta$ with $\eta>0$ sufficiently small and
use \eqref{expect}. This proves the stated power rate.
\end{proof}

\subsection{The Normal Coordinate of a Chord}
Let $\xi$ be the standard chord and $z=\xi(T)=x+iy$.
Write $X_s+iY_s=g_s(z)-\gamma B_s$, $0\le s<T$.
The imaginary part decreases to zero. If $s(v)$ is the time
when $Y_s=vy$, then
\begin{align}
 x/\gamma&=\int_0^1 B_{s(v)}\dd v,\label{height}\\
 s(v)&=\tfrac14y^2(1-v^2)+
              \tfrac12\int_v^1 X_{s(w)}^2\,\frac{\dd w}{w}.
 \label{lag}
\end{align}
Indeed $(g_s(z))_{\rm real}$ obeys a linear ordinary differential
equation with coefficient $-\partial_s\log Y_s$ and forcing
$\gamma B_s\,\partial_s\log Y_s$. Multiply by $Y_s$ and
integrate to the tip. The terminal product vanishes. Starting
instead at $s$ gives $|X_s|\le2\gamma\sup_{r\le T}|B_r|$.
The height equation now gives \eqref{lag}. This argument uses
ordinary integration with continuous data even at random tips.

On a fixed compact interior region all visits occur before a
fixed deterministic time except for mass $\negl$. Indeed use
the full capacity-parametrized path LDP of \cite[Theorem 1.2]{ap}.
The vertical ray beyond a large fixed time has positive spherical
distance from the compact region. The closed failure set is
separated from the unique zero-energy trace. Equivalently use
the corresponding chordal return estimate there.
On this time interval the Brownian maximum and any fixed
H\"older norm of exponent less than $1/2$ have all moments.
Use \eqref{lag} for $v\ge\gamma$, bounding the omitted interval
by $\gamma\sup |B|$. Thus uniformly at all such visits,
\begin{equation}\label{heightvar}
 \frac{x}{\gamma}=
   \int_0^{y^2/4}\sqrt{1-4t/y^2}\dd B_t
                    +O_{\rm hp}(\gamma^{c})
\end{equation}
for some $c>0$. The integral denotes the continuous function
of $y$ defined by $\int_0^1 B_{y^2(1-v^2)/4}\dd v$, by
integration by parts. We do not integrate an anticipative
integrand against the driving motion.

\subsection{The View from the Mark}
Take the normalized two arms with mark zero and outgoing
direction one as in Section~\ref{sum}. Place the mark at
$L(q)$, where $R\le q\le2R$ and $R$ is large enough that all
contacts are to its left in the $u$ coordinate. The actual loop
in this reference position is $w\mapsto L(q)+\ee w$. Use
$(u,y)$ for tangent and normal coordinates relative to $L$.
In particular a point of the reference loop with parameter $w$
has $u=q+\Re w$ and $y=\Im w$. Define
\begin{align}
 Y_q(u)&=2\int_0^{(q-u)/4}\sqrt{q-u-4t}\dd B_t,\quad u<q ,
 \nonumber\\
 H_q(u)&=Y_q(u)-\chi_\gamma(\log r)\,r a_\gamma(\log r),
                      \qquad r=q-u>0 .\label{measured}
\end{align}
Extend both by zero to $u\ge q$. Choose the cutoff in
\eqref{M} with $M$ as large as needed below. On a failure of
the estimates for the conditioning slit alone we set the
second term equal to zero. It depends only on that slit and
is independent of $B$. In fact the tight constants in
\eqref{armangle}--\eqref{axis} can be taken to have all fixed
moments bounded on their good events with failures $\negl$.
Use the proof of Lemma~\ref{compareline}, retaining the variable
$1+K_\gamma$ in the deterministic bounds before cutting it at
a small negative power of $\gamma$. The angular conclusion for
the opposite arm uses the visit near $i$ in that proof.

For $u$ in any compact interval strictly below $q$, the normal
coordinate of every visit of the incoming arm in the local tube
is
\begin{equation}\label{tracevar}
                 y=\gamma H_q(u)+O_{\rm hp}(\gamma^{1+c}).
\end{equation}
Indeed a preimage $x+iv$ lies in an interior compact by
Lemma~\ref{chart}. The map tends in $C^2$ there to the square
map with error $O_{\rm hp}(\gamma^{1-\epsilon})$ for any
$\epsilon>0$. Along the axis its normal coordinate is
$-r a_\gamma(\log r)\gamma$ to the required order by
\eqref{axis}. The horizontal derivative of the normal coordinate
at $iv$ is $2v$ up to the same map error. Apply \eqref{heightvar}
and use $v^2=r+O_{\rm hp}(\gamma^{1-\epsilon})$ to obtain
\eqref{tracevar}. The substitution in the Brownian function
is justified by the H\"older estimate above. Uniformly on
compact intervals, $H_q$ has bounded moments of all fixed
orders in every H\"older norm of exponent below one away
from $q$. For the Gaussian part use the same squared increment
bound as for \eqref{bridge}, now with a finite upper cutoff.
These statements are uniform for fixed compact mark ranges
with a positive margin from the contacts.

\begin{lemma}[The Matching Length Variation]\label{lengthvar}
Suppose a smooth planar weight $W_0(u,y)$ has derivatives up
to order four bounded by $D(1+|(u,y)|)^{-1-b-j}$ at order $j$,
with $D\ge1$. In the reference position, with $N$ the flat
loop measure and incoming and outgoing portions cut off as
in Section~\ref{sum}, we have
\begin{align}
 \int W_0\dd N^\circ-\int_\R W_0(u,0)\dd u
  &=\gamma\left\{\int_\R \partial_y W_0(u,0)H_q(u)\dd u
                        +E_{\gamma,q}(W_0)\right\}
                   +D\,O_{\rm hp}(\gamma^{1+c}),\label{matched}\\
 E_{\gamma,q}(W_0)&=\gamma^{-1}
   \left(\int W_0\dd N_+^\circ-\int_q^\infty W_0(u,0)\dd u\right).
 \nonumber
\end{align}
The positive constant $c$ is independent of $D$ and the
deterministic test. The outgoing error is measurable in the
conditioning slit. For fixed smooth weights its moments of each
fixed order are bounded after changing it on a slit event of
probability $\negl$. For $W_0$ equal to $\rho$ in the physical
coordinates outside fixed balls about the finite poles, smoothly
cut off inside, it tends to zero in probability in the successive
limits $\gamma\downarrow0$, $R\to\infty$, uniformly on $[R,2R]$.
\end{lemma}
\begin{proof}
Use the proof of Lemma~\ref{minus}, dividing all test bounds by
$D$. We record the quantitative details to avoid asserting a rate
from convergence in probability. On its good event the slit map
in logarithmic coordinates differs from the square map in
scaled $C^3$ norm on each retained annulus by
$O_{\rm hp}(\gamma^{1/2})$, by \eqref{logq}. The error is
relative to the scale of the map there. The $C^2$ bounds for
the pulled-back test on annulus $j$ are therefore bounded by
$C_R D e^{dj}(1+e^{2j})^{-1-b}$. The difference from the limiting
test on annuli where both radial cutoffs are identically one
has the same bound times $O_{\rm hp}(\gamma^{1/2})$, using
$|j|=O(\log(1/\gamma))$ to replace the derivative exponent.
The angular cutoff is retained in both tests. The excluded
annuli have $|2j|\ge M\log(1/\gamma)-C$ and their weighted
norms, including the factor of \eqref{annuli}, sum to
$O_R(D\gamma^{c'})$ for some $c'>0$. The estimates are made
on events determined by the slit before sampling the chord.

Condition on this slit. Scale Lemma~\ref{morechord} on each
annulus, using Brownian scaling also in the linear term
\eqref{R}. The linear term scales with power one in the spatial
radius, whereas the exact mass scales with power $d$. The cost
of replacing $e^{dj}$ by $e^j$ in the scaled centered term is
bounded by $\kap |j|(e^{dj}+e^j)/8$ times its unit-scale norm.
Summation and the Gaussian moment bound for the difference
of the linear terms give a positive power error in every fixed
$L^p$ norm after division by $D\gamma$, apart from the mean.
Arbitrarily high fixed moments give the high-probability error
with a smaller exponent. The mean correction from \eqref{annuli}
costs $O_R(D\kap)$ before division. The axis Taylor remainders
in the proof of Lemma~\ref{minus} are bounded by
$C_R D\kap$ times a polynomial in the angular constants, and
the tails cut from the zeroth-order term are $O_R(D\gamma^2)$
by \eqref{M}. Stochastic Fubini in the linear term is justified
by $\|Y_q(q-r)\|_2\le Cr$ and the derivative decay.
This identifies precisely the first term of \eqref{matched}.

For a radial test the linear and angular terms vanish. Resample
the outgoing arm with the same estimates for the radial function
$r\mapsto W_0(q+r,0)$. The angular change on the outgoing arm
is bounded by the estimate of Lemma~\ref{plus} with its tight
constant now bounded in all fixed moments on good events.
The radial dominating integral there is bounded outside a
superpolynomially small event by the radial calculation just
proved, increasing $M$ if necessary. The radial estimates
involve only the outgoing arm after resampling. Their failure
events can therefore be chosen measurable in that arm alone,
as can its own angular failure. This proves the moment assertion.
The last limit is \eqref{remoteplus}.
\end{proof}

\section{Resolving Each Contact at Its Own Scale}\label{heights}
We work on the unconditioned marked law with $q$ in a fixed
large range. Use the two parameters $(\theta,s)$ to place the
mark at $L_{\theta,s}(q)$ and to align the outgoing direction
with the tangent $-i n_\theta$. Thus the action on the reference
loop is one rigid motion. Denote the pair of parameter increments
by $v=(s-s_0,\theta-\theta_0)$. If $P=L(u_i)$, the first-order
normal displacement of the reference line at $P$ is
$v_1+u_i v_2$. Write $f(v)$ for the classical weight integrated
against the actual moved $Q$ as in \eqref{motion}, without the
sphere noise.

Fix $\beta$ in \eqref{frost} strictly between $\max a_i$ and one.
Choose $K$ so large that
\[
 K>2+\max_i p_i^*,\qquad K(\beta-\max a_i)>4,\qquad
 \lambda=\gamma^K .
\]
If there are no incident poles use the maximum over all finite
poles in choosing $K$. In a fixed compact disk let $D_\eta$
denote the left component of a moved loop. For each incident
point $P=L(u_i)$ define $\tau_i$ near zero by
\begin{equation}\label{soft}
 \int_{D_\eta}\lambda^{-2}
 \zeta\big((w-P-\tau_i\nn)/\lambda\big)\dd^2w=1/2 ,
\end{equation}
where $\zeta$ is a radial smooth probability density supported
on the unit disk and positive in its interior. This convention
measures signed height above $P$ along the fixed normal of $L$.
It avoids selecting an intersection when the curve backtracks.

\begin{lemma}[Local Comparison down to $\lambda$]\label{allscales}
For each fixed sufficiently small $\epsilon>0$, outside mass
$\negl$, uniformly for the motions $v$ in a sufficiently small
fixed neighborhood, the following assertions hold.
\begin{enumerate}[label=(\roman*)]
\item The local height \eqref{soft} exists uniquely in a fixed
interval about zero. The side test at $P$ is the sign test
$\varepsilon_P\tau_i>0$ unless $|\tau_i|\le C\lambda$.
We have
\[
 \tau_i=v_1+u_i v_2+O(|v|^2+\gamma^{1-\epsilon}).
\]
For $|v|\le\gamma^{1/3}$ one also has, with some $c>0$,
\begin{equation}\label{firstheight}
 \tau_i=\frac{s-n_\theta\cdot P}{n_\theta\cdot\nn}
                +\gamma H_q(u_i)+O_{\rm hp}(\gamma^{1+c}).
\end{equation}
\item For $\lambda\le r\le r_*$, with $r_*$ fixed and small,
integrate a smooth cutoff supported on $r/2\le|w-P|\le2r$
times $\rho$ against the flat moved measure. The result differs
from integration on the horizontal line through $P+\tau_i\nn$
by at most
\begin{equation}\label{annerr}
 C r^{1-a_i}(|v|+\gamma^{1-\epsilon})
\end{equation}
for cutoffs with uniformly bounded rescaled derivatives through
order six. Here $P$ is an incident pole. On $|w-P|\le C\lambda$
the weighted masses are $O(\lambda^{\beta-a_i})$.
\item Under a smooth local deformation with velocity field $V$
the derivative of $\tau_i$ equals the normal component of $V$
at $P+\tau_i\nn$ up to
$O((|v|+\gamma^{1-\epsilon})\|V\|_\infty+
\lambda\|DV\|_\infty)$. It suffices that the deformations act
on fixed neighborhoods of the contacts.
\end{enumerate}
\end{lemma}
\begin{proof}
We give the details of uniformity at the small scales. Every
event of mass $\negl$ under the loop measure on a fixed compact
hitting restriction still has mass $\negl$ when weighted by
$N$ of a fixed compact set, by \eqref{flatball} and Cauchy--Schwarz.
Consequently one can use estimates of this type under the
normalized two-arm law. Integrate the location of the mark over
the unit disk in \eqref{palm} and enlarge all deterministic
compact sets to allow these translations and all rotations.
For a property expressed relative to the mark and the outgoing
direction the failure probability on the right then has a
constant integrand by covariance. The same argument applies
to the spherical ball bound by bounded distortion of bounded
translations. This explains each such transfer below.

Cover a sufficiently large compact set by planar grids of mesh
$r$ at dyadic scales between a fixed macroscopic scale and
$\lambda/100$. For each grid disk hit by the trace apply
Lemma~\ref{compareline} after translating and dividing by the
scale, using enlarged disks with fixed margins. The exceptional
mass remains $\negl$ by scaling and a polynomial union bound.
On each enlarged disk one therefore has a line comparison with
tube width at most $\gamma^{1-\epsilon/4}r$, correct sides
outside, and the analogous error for normalized mass tests in
units $r^d$. Here we may decrease the input exponent of
Lemma~\ref{compareline}. To cover all cutoffs as above, on a
fixed rescaled square test the Fourier modes of frequencies
$|j|\le\gamma^{-2}$ times a smooth cutoff, normalized by
$C(1+|j|)$. For functions of bounded rescaled $C^6$ norm
supported in a smaller square the coefficients after periodic
extension are $O((1+|j|)^{-6})$ by integration by parts.
The tail costs $O(\gamma^8)$ by the bounded mass on the square.
Include a smooth majorant of the square among the tests.
Finite covers deal with the boundaries of squares. All needed
derivatives of rescaled pole weights are bounded by elliptic
iteration in Section~\ref{regular}. In physical units replacing
$r^d$ by $r$ costs a relative $O_K(\kap|\log\gamma|)$.

The lines are coherent. At a point of the trace, the approximating
lines at two neighboring scales pass within their error widths
of that point and of a second trace point a fixed fraction of
the smaller radius away. Such a point exists by continuity and
the presence of the root. The enlarged disks give the needed
margin. Their angle difference is $O(\gamma^{1-\epsilon/4})$,
with orientations fixed by the common side test. At the largest
scale the line is within $O_{\rm hp}(\gamma^{1-\epsilon/4})$
of the marked reference line on these patches by the angular
estimates and two separated trace points. Summing over
$O_K(1+|\log\gamma|)$ levels bounds all slope errors relative
to the moved line by $C\gamma^{1-\epsilon}$. Thus nearby trace
points at distance $r\ge\lambda/10$ differ in height relative
to the moved line by at most $C\gamma^{1-\epsilon}r$. For
smaller distances the bound holds with $r$ replaced by $\lambda$.
The assertions can be taken simultaneously for all motions by
transporting the enlarged comparisons.

Along the vertical through $P$ the proper side change on a
macroscopic interval ensures an intersection. All such local
intersections have height differences at most
$C\gamma^{1-\epsilon}\lambda$ by the preceding slope bounds.
Within a disk of radius $4\lambda$ there the scaled left
component differs from the tilted half-plane by a set of area
$O(\gamma^{1-\epsilon})$ in rescaled variables. This gives
the same error for the convolution and its first derivatives
in those variables. Any half-mass center must be within
$\lambda$ of the trace, hence in this comparison region by
the slope bound. The vertical derivative of the half-plane
convolution is strictly positive near half mass. This proves
existence, uniqueness and the side assertion. For a smooth
change of coordinates pull \eqref{soft} back to the original
domain. Its derivative at a fixed center is the integral of
$\operatorname{div}(\zeta_\lambda V)$ over that domain. Replacing
$V$ by its value at the center costs $O(\|DV\|_\infty)$.
The constant field gives minus its dot product with the
center gradient. Implicit differentiation gives (iii), since
the vertical derivative has size at least $c/\lambda$.

The macroscopic tube gives the first estimate in (i). For
\eqref{firstheight} use a trace point on the vertical.
Its original abscissa is $u_i+O(|v|+\gamma^{1-\epsilon})$.
Use \eqref{tracevar}, the local H\"older bound of $H_q$, and
project the old normal onto the vertical along the tilted line,
giving the factor $1/(n_\theta\cdot\nn)$, which tends to one
at a power rate. Finally when the annular test in (ii) meets
either support, the local comparison can be centered about
a point of the trace on the vertical within $Cr$ of $P$.
For a trace point on the annulus this follows by the two-point
slope bound, first on the larger of the relevant scales.
The comparison line there differs in position by at most
$Cr(|v|+\gamma^{1-\epsilon})$ from the stated horizontal line
on that patch. The rescaled test bound gives \eqref{annerr}.
If neither support is met both integrals vanish. At smaller
scales sum \eqref{frost} on shells.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Localization and the Centered Length}
Put $\mathcal R(v)=f(v)-l$. At an upper endpoint use
$d_i=\tau_i$ for the incident poles and also $d_2=\tau_2$
for the extra anchor when $m=1$. At a lower endpoint of type
\eqref{edgeform} write $d_1=\varepsilon_P\tau_1$.
Only motions satisfying separation are relevant.

\begin{lemma}[Size and First Variation of the Level]\label{expand}
Outside sets of mass $\negl$, in a sufficiently small fixed
neighborhood of an upper endpoint,
\begin{equation}\label{force}
 l-f(v)\ge c\left(\sum_{i=1}^m |d_i|^{\beta_i}
                 +\one_{\{m=1\}}|d_2|\right)-C\gamma^{1-\epsilon}.
\end{equation}
At a lower endpoint of type \eqref{edgeform} we have
$f(v)-l\ge c(|d_1|+v_2^2)-C\gamma^{1-\epsilon}$.
Take $0<\epsilon$ sufficiently small. In the ranges
\[
 \begin{array}{ll}
 |d_i|\le \gamma^{(1-2\epsilon)p_i^*}\quad (1\le i\le n)
                                      &\text{at an upper end},\\
 |d_1|+v_2^2\le\gamma^{1-2\epsilon} &\text{at a lower edge}
 \end{array}
\]
write $d_i=\gamma^{p_i^*}y_i$ at the upper end, and
$d_1=\gamma y,\ v_2=\sqrt\gamma\,t$ at the lower edge.
There is a random variable $T_{\gamma,q}$ specified below such that
\begin{align}
 \mathcal R(v)/\gamma
   &=-\sum_{i=1}^m B_i |y_i|^{\beta_i}
        +\one_{\{m=1\}}g y_2+T_{\gamma,q}
                 +o(1)\left(1+\sum_{i=1}^m |y_i|^{\beta_i}\right),
                                                       \label{upo}\\
 \mathcal R(v)/\gamma
   &=g_L y+\tfrac12 h_L t^2+T_{\gamma,q}+o(1),\label{loo}
\end{align}
respectively, uniformly on these ranges. In \eqref{upo} set $g=0$
for $m\ge2$. The small deterministic error bounds hold outside
mass $\negl$.
\end{lemma}

\begin{proof}
For $m\ge2$ choose disjoint fixed smooth functions $\psi_i$
equal to one near $u_i$ and supported away from the other
points, $3\le i\le m$. For any $H$ set
\[
 \Pi_* H=\Pi H-\sum_{i=3}^m\psi_i\,(\Pi H)(u_i).
\]
Use the same notation with empty sum for $m=1$ or the lower
edge. Define
\begin{equation}\label{actualT}
 T_{\gamma,q}=\int_\R k(u)(\Pi_* H_q)(u)\dd u+E_{\gamma,q}.
\end{equation}
The outgoing term is that of Lemma~\ref{lengthvar} with any
fixed smooth extension of the weight outside small balls
about the finite poles. We may make the exceptional modification
described there. It agrees for all the cutoff choices below
on the outgoing arm outside mass $\negl$, by the angular
bounds and the distance from the mark. On fixed mark ranges
\eqref{actualT} has all fixed moments bounded. Near the contacts
use the H\"older bounds on $H_q$ and the subtractions. At infinity
use $\|Y_q(q-r)\|_p\le C_p r$ and \eqref{axis}.
Its dependence on the incoming Brownian motion is linear plus
a slit-measurable term.

\lead{Fixed cutoffs.}
For a smooth weight away from the finite poles, the integral
against the moved measure differs from that on the corresponding
straight line by $O_{\rm hp}(\gamma^{1-\epsilon})$, also for
smooth compact families of motions. This follows from
Lemma~\ref{lengthvar} and the outgoing estimate. One may use a
polynomial mesh for the two parameters, with interpolation by
the first derivative bound integrated against $N^\circ$.
Here and below the following truncation details apply.
At the mark remove radii below $e\gamma^M$ and at infinity
above $e^{-1}\gamma^{-M}$, with the cutoff of Section~\ref{sum}.
For the original weight this costs
$O_R(\gamma^{M\beta}+\gamma^{M(\beta-a_\infty)})$ by
\eqref{frost}, uniformly in the small motions. These parts
are away from all finite poles. The extra round factor in the
flat integral is $g^{(d-1)/2}=1+O_R(\kap(1+|\log\gamma|))$
on the retained band. The original weight integral there is
bounded by the power bound. Smooth differentiated weights with
the same decay are also integrable uniformly with their norm
factor. The classical tails are $O_R(\gamma^M+\gamma^{Mb})$.
Increase $M$ once for all. These estimates justify using
\eqref{matched} in the flat coordinates.

At each pole use a smooth radial cutoff of fixed radius
$\delta_0$ and sum \eqref{annerr} inward. Relative to the
horizontal line at height $d_i$ the total error is
\[
 C\delta_0^{\beta_i}(|v|+\gamma^{1-\epsilon})+
                              O(\lambda^{\beta-a_i}) .
\]
The localized line contribution changes by \eqref{cuspval}.
The remaining smooth part has change $O_{\delta_0}(|v|+
\gamma^{1-\epsilon})$. When $m\ge2$, (i) of
Lemma~\ref{allscales} and invertibility at the two primary
points give $|v|\le C(|d_1|+|d_2|+\gamma^{1-\epsilon})$.
Shrink the neighborhood to absorb the linear costs into the
cusps. For one pole, the same bound holds using the extra anchor.
The smooth part now has linear term in $d_2$ with coefficient
\[
 g_{\delta_0}=\int k_{\delta_0}\lambda_2
            =g+O(\delta_0^{\beta_1}),
\]
where $k_{\delta_0}$ is the normal derivative after radial removal.
The derivative along the line of the moving parametrization
integrates to zero for its tangential translation. The other
linear term costs $O_{\delta_0}(|d_1|+\gamma^{1-\epsilon})$,
and the remainder is $O_{\delta_0}(|v|^2+\gamma^{1-\epsilon})$.
For one anchor take $\delta_0$ small and absorb the error
into the strict inward loss $-g d_2$, allowing a wrong sign
only within $C\lambda$. For two uncharged anchors on this
line, the height at the other anchor is
$\lambda_1(u_P)d_1+\lambda_2(u_P)d_2+
O(|v|^2+\gamma^{1-\epsilon})$.
Since $\lambda_2(u_P)>0$ and the required signs are opposite,
$|d_2|\le C(|d_1|+\gamma^{1-\epsilon})$ after absorption.
The cusp again dominates. This proves \eqref{force}.
At the lower edge use \eqref{edgeform} and
$|d_1-\varepsilon_P(s-n_\theta\cdot P)|\le
C(\gamma^{1-\epsilon}+|d_1|v_2^2)$ to obtain the lower estimate.

\lead{Shrinking cutoffs.}
We give the ordering of small exponents. Let $c>0$ be smaller
than the rates in \eqref{matched} and \eqref{firstheight},
and take $c<1/4$. Fix a H\"older exponent
$\alpha_0\in(\max a_i,1)$. At the upper end put
$\delta_0=\gamma^\nu$. Use a fixed power $D=C_R\delta_0^{-J}$
bounding all required smooth test norms after removing radius
$\delta_0$ at the incident poles. One can take $J=12$, by
the rescaled derivative estimates, including derivatives of
the cutoff. Nonincident poles are removed in fixed neighborhoods
avoided by the moved traces. Choose $\nu$ so small that
\[
 J\nu<\tfrac1{10}\min\{c,\,1,\,\min_{i\le m}(p_i^*-1)\}.
\]
Then choose $\epsilon$ so small that
\[
 20(1+\max p_i^*)\epsilon
     <\min\{c,\,\nu\min_i(\alpha_0-a_i),\,\nu\min_i\beta_i\}.
\]
All random constants with every fixed moment bounded can be
cut at $\gamma^{-\epsilon}$ outside mass $\negl$. We can
further decrease $\epsilon$ throughout. On the indicated upper
range $|v|=O(\gamma^{1-2\epsilon})$.
For the smooth part, Taylor expand in $v$ to first order,
using \eqref{matched} at zero and the fixed-cutoff argument
applied to the first derivatives with norm factor $D$.
This gives its change relative to the reference line, divided
by $\gamma$, as
\[
 \int k_{\delta_0}(u)
   \left[H_q(u)+(v_1+u v_2)/\gamma\right]\dd u+E_{\gamma,q}+o(1).
\]
Indeed the error is at most a constant times
$D(\gamma^c+|v|\gamma^{-\epsilon}+|v|^2/\gamma)$ plus
the negligible metric and tail errors. The affine term follows
by differentiating the line integral with unit speed.

By \eqref{firstheight} the bracket at every incident pole is
$O(\gamma^{(1-2\epsilon)p_i^*-1}+\gamma^c+|v|^2/\gamma)$.
For the extra anchor when $m=1$ it is $y_2$ up to the last two
errors. Hence replace the bracket by $\Pi_*H_q$ plus
$\lambda_2 y_2$ for $m=1$, by affine interpolation at the
first two points and subtraction of the other evaluations.
All resulting coefficient errors times $D$ tend to zero.
Removing the cutoff from the resulting integral costs at most
$C_R(\gamma^{-\epsilon}+|y_2|\one_{\{m=1\}})
\sum_i\delta_0^{\alpha_0-a_i}=o(1)$, by vanishing at each pole.
The radial cutoff has zero normal derivative on the reference
line. For the core the error in \eqref{annerr} summed and
divided by $\gamma$ tends to zero. Its horizontal line difference
is $-B_i|d_i|^{\beta_i}+o(|d_i|^{\beta_i})+
O(|d_i|\delta_0^{-a_i})$ by applying \eqref{cuspval} at fixed
radius and subtracting the intervening annulus by the derivative
bound. The last error is $o(\gamma)$ uniformly by the exponent
choices. This proves \eqref{upo}.

At the lower edge there is no shrinking cutoff. Keep the full
classical change in $F$ and apply \eqref{matched} to the
fluctuation at zero. The fluctuation changes by
$O_{\rm hp}(|v|\gamma^{1-\epsilon})$ by the same uniform
estimate on its derivatives. The smooth Taylor remainder in
\eqref{edgeform} is $O(d^2+|d t|+|t|^3)$ in its original
variables. Substitute \eqref{firstheight}. The field term
becomes $\int k H_q-g_L\varepsilon_P H_q(u_1)$ since the
smoothed height is used. As $\int k=g_L\varepsilon_P$ and
$\int(u-u_1)k=0$, this equals $\int k\Pi H_q$.
The errors divided by $\gamma$ vanish for small enough
$\epsilon$. This proves \eqref{loo}.
\end{proof}

\section{A Change of Variables for Several Incidences}\label{many}
Two line coordinates suffice for two contacts. When $m>2$ a
weak limit for a fluctuation vector alone cannot evaluate its
density in shrinking windows. We exhibit $m-2$ independent
Gaussian coordinates with a uniformly invertible derivative
on the required patch. We keep the original field law and
do not apply a likelihood to a curve pinned at prescribed points.

\begin{lemma}[The Additional Coordinates]\label{modes}
For fixed $q$, write the incoming Brownian motion as
\[
 B=B^\perp+\sum_{j=3}^m z_j h_j,\qquad
 z_j=\int_0^\infty \dot h_j\dd B .
\]
One can choose smooth compactly supported functions $h_j$
with orthonormal derivatives so that the $z_j$ are independent
standard normals independent of $B^\perp$ and the first slit,
and the following holds. Put
\begin{equation}\label{modeA}
 A_{ij}=2\int_0^\infty\sqrt{(q-u_i-4t)_+}\,\dot h_j(t)\dd t
                    \quad(3\le i,j\le m).
\end{equation}
The matrix $A$ is nonsingular and the analogous first two
rows vanish. Outside a set of mass $\negl$ in the residual law
of the slit and $B^\perp$, the map
\begin{equation}\label{fullmap}
 \mathcal P_\gamma\colon (a,b,z)\longmapsto(\tau_i/\gamma)_{1\le i\le m},
                 \qquad v=\gamma(a,b),
\end{equation}
has a $C^1$ replacement on the box
$|(a,b,z)|_\infty\le\gamma^{-4\epsilon}$. It agrees with the actual heights off a set of joint mass $\negl$.
There, uniformly,
\begin{align}
 \frac{\tau_i}{\gamma}
   &=a+b u_i+H_q^\perp(u_i)+\sum_{j=3}^m \widetilde A_{ij}z_j+o(1),
                                                       \label{maplimit}\\
 D\mathcal P_\gamma&=(\mathbf1,\,(u_i)_i,\,\widetilde A)+o(1)
                                                       \label{mapder}
\end{align}
where $\widetilde A$ includes the zero rows, and $H_q^\perp$
uses $B^\perp$ in \eqref{measured}. In \eqref{mapder} $D$
refers to the derivative of the map. In particular the absolute
determinant tends to $|u_2-u_1|\,|\det A|$. The box is mapped
injectively and its image contains the target offsets in
Lemma~\ref{expand}. These statements use sufficiently small
$\epsilon$ and are uniform on a fixed compact mark range with
finitely many choices of controls.
\end{lemma}
\begin{proof}
Take a closed interval with nonempty interior strictly between
$(q-u_2)/4$ and $(q-u_3)/4$. Choose the $h_j$ supported in
its interior. The functions $\sqrt{q-u_i-4t}$, $i\ge3$,
are linearly independent there modulo constants. Indeed continue
a proposed relation towards the first branch point and
differentiate. The singular derivative forces its coefficient
to vanish. Repeat for the remaining terms. The derivatives of
the bump functions test all such relations modulo constants
by integration by parts. Choose a basis of responses and
orthonormalize the derivatives. Gaussian orthogonal
decomposition proves the independence. The determinant and
time margins persist locally in $q$, giving a finite cover
and a measurable choice by taking the first applicable interval.

\lead{The conditional curve family.}
We explain the version used in \eqref{fullmap}. By Fubini,
outside residual mass $\negl$ there is at least one
$|z^0|_\infty\le1$ for which the estimates above and the fixed
compact path concentration hold. Indeed failure for every
such typical coordinate costs at most the joint failure mass
divided by the fixed Gaussian mass of this cube. We may require
the estimates at $v=0$ on enlarged compact neighborhoods and
all dyadic scales, with the smaller input losses used in
Lemma~\ref{allscales}. We may also require the Brownian maximum
on fixed time intervals and the slit constants to be at most
$\gamma^{-\epsilon}$. The process $B^\perp$ has continuous
paths. Conditional on the residual data, almost every $z$ in
the larger box generates a simple chord and satisfies the
Loewner concatenation rule, since its Gaussian density is positive
everywhere. Fix a good $z^0$ in this full-measure set. Its
selection is only for the proof. For a measurable choice one can add an independent
sequence of standard Gaussian vectors and take the first one
in the unit cube satisfying these reference conditions. Given
any good residual data this succeeds almost surely. All estimates
below hold for every successful choice. The auxiliary sequence
is independent of the Gaussian coordinates being integrated.

For the first two contacts all visits to small neighborhoods
are before the chosen interval, and for the remaining contacts
they are after it, with a fixed margin, whenever the reference
path is close to the vertical ray in capacity parametrization.
Here the contact preimages converge to $i\sqrt{q-u_i}$ by
Lemma~\ref{chart}. We construct \emph{local} arcs for every parameter in the box.
The first two arcs are unchanged before the rigid motion.
For the later arcs take $T$ at the right end of the chosen
interval and use centered Loewner maps $Z_T^z$ in the
half-plane. The arcs are transported from the reference
ones by the analytic map
\[
 \psi\circ(Z_T^z)^{-1}\circ Z_T^{z^0}\circ\psi^{-1}
\]
in the rotated mark chart. Indeed after $T$ all drivers have
identical increments. The prescribed neighborhoods lie a fixed
distance above height $2\sqrt T$ in the half-plane, since
$4T<q-u_3$. All maps and inverses in this formula therefore
act on interior compact sets with slack, by the forward and
reverse equations and Lemma~\ref{chart}. On slightly smaller
patches they are diffeomorphisms close to the identity.
Apply \eqref{soft} to the transported local left sides.
For the earlier arcs use the original local sides. This defines
the replacement without making any assertion that an exceptional
choice of driver has no other visits. For the actual law remove
paths outside a fixed small capacity-parametrized neighborhood
of the vertical ray by \cite[Theorem 1.2]{ap}, at joint cost
$\negl$. On the remainder all visits belong to the indicated
arcs and the oriented sides coincide. The fixed time margins
survive the small rigid motions. This use of joint exceptional
mass is legitimate even in the subsequent shrinking integrals,
which lose only fixed powers of $\gamma$.

\lead{Differentiating the transport.}
The forward equation on the later patches is uniformly away
from its singularity for $0\le s\le T$. The ordinary parameter
derivatives exist by the integral equation for $g_s$ with
continuous driver. The transport is $O_R(\gamma|z-z^0|)$ away
from the identity in $C^2$ on smaller patches. Its coordinate
velocities divided by $\gamma$ converge in $C^1$ to the
linearized vertical-slit velocities. These assertions follow
by Gronwall and Cauchy estimates, with errors
$O_R(\gamma^{1-4\epsilon})$ in the normalized velocities after
allowing the slit error in \eqref{logq}. To see the sign and
size, hold the terminal centered point fixed, take initial
point $i\sqrt{r_i}$, $r_i=q-u_i$, and vary the driver by
$\gamma h_j$. The first variation $b_s$ of the centered
trajectory divided by $\gamma$ solves
\[
 b_s'=\frac{2b_s}{r_i-4s}-\dot h_j(s),\qquad b_T=0 .
\]
Thus $b_0=\int_0^T\sqrt{1-4t/r_i}\,\dot h_j(t)\dd t$ is real.
Under the square map this produces normal velocity
$2\sqrt{r_i}\,b_0=A_{ij}$.

For clarity about the small smoothing radius, the normal
derivative in \eqref{soft} does not require the displacement
of a whole transported patch to be smaller than $\lambda$.
The multiscale bounds in the proof of Lemma~\ref{allscales}
hold at \emph{every} point of the original patch. A map
whose derivative differs from the identity by
$O_R(\gamma^{1-4\epsilon})$ preserves the two-point slope
bound with this extra error and the local half-plane comparison
at scale $\lambda$, by Taylor expansion on each small disk.
Use the enlarged scale range and patch margins. The transported
patch still crosses the vertical, since points on its opposite
sides at fixed distance retain their signs. Part (iii) therefore
applies uniformly to this family. For the line coordinates the
normal velocities at the limiting contact are $1,u_i$. For
the later arcs the velocity computation above gives the
remaining columns, and the first two rows in these columns
are zero. The errors in \eqref{mapder} are bounded by
$C_R(\gamma^{1-4\epsilon}+\lambda)$, using the macroscopic
position and slope bounds. Integrate from $(0,0,z^0)$, where
\eqref{firstheight} applies, and use the exact linearity of
$Y_q$ in $B$. This proves \eqref{maplimit} with a positive
power error, since the box radius is only $\gamma^{-4\epsilon}$.

Finally the derivative is uniformly close to a fixed invertible
matrix on a convex box. Integrating along straight segments
gives injectivity and a uniform lower Lipschitz bound. The
image contains a ball about the image of the center of radius
$c_R\gamma^{-4\epsilon}$, by the inverse function theorem
and the boundary distance. The center is $O_R(\gamma^{-\epsilon})$
by the reference estimates. The required output coordinates
are bounded by $\gamma^{-2\epsilon}$, proving coverage.
\end{proof}

For $m=2$ and for $m=1$ with the extra anchor, the same statement
uses just $(a,b)$ and the first two rows. The absolute determinant
is $|u_2-u_1|+o(1)$. For the lower edge hold
$v_2=\sqrt\gamma\,t$ fixed, using
$\varepsilon_P(s-n_\theta\cdot P)$ as the remaining variable.
The derivative of $d_1$ with respect to this variable is
$1+o(1)$ by Lemma~\ref{allscales}(iii). Its image covers the
desired range by the same argument centered on the pencil.
In both cases there is no extra Gaussian coordinate.

\section{Relative Asymptotics at the Endpoints}\label{endproof}
We prove the endpoint theorem stated in the introduction.
The two limits involved are first $\gamma\downarrow0$ and then
$R\to\infty$. All auxiliary marked experiments at finite $R$
are integrated against ordinary area of the mark.

\subsection{The Sphere Kernel and the Mark}
For $r=l+\gamma x$ write
\[
 D_\gamma(b;r)=p_\gamma(r)\E[b(\eta)\mid\ell_\gamma=r],
 \qquad
 J_\gamma(\eta;x)=
    \frac1r\E_{\rm c}q_\gamma\left(
                   \frac{\log r-\log R^\circ_\gamma(\eta)}{\gamma}
                                    \right).
\]
The density integrand against the normalized separator law
is $J_\gamma/\gamma$. Along good loops converging to $L$ with
$Q_\eta\to s_L^g$ and \eqref{frost},
\begin{equation}\label{endpointkernel}
 J_\gamma(\eta;x)=\phi_{s_*}\big(x-(f_\eta-l)/\gamma\big)+o(1)
\end{equation}
uniformly for bounded $x,(f_\eta-l)/\gamma$. Indeed use
Lemma~\ref{noise}, the total variation limit of the tilt in
Corollary~\ref{scalar} and the independent density
\eqref{gauss}. The conversion of the log gap divides it by $l$,
and $1/r\to1/l$ converts the Gaussian density to ordinary
units. None of the covariance arguments requires avoiding
an incident pole since $\beta>\max a_i$. For any fixed $N$
and lengths in a compact positive interval,
\begin{equation}\label{endtail}
 J_\gamma(\eta;x)\le C_N(1+|f_\eta-l|/\gamma)^{-N}
                         +O_N(\gamma^N)
\end{equation}
on the same ball bound, by the argument for \eqref{env2}.

Fix an extremizing oriented line $L$. Choose a nonnegative
continuous cutoff equal to one near $L$ and supported away from
the other extremizers. We may shrink this support as needed. The contribution where the limiting weak separator stays a
fixed distance from every extremizer is $\negl$, by
Lemma~\ref{good}, compactness and \eqref{endtail} with
arbitrarily large $N$. Choose $\chi_R$ a nonnegative smooth
mark test in a narrow rectangle about $L([R,2R])$, with
support in its open longitudinal interval, normalized by
$\int_R^{2R}\chi_R(L(q))\dd q=1$.
Insert the factor $N_\eta(\chi_R)$ in the cutoff integral.
For each fixed $R$ this gives the same leading term, once
the order bound for the marked integral is proved. In detail,
given $\delta>0$ choose the support sufficiently small to have
$|N_\eta(\chi_R)-1|\le\delta$ there outside mass $\negl$
by Lemma~\ref{good} and \eqref{flat}. Weighted exceptions
are still negligible by \eqref{flatball}, with the common
$O(1/\gamma)$ kernel bound. The same is true away from the
smaller support by \eqref{endtail}. Squeeze the nonnegative
integrals between factors $1\pm\delta$ and let $\delta\downarrow0$.
This argument requires a relative estimate even though the
cutoff itself is fixed.

By \eqref{palm} the marked integral before division by the
separating mass uses
\begin{equation}\label{markelement}
       \frac{c_\kap}{2\pi}\chi_R(L_{\theta,s}(q))
           \dd q\,\dd s\,\dd\theta
\end{equation}
times the normalized arm law of Section~\ref{more}. In fact the
mark has plane area measure, the outgoing angle is uniform and
independent after common rotation, and the area Jacobian for
fixed angle is one. The direction is the one in which the
outgoing arm is traversed. The angular bounds and the side
and trace estimates imply that for the small support we only
need the parameter patch of $L$, up to mass $\negl$.
To check orientation here one may use the proof of
Lemma~\ref{armbound} with a fixed tolerance. The stationary
angle tail away from $\pi$ is exponential by the sine density,
the radial LDP errors on fixed horizons are exponential by the
averaged likelihood bound there, and the return tails are
exponential. Taking the initial capacity small depending on
the tolerance gives the ordered assertion with this same
type of error. Thus the actual curve is close in based distance
to the line through the mark in the specified orientation.
The mark lies on a fixed compact set, so the support can be
chosen to put $q\in[R,2R]$. The factor $c_\kap/(2\pi)$
divided by the separating mass tends to $1/(2|A-B|)$.
No content bias is left after this calculation.

\subsection{Taking the Small-Offset Limit}
Fix $R$. The bound \eqref{force} or its lower analogue and
\eqref{endtail} restrict us to the ranges of Lemma~\ref{expand}
at cost $\negl$, since a violation forces
$|f(v)-l|/\gamma\ge c\gamma^{-2\epsilon}$ for small $\gamma$.
All previous joint failures are discarded with cost $\negl$,
including the Gaussian tail $|z|_\infty>\gamma^{-4\epsilon}$
in Lemma~\ref{modes}. This assertion uses the original bounded
parameter volume in \eqref{markelement} and the exact bounded
area kernel before any change of variables.

At the lower edge use coordinates $(y,t)$ of \eqref{loo}.
The volume factor $\gamma^{3/2}(1+o(1))$ and the density
factor $1/\gamma$ give $\gamma^{1/2}$. The side constraint
is $y>0$ except on a strip of width $O(\lambda/\gamma)$
on compact sets, by Lemma~\ref{allscales}. At an upper
endpoint, use \eqref{fullmap} with the interpretation following
Lemma~\ref{modes} for $m\le2$. Write $\varphi_j$ for the
standard $j$-dimensional normal density, with $\varphi_0=1$.
The transformed volume and Gaussian factors including $1/\gamma$
are
\begin{equation}\label{ji}
 \frac{\gamma^{\,2-1+\sum_{i=1}^n(p_i^*-1)}
               \varphi_{n-2}(z)}{|u_2-u_1|\,|\det A|}
                              (1+o(1))\,\dd^n y .
\end{equation}
The first exponent $2$ comes from the two line parameters,
and each scaled output $\tau_i/\gamma$ contributes
$\gamma^{p_i^*-1}$. The empty determinant is one.

The exponents in \eqref{ji} give $e_L$. For $m>2$ put
\[
 Z_{\gamma,q}=\big((\Pi H_q)(u_i)\big)_{3\le i\le m},
       \qquad z_*=-A^{-1}Z_{\gamma,q}^\perp .
\]
For $y$ in a fixed compact set, the solution of
\eqref{maplimit} has $z=z_*+o(1)$, since all pole
targets divided by $\gamma$ tend to zero. In fact this holds
uniformly on the ranges of Lemma~\ref{expand} by the choice
of $\epsilon$. Thus we use $H_q$ and $T_{\gamma,q}$ at $z_*$.
The slit is unchanged. The dependence of the integral in
\eqref{actualT} on $z$ has bounded coefficients for fixed $R$,
since each response has the H\"older bounds of the Gaussian
kernel by Cauchy--Schwarz. For $m\le2$ use the unmodified
variables. At charged anchors use the signs of $y_i$ away
from $|y_i|\le C\lambda/\gamma^{p_i^*}$. For additional
uncharged anchors use the signs of
\begin{equation}\label{unmarkedheight}
   (\Pi H_q)(u_P)+\one_{\{m=1\}}\lambda_2(u_P)y_2
\end{equation}
evaluated at the indicated solution. Indeed apply
\eqref{firstheight} and interpolate between the two primary
heights. At the extra primary anchor when $m=1$ this is just
$y_2$. At another point the error in this scaled height is
$o(1)$.

We spell out the integration rule for the residual law.
Given the first slit, both $Z_{\gamma,q}$ and the rest of
$H_q$ are affine in the Gaussian driver. For any bounded
measurable function $G_1$ of the resulting process and the
slit, interpreted by the explicit substitution at the
conditioned values,
\begin{align}
 &\E_\perp\left[\frac{\varphi_{m-2}(z_*)}{|\det A|}
                            G_1(H_q|_{z_*})\right]\nonumber\\
 &\quad =
 f_{Z_{\gamma,q}\mid{\rm slit}}(0)
 \,\E\left[G_1(H_q)\mid Z_{\gamma,q}=0,{\rm slit}\right]
                                                   \label{regression}
\end{align}
for $m>2$. This follows by solving
$Z_{\gamma,q}=Z_{\gamma,q}^\perp+A z$. Equivalently subtract
the Gaussian linear regression on $Z_{\gamma,q}$ and shift
its mean to the prescribed value. This specifies the version
at zero. The density on the right is bounded for fixed $R$,
and uniformly for large $R$ by the nonsingularity argument
below. At other uncharged anchors the conditional Gaussian
variance is strictly positive, uniformly on compact mark
ranges, since the independent square-root singularities are
still present on $v\le q$. Consequently the errors in the
sign tests in \eqref{unmarkedheight} tend to zero after
integration. This includes a possible random mean from the
first slit. No independence of the anchor inequalities is
assumed.

\lead{Control of the tails.}
For fixed $R$, the value of $T_{\gamma,q}$ at the solution
is bounded in every fixed moment on the good residual set,
uniformly over the expanding domain, using \eqref{actualT}
and the bounded inverse in \eqref{maplimit}. In detail,
$|z|\le C_R(1+|Z_{\gamma,q}^\perp|)$ when $m>2$, and the
residual Gaussian part is an orthogonal projection. All
cutoffs of slit variables may be made on events depending only
on that slit. The same bounds apply to \eqref{unmarkedheight}
after removal of the deterministic $y_2$ term. At a lower edge
the allowed negative $y$ has size at most $C\lambda/\gamma$.
For $m=1$ with two anchors, separation implies
$|y_2|\le C(1+|(\Pi H_q)(u_P)|)$ by \eqref{unmarkedheight}
and $\lambda_2(u_P)>0$. Thus \eqref{endtail} after averaging
is bounded, up to a term $O_N(\gamma^N)$, by
\begin{equation}\label{integrabledom}
 C_{R,N}'(1+S)^{-N},\qquad
 S=\begin{cases}
 |y|+t^2 &\text{at the lower edge},\\
 \sum_{i=1}^m |y_i|^{\beta_i}+\one_{\{m=1\}}|y_2|
                                      &\text{at the upper end}.
 \end{cases}
\end{equation}
Indeed outside a tail of probability $O_{R,N}((1+S)^{-N})$
all random terms just bounded are less than a sufficiently
small fixed multiple of $S$ for large $S$. Either separation
then fails or \eqref{upo}--\eqref{loo} force a scaled gap
at least $c S$. Use the strict sign of $g$ on its allowed
half-line in the single-anchor case. The error $o(1)$ in
\eqref{upo} is absorbed uniformly. The normal density and
inverse Jacobian in \eqref{ji} are bounded. Choose $N$ larger
than the volume growth exponent, and increase it for the
polynomially expanding domains.

These estimates justify truncation to compact $y,t$ and
bounded fluctuations. On such sets use \eqref{endpointkernel},
\eqref{upo}--\eqref{loo} and the preceding sign and Jacobian
limits. One may remove the joint failures in the original
variables before this step and restore the bounded approximating
integrands afterwards. To see the latter point, on compact
targets the replacement map is defined throughout the good
residual set. Integrals of a bounded replacement with the
original Gaussian weight over failures cost at most the original
joint failure mass times a fixed power of $\gamma^{-1}$ by
\eqref{ji} in reverse. Replace the Gaussian weight by its
value at $z_*$ only after this restoration. Failure of the
residual set itself costs $\negl$ by Lemma~\ref{modes}.
For every fixed graph tolerance the same observation permits
replacing the mark weight by $\chi_R(L(q))$, the cutoff by
one and the tested loop by $L$, using Lemma~\ref{good} and
the oriented concentration already proved. Then send the
tolerance to zero. On good sets approaching this graph
\eqref{endpointkernel} is sequentially uniform by its proof.
These arguments establish the order bound required for removal
of the mark bias.

\subsection{Sending the Auxiliary Point Away}
The resulting expressions for the scaled local densities are
\eqref{edgeweight} and \eqref{peakweight} with the following
changes, up to an error tending to zero at fixed $R$.
Use $\Pi H_q$ in place of $W$, $T_{\gamma,q}$ for the
random part of the length, and the conditional density and
expectation of \eqref{regression}, averaged over the first
slit and integrated against $\chi_R(L(q))\dd q$. When
$Z_{\gamma,q}=0$, $\Pi_* H_q=\Pi H_q$. In the absence of
additional constraints this equality holds identically.
The slit corrections need not have any limit at fixed $R$.

The centered Gaussian part of $\Pi H_q$ has the law of
\eqref{bridge} restricted to $v\le q$, by $v=q-4t$ in
\eqref{measured}. In particular the covariance of the
additional evaluations tends to that of $Z$, a positive
definite matrix if nonempty. The same holds jointly with
any distinct remaining anchor evaluations. For the length use
the linear functional
\[
 U\longmapsto\int_\R k(u)
       \left[U(u)-\sum_{i=3}^m\psi_i(u)U(u_i)\right]\dd u
\]
on processes already pinned at $u_1,u_2$. On the common white
noise, convergence of this functional is in $L^2$, uniformly
for $q\in[R,2R]$ as $R\to\infty$. Use pointwise kernel
convergence and domination by the increment estimates and
\eqref{bridgegrowth}. These bounds also give bounded moments
of all orders for the Gaussian variables in question.

The angular term in \eqref{measured} disappears after the
affine subtraction. Indeed on $|u|\le q/2$ its second derivative
is bounded by $C C_\gamma(1+\log q)^2/q$ by \eqref{axis}.
After interpolation the bound for its value is this quantity
times $C(1+|u|)^2$, and the first derivative has the same
bound on fixed compacts. It is understood here and below that
$C_\gamma$ has all fixed moments bounded after the slit
truncation. After the additional subtractions the function
vanishes linearly at every incident pole, with this small
derivative bound there. On $|u|>q/2$ the angular term and
its interpolant are bounded by
$C C_\gamma(1+|u|)(1+\log(2+|u|))^2$, using boundedness
of $r(1+|\log r|)^2$ near zero. Integration gives an error
$O(C_\gamma q^{-b}(1+\log q)^3)$ as in
Lemma~\ref{cancel}. The errors at the contact evaluations
tend to zero as well. The outgoing term tends to zero by
Lemma~\ref{lengthvar}. For uniform moment control in the
successive limits, the radial error there tends to zero
in each fixed moment at fixed $R$ by Lemma~\ref{morechord}
and the radial calculation, after the exceptional truncation.
The remaining angular error is bounded in these moments by
$C(1+q)^{-b/2}$ by the proof of Lemma~\ref{plus}.

Gaussian regression now gives \eqref{edgeweight} and
\eqref{peakweight}. Indeed the covariance inverses in regression
stay bounded, the slit-dependent means vanish, and the density
at zero converges to $f_Z(0)$. The just-proved moment bounds
give \eqref{integrabledom} in the successive limits directly
under the regression law. The bounds for the other anchor
densities justify passage through the indicators. The mark
test integrates to one. Since the original local density was
independent of $R$, this proves the asserted relative limits
for the lower edges and upper candidates.

\begin{proof}[Conclusion of the proof of Theorem~\ref{extreme}]
For stationary minima \eqref{smoothweight} follows from
Proposition~\ref{minlaw} and Corollary~\ref{scalar}, with
$\gamma^{-1}\log(l_\gamma/l)=x/l+o(1)$. The preceding argument
covers all other candidates by Lemma~\ref{endgeo}.
Localize with disjoint cutoffs. The remainder away from every
candidate costs $\negl$ by \eqref{endtail}. Bounded continuous
tests on each patch can be replaced by their value at the
candidate by shrinking that patch and using the corresponding
positive local estimate. The calculations are uniform for
bounded $x$, as is seen by taking arbitrary convergent
subsequences in a compact set. Dividing the sum by the leading
power and then by its strictly positive total coefficient
proves the conditional limit.

The joint assertion for ordinary content follows at the
same time. Outside any fixed neighborhood of the graph of
line and round arclength for $(\eta,Q_\eta)$, Lemma~\ref{good}
bounds the unconditioned probability by $\negl$. The density
kernel costs at most $C/\gamma$, and division by the density
at an endpoint costs at most $C\gamma^{-e_*}$ for bounded
$x$. At interior levels this last cost is bounded by positivity
of the regular mass. Thus every conditional limit is supported
on this graph. More explicitly, approximate any bounded
continuous joint test on the compact graph by its restriction
to the graph extended continuously in the loop variable.
The error is uniformly small on a sufficiently small neighborhood
by compactness. Use $M_\eta^g=Q_\eta/c_\kap$ and
$c_\kap\to1/2$ to conclude.
\end{proof}

\section{Examples and Checks}\label{tests}
\subsection{An Interior Jump on a Marked Sphere}
\begin{proposition}[Failure of a Common Moving Limit]\label{rectangle}
Put four equal charges $\chi\in(1,2)$ at $(\pm1,\pm2)$, leave
the root uncharged and take $A=(0,R), B=(0,-R)$ for sufficiently
large $R$. Let $l_0$ be the length of the oriented horizontal
axis $L_0$ with the upper half-plane on its left. Then
$l_-<l_0<l_+$, and there are two sequences of prescribed lengths
tending to $l_0$, at a common sequence of noise levels tending
to zero, with distinct limiting conditional laws.
\end{proposition}
\begin{proof}
The classical density has both reflection symmetries by uniqueness
of the minimum in \eqref{classical}. In coordinates $y=mx+b$
near $L_0$, reflection in the vertical axis gives evenness in
$m$, and horizontal reflection with $m=0$ gives evenness in $b$.
Thus $L_0$ is stationary. It is strictly separating and avoids
the marks. The Hessian in this chart is positive definite by
\eqref{uniformconv} at the stationary point, hence so is
$H_0=\nabla^2_{\theta,s}F(L_0)$. Nearby small nonzero parallel
offsets have greater length. On the other hand
$F(\pi/2,R/2)\to0$ as $R\to\infty$ by the tail bound.
The metric is fixed as $R$ varies. Choose and fix a large $R$.

Take a continuous loop cutoff $b_0$ equal to one near $L_0$
and supported close enough that every other line in its support
has greater length. The local level integral vanishes just below
$l_0$. Just above it,
\begin{equation}\label{jump}
 \lim_{e\downarrow0}\mathcal C_{l_0+e}(b_0)
             =\frac{2\pi}{2|A-B|\sqrt{\det H_0}}>0 .
\end{equation}
Indeed in polar coordinates about $(\pi/2,0)$ the derivative in
radial distance $r$ is $r v^TH_0v+o(r)$ uniformly in the unit
direction $v$. Each direction has a unique small positive solution
at level $l_0+e$ and $r/F_r$ tends uniformly to $(v^TH_0v)^{-1}$.
Integrating in angle and diagonalizing the positive matrix gives
\eqref{jump}. The cutoff can be chosen inside this polar chart,
using the topology on the embedded compact line family.

Take $x_\gamma\to-\infty$ and $x_\gamma\to+\infty$ with
$\gamma x_\gamma\to0$. Theorem~\ref{comp} gives zero and strictly
positive limiting expectations of $b_0$, respectively, taking
the cutoff nonnegative. At the fixed value $l_0$ the local
density contribution is $J_{L_0}/2$. Here $k=0$ by reflection,
so the loop variance vanishes.
\end{proof}

\subsection{Testing the Angular Factor}
For the same four charges take $A=(0,R)$ and $B=(0,0)$.
Then $L_0$ meets one uncharged anchor. The same positive
parallel shifts and the line at $R/2$ show that $l_0$ is
interior. The local contribution at $l_0$ is now $J_{L_0}/4$
with the new anchor distance. If instead $A=(R,0)$ and
$B=(-R,0)$, the two active inequalities give a wedge.
Here the two horizontal orientations both qualify. The tangent
cone is $|\dot s|<-R\dot\theta$ for the upward normal.
The Hessian is diagonal by reflection. Thus the angle fraction
for that orientation is
\[
       \pi^{-1}\arctan\!\left(R\sqrt{(H_0)_{ss}/(H_0)_{\theta\theta}}\right).
\]
A small tilt into the wedge gives a longer strict separator
and the vertical line at offset $R/2$ gives a shorter one for
large $R$. A fixed factor $1/4$ for the two simultaneous
inequalities would be incorrect in general.

\subsection{A Deterministic Driving Function}
One can check the sign and capacity factors in \eqref{R} without
content estimates. Use the smooth driver $ct$ in the chordal
equation. For $v=2\sqrt t$ in a fixed compact subinterval of
$(0,\infty)$ the tip $z_c$ satisfies
\[
       t=\int_{z_c}^0\frac{w}{2-cw}\dd w
          =-\frac{z_c^2}{4}-\frac{c z_c^3}{12}+O(c^2).
\]
Indeed the centered equation is autonomous, and one takes the
upper-half-plane branch continuous at $c=0$. Thus
$z_c=iv+cv^2/6+O(c^2)$ with the same expansion in $C^1$ in $v$
by the implicit function theorem. The speed changes only at
second order. For a test supported in heights inside this interval
the derivative of its weighted arclength over the segment is
$\int (v^2/6) f_x(iv)\dd v$. This agrees with
$\int_0^\infty R_f(t)\dd t$ by integration in the opposite order.

\subsection{The Variance in Fourier Variables}
With $\wh k(\xi)=\int_\R\e^{-i\xi u}k(u)\dd u$ we have
\begin{equation}\label{fourier}
              V_L=\frac1{8l_0^2}
                       \int_\R\frac{|\wh k(\xi)|^2}{|\xi|^3}\dd\xi .
\end{equation}
Indeed \eqref{gdef} and the finite $(1+\epsilon)$-moment
of $|k|$ for $0<\epsilon<b$ give
$\wh k(\xi)=O(|\xi|^{1+\epsilon})$ at zero.
Damp the convolution kernel $\sqrt{r_+}$ on $r>0$ by
$\e^{-\tau r}$, $\tau>0$. Its transform is
$\Gamma(3/2)(\tau+i\xi)^{-3/2}$. Plancherel and dominated
convergence give $L^2$ convergence to the undamped convolution,
identified also pointwise by the decay of $k$. Since
$\Gamma(3/2)^2/(2\pi)=1/8$, this proves \eqref{fourier}.
In particular the answer is unchanged if the direction chosen
for the distant mark is reversed.

A normalization test is especially sensitive here.
Multiplying every tested length by $\exp(c\gamma)$ adds $c$
to the log displacement while keeping its unscaled limit.
The Gaussian factor in \eqref{law} at $x_\gamma=0$ would become
$\Phi(-c/\sqrt{\sigma_L^2+V_L})$. This explains the precision
required in Lemma~\ref{cal}.

For a scalar check take $k(u)=(4u^2-2)\e^{-u^2}$.
Then $\wh k(\xi)=-\sqrt\pi\,\xi^2\e^{-\xi^2/4}$ and
$l_0^2 V_L=\pi/4$. If only the first cancellation in \eqref{gdef}
holds and $\int u k(u)\dd u\ne0$, the integral in
\eqref{fourier} diverges logarithmically at zero. With neither
cancellation it can diverge by a power. This is also why the
proof does not give a fluctuation of the same form at a fixed
nonstationary line.

\Needspace{15\baselineskip}
\subsection{Changing the Pins and a Four-Contact Maximum}
For real numbers $c_i$ with $\sum c_i=\sum c_i u_i=0$, the
covariance of the pinned field can be evaluated by
\begin{equation}\label{closedcov}
 \var\left(\sum_i c_i W(u_i)\right)
   =\frac18\sum_{i,j}c_i c_j
         (u_i-u_j)^2\log|u_i-u_j| ,
\end{equation}
with diagonal terms zero. Indeed the affine terms in
\eqref{bridge} cancel. The same damping and Plancherel argument
as for \eqref{fourier} gives $1/8$ times the integral of
$|\sum c_i e^{i\xi u_i}|^2|\xi|^{-3}$. The numerator is
$O(|\xi|^4)$ at zero and bounded at infinity. With a lower
cutoff $\epsilon$, replace each cosine by cosine minus one.
For $a\ne0$, substitution followed by Taylor expansion gives
\[
 2\int_\epsilon^\infty (\cos(a r)-1)r^{-3}\dd r
      =a^2(\log(\epsilon|a|)+C+o(1)).
\]
The common multiple of $a^2$ cancels, proving \eqref{closedcov}.
In particular the residual law is unchanged by reflection
of all the abscissas.

The factor $f_Z(0)/|u_2-u_1|$ is independent of the choice of
the primary pair among $m\ge2$ poles. Indeed the linear map
from $m$ heights to the intercept, slope and remaining residuals
has absolute determinant $1/|u_2-u_1|$. Changing pairs fixes
the affine subspace in intercept and slope coordinates and
acts on residuals alone in the last $m-2$ rows. Hence the
determinant of the residual transformation is the old spacing
divided by the new one. The density at zero transforms by
the reciprocal. Conditioning the remaining evaluations on
all residuals being zero also removes any dependence on the
choice of pair.

For a concrete example take marks at $-3,-1,1,3,\infty$,
all with $\chi_j=1$, and let $A=-1$, $B=1$. By \eqref{max}
only the two orientations of the real line can maximize.
Reflection symmetry and uniqueness in \eqref{classical}
give $k=0$ away from the marks. There are two charged side
tests and two free signs. Here $p_i^*=2$ for all four finite
marks and $e_L=5$. With $v_i=B_i|y_i|^{1/2}$, integration on
the simplex $\sum v_i=t$ gives
\[
 C_L(x)=\frac{f_Z(0)}{2|A-B|\,|u_2-u_1|}
         \frac{4\cdot 2^4}{\Gamma(8)\prod_{i=1}^4 B_i^2}
            \int_0^\infty t^7\phi_{s_*}(x+t)\dd t .
\]
Indeed each fixed sign contributes $2v_i\dd v_i/B_i^2$.
Both orientations therefore receive probability $1/2$ in
\eqref{eprob}. The unnormalized density at the exact maximum
vanishes to order $\gamma^5$, so its absolute limit alone
would give no information about this conditional law.

\subsection{Scope}
At an interior value the positive regular part allows division
in \eqref{answer} even at exceptional pencils. At either endpoint
Theorem~\ref{extreme} covers the exact level and bounded increments
in units of $\gamma$. In particular the absence of conical atoms
at interior levels cannot be extended to the conditional law at
the maximum. For more distant moving levels the absolute formula
\eqref{answer} still applies when the target approaches the
classical interval. It determines conditional weights whenever
its total leading term stays bounded away from zero. We make
no general relative claim for unbounded scaled increments at
the endpoints or for fixed targets outside the interval.
The motion average uses the rooted restriction with its original
side test. Sampling a marked point with no compensating weight,
changing the slit normalization, or imposing the separation
on base loops before the motion changes that experiment.

\clearpage
\begingroup
\raggedright

\endgroup
\end{document}